\documentclass[11pt,letterpaper]{article}

\usepackage[
  letterpaper,
  top=0.95in,
  bottom=0.95in,
  left=1.1in,
  right=1.1in,
  headheight=22pt,
  headsep=18pt,
  footskip=26pt
]{geometry}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage{etoc}
\DeclareUnicodeCharacter{2082}{\textsubscript{2}}
\DeclareUnicodeCharacter{2084}{\textsubscript{4}}

\usepackage{microtype}
\usepackage{setspace}
\usepackage[skip=0.5em,indent=0pt]{parskip}

\usepackage[dvipsnames,svgnames]{xcolor}
\definecolor{AccentColor}{HTML}{1D4E7A}
\definecolor{LinkColor}{HTML}{1E5A8A}
\definecolor{MutedColor}{HTML}{4F5B66}
\definecolor{RuleColor}{HTML}{D0D7DE}
\definecolor{AxiomBg}{HTML}{F5F8FB}
\definecolor{AxiomBorder}{HTML}{1D4E7A}
\definecolor{FormalBg}{HTML}{F8F9FA}
\definecolor{FormalBorder}{HTML}{5C768D}
\definecolor{AbstractBg}{HTML}{F7F9FB}

\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{calc}
\usepackage{enumitem}
\setlist{
  itemsep=0.35em,
  topsep=0.45em,
  parsep=0.15em,
  leftmargin=1.8em
}

\usepackage[
  font=small,
  labelfont={bf,color=AccentColor},
  textfont={color=MutedColor},
  width=0.92\textwidth,
  skip=8pt,
  justification=justified,
  singlelinecheck=true
]{caption}

\usepackage{titlesec}
\titleformat{\section}
  {\Large\bfseries\color{AccentColor}}
  {\thesection.}{0.55em}{}
\titlespacing*{\section}{0pt}{1.6em plus 0.4em minus 0.2em}{0.55em}

\titleformat{\subsection}
  {\fontsize{14}{17}\selectfont\bfseries\color{black!88}}
  {\thesubsection}{0.55em}{}
\titlespacing*{\subsection}{0pt}{1.25em plus 0.3em minus 0.15em}{0.4em}

\titleformat{name=\section,numberless}
  {\Large\bfseries\color{AccentColor}}{}{0pt}{\phantomsection}
\titleformat{name=\subsection,numberless}
  {\fontsize{14}{17}\selectfont\bfseries\color{black!88}}{}{0pt}{\phantomsection}

\titleformat{\subsubsection}
  {\fontsize{12.5}{15}\selectfont\bfseries\color{black!82}}
  {\thesubsubsection}{0.5em}{}
\titlespacing*{\subsubsection}{0pt}{1.0em plus 0.2em minus 0.1em}{0.3em}
\titleformat{name=\subsubsection,numberless}
  {\fontsize{12.5}{15}\selectfont\bfseries\color{black!82}}{}{0pt}{\phantomsection}

\usepackage{tcolorbox}

\newtcolorbox{axiombox}{
  colback=AxiomBg,
  colframe=AxiomBorder,
  boxrule=0pt,
  leftrule=2.5pt,
  rightrule=0pt,
  toprule=0pt,
  bottomrule=0pt,
  arc=0pt,
  outer arc=0pt,
  left=12pt,
  right=10pt,
  top=8pt,
  bottom=8pt,
  before skip=0.85em,
  after skip=0.85em
}

\newtcolorbox{formalbox}{
  colback=FormalBg,
  colframe=FormalBorder,
  boxrule=0pt,
  leftrule=2pt,
  rightrule=0pt,
  toprule=0pt,
  bottomrule=0pt,
  arc=0pt,
  outer arc=0pt,
  left=12pt,
  right=10pt,
  top=7pt,
  bottom=7pt,
  before skip=0.8em,
  after skip=0.8em
}

\newcommand{\leancite}[1]{{\small\color{MutedColor}[#1]}}

\newenvironment{reflist}{%
  \begin{list}{}{%
    \setlength{\leftmargin}{1.8em}%
    \setlength{\itemindent}{-1.8em}%
    \setlength{\itemsep}{0.4em}%
    \setlength{\parsep}{0pt}%
    \setlength{\topsep}{0.35em}%
  }%
  \small\raggedright
}{%
  \end{list}%
}

\usepackage{fancyhdr}
\renewcommand{\headrulewidth}{0.4pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{RuleColor}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\color{MutedColor}\thepage}%
  \renewcommand{\headrulewidth}{0pt}%
}

\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=LinkColor,
  citecolor=LinkColor,
  urlcolor=LinkColor,
  bookmarksnumbered=true,
  pdftitle={Space From Reason Alone},
  pdfauthor={Max Kanat-Alexander}
]{hyperref}
\renewenvironment{thebibliography}[1]{%
  \begin{reflist}\usecounter{enumiv}%
}{\end{reflist}}
\newcommand{\workcite}[2]{\nocite{#1}\hyperlink{cite.#1}{#2}}

\providecommand{\tightlist}{%
  \setlength{\itemsep}{0.25em}\setlength{\parskip}{0pt}}

\begin{document}

\clearpage
\phantomsection\label{space_from_reason_alone:title}
\pdfbookmark[0]{Space From Reason Alone}{space_from_reason_alone}
\fancyhead[L]{\small\color{MutedColor}\textit{Space From Reason Alone}}
\thispagestyle{plain}

\begin{center}
  {\LARGE\bfseries\color{black!92} Space From Reason Alone\par}
      \vspace{0.75em}
  {\normalsize\itshape\color{black!78} Max Kanat-Alexander\par}
      \vspace{0.3em}
  {\small\color{MutedColor} December 14, 2026\par}
    \vspace{0.75em}
  {\color{RuleColor}\rule{0.35\textwidth}{0.6pt}\par}
\end{center}

\vspace{0.4em}
\begin{tcolorbox}[
  colback=AbstractBg,
  colframe=RuleColor,
  boxrule=0.5pt,
  arc=2pt,
  left=14pt,
  right=14pt,
  top=10pt,
  bottom=10pt,
  before skip=0.2em,
  after skip=1.2em
]
  {\small\sffamily\bfseries\color{AccentColor} ABSTRACT}\par
  \vspace{0.35em}
  {\small\setstretch{1.12} You can build space exactly as we experience it (with orientation, dimension, and distance) from just the concepts of differences and similarities. This happens through a new set of concepts that help us understand what it fundamentally means for logic to be consistent in the physical universe.

To my knowledge, this is the first publication that proves that you can force Euclidean geometry purely through comparisons of difference and similarity on a finite number of things.\par}
\end{tcolorbox}

\clearpage
\etocdepthtag.toc{space_from_reason_alone}
\etocsettagdepth{space_from_reason_alone}{none}
\etocsettagdepth{formalized}{none}
\etocsettagdepth{space_from_reason_alone}{subsection}
\tableofcontents
\clearpage
\section*{Foreword}\label{space_from_reason_alone:foreword}
\addcontentsline{toc}{section}{Foreword}

I have written this using language that is understandable by non-mathematicians. However, it is still mathematically correct and provable, if occasionally \emph{slightly} loose in its language. There is a separate document that contains the \hyperref[formalized:title]{formal mathematical statements}.

\section*{Part I. The Foundations of Space}\label{space_from_reason_alone:part-i.-the-foundations-of-space}
\addcontentsline{toc}{section}{Part I. The Foundations of Space}

\subsection*{1. Logic and Illogic}\label{space_from_reason_alone:logic-and-illogic}
\addcontentsline{toc}{subsection}{1. Logic and Illogic}

Before we start, we are about to make an argument based on \emph{logic}. Let's define that enough so that we can at least start the paper, and then we will get more into it as we go.

It is actually simplest to define this, at first, by defining what is \emph{illogical}. For now, we will say that a statement is \emph{illogical} if it allows no further reasoning to be based upon it. In essence, an illogical statement creates something that is \emph{unknowable}.

For example, let's say that I tell you, ``Alice is taller than Bob and Bob is taller than Alice.'' I am \emph{capable} of thinking that. Obviously, I just did. But the height of Bob and Alice are, after that statement, \emph{unknowable}.

A statement is \emph{logical} if it allows for further reasoning or knowledge to exist. It makes something knowable.

Our goal is to provide a series of statements that make space (position, direction, and form) fundamentally knowable, starting from \emph{nothing} but pure reason.

\subsection*{2. The Observer}\label{space_from_reason_alone:the-observer}
\addcontentsline{toc}{subsection}{2. The Observer}

Before space exists, there is an \textbf{Observer} with no location, which occupies no space, has no time, no energy, and no mass. It has one ability: the ability to make decisions.

Many of the mathematical statements in this paper actually work just fine without the Observer, but the explanation for how all of this comes into existence and \emph{why} these decisions are made is much clearer when you add in the Observer. Also, the whole reason we are even making space in this paper is to describe a thing that is being observed (by you, at least).

Every time the Observer makes an arbitrary decision, we call this an ``axiom.'' Our goal here is to find the simplest set of axioms from which we can produce space, and which logically ``make sense'' that the Observer would be able to make. (Like the Observer can't just say ``space exists,'' because there's no way to describe ``space'' when it makes that decision.)

The Observer's first decision is:

\textbf{Existence}: The Observer exists.

\subsection*{3. Creation}\label{space_from_reason_alone:creation}
\addcontentsline{toc}{subsection}{3. Creation}

To start off with, we must imagine that there is nothing. No space, nothing to look at, nowhere to look \emph{from}.

The next decision the Observer must make is:

\textbf{Entities}: Entities can exist that are not the Observer.

Such Entities have no identity or qualities. They do not occupy space or have mass, because such concepts don't exist yet. All we know is that they are not the Observer. The next (obvious) decision is:

\textbf{Creation}: The Observer can create Entities.

That axiom isn't actually really necessary---it's not so much that ``creation'' occurs. Instead, the Observer simply knows that Entities exist that are not it. But it's simpler for us to talk in terms of ``creation'' so that's the terminology we will use in this paper.

Also, for the rest of this paper, since we are talking about space, we often call these Entities ``points.'' We might refer to them by names like ``A'' or ``B'' for convenience. However, they remain anonymous Entities with no inherent qualities, space, mass, energy, etc.

The first creation is a single point:

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./single_point.pdf}
\captionof*{figure}{Figure 1: A single point, with no dimension.}
\end{minipage}\end{center}

\subsection*{4. Difference}\label{space_from_reason_alone:difference}
\addcontentsline{toc}{subsection}{4. Difference}

A single point is not very useful or interesting. We need a second point to start to be able to reason about anything. This gives us our next axiom:

\textbf{Difference}: Entities can exist that are not each other.

Think about it this way: when there is no space, what is a ``second point?'' The simplest possible definition of a second point is: \textbf{A second point is not the first point.} We don't know anything about its relationship to the first point except that they are \emph{different.}

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./two_points.pdf}
\captionof*{figure}{Figure 2: Two points that are not each other.}
\end{minipage}\end{center}

Here is the same axiom stated in a different way that will help us reason about space:

\textbf{Point Difference}: Any two points that exist in the same universe are different from each other.

In other words, the \emph{definition} of a point is that it is not another point.

\subsection*{5. Similarity}\label{space_from_reason_alone:similarity}
\addcontentsline{toc}{subsection}{5. Similarity}

Now we have two points. We could go on happily creating new points, simply knowing they are different from each other, and nothing else. However, we could not build space from this.

To reason through the problem, think about it this way: you start off with two points that are equally different from each other. You add a third point. You could, through a series of other axioms, build up the concepts necessary to ``draw'' that as an equilateral triangle (two dimensions). With four points, you could draw an equilateral pyramid (three dimensions). With five, you could draw some four-dimensional shape, and so on. Basically, you could only have one shape in the universe, and to have more, you'd have to keep adding dimensions. Since this is obviously \emph{not} the space that we are experiencing, there must be further axioms.

This gives us our next axiom:

\textbf{Similarity}: One Entity can be compared to two other Entities and can be more like the first, more like the second, or equally similar to both of them.

At first, in a universe with only three Entities, this decision is made \emph{only} as an ability to compare the third Entity to the first two Entities.

To help understand this as a way to build space, let's call our first point A, and our second point Z. Now we add a third point, which we call B. We know they are all different from each other, but now that we have \emph{three} total points, we can ask a question: Is B more like A, more like Z, or equally similar to both of them?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./first_question.pdf}
\captionof*{figure}{Figure 3: The first similarity.}
\end{minipage}\end{center}

Figure 3 shows a line to help us understand this, but there is no ``space'' yet, just this one question about Similarity that we can answer.

\subsubsection*{5.1 Intuitively Reasoning About Similarity}\label{space_from_reason_alone:intuitively-reasoning-about-similarity}
\addcontentsline{toc}{subsubsection}{5.1 Intuitively Reasoning About Similarity}

You can reason about Difference and Similarity yourself, intuitively.

With just Difference, you could tell me that an apple is \emph{not} a banana, even if all that existed in the whole universe was just one apple and one banana.

Then we add in Similarity. If I just say ``is a banana more similar?'' you would look at me like I'm crazy. More similar to what? If I asked you ``is a banana more similar to an apple?'' you'd also probably get annoyed with me---more similar \emph{compared to} what? A question you can reason about would be ``is a banana more similar to an apple or a zebra?'' And that's our A, B, and Z above.

\subsubsection*{5.2 A Syntax for Similarity}\label{space_from_reason_alone:a-syntax-for-similarity}
\addcontentsline{toc}{subsubsection}{5.2 A Syntax for Similarity}

Instead of having to write out ``A is more similar to B than it is to C'' over and over, we invent the following shorthand:

\begin{itemize}
\tightlist
\item
  \(B \leftarrow A \mathrel{-} C\) --- A is more similar to B.
\item
  \(B \mathrel{-} A \rightarrow C\) --- A is more similar to C.
\item
  \(B \mathrel{-} A \mathrel{-} C\) --- A is equally similar to both.
\end{itemize}

\subsection*{6. Universal Similarity}\label{space_from_reason_alone:universal-similarity}
\addcontentsline{toc}{subsection}{6. Universal Similarity}

So now we have point B, and we can know whether it is more similar to A, more similar to Z, or equally similar to both of them.

Now, we could go on just adding more points here and comparing them just to A and Z. We could say point D is more similar to A and point E is more similar to Z. Dates are more similar to Apples, and Elephants are more similar to Zebras.

Unfortunately, that system does not allow us to create space. It just keeps making points more similar to A, more similar to Z, or equally similar to both. It doesn't even give us \emph{one} dimensional space, because there's never any way to say where points ``are'' other than that they have one of three relationships to A and Z.

This leads into our next required axiom.

\textbf{Universal Similarity}: Any Entity has a Similarity compared to any two other Entities.

In other words, \emph{any} point can be compared to any other two points.

This also gives us a definition of ``a universe.'' If you can compare one point to two others, those three points are all in the same universe.

What this means is that for our three points A, B, and Z, A can be compared to B and Z, B can be compared to A and Z, and Z can be compared to A and B.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./universal_similarity.pdf}
\captionof*{figure}{Figure 4: A is more similar to B than Z, B is more similar to Z than A,
and Z is more similar to A than B.}
\end{minipage}\end{center}

\subsection*{7. Collection}\label{space_from_reason_alone:collection}
\addcontentsline{toc}{subsection}{7. Collection}

Okay, now here is the magic, the one core rule that makes all of space behave like it does and that also helps us understand the fundamental nature of logic itself:

\textbf{Collection}: A Collection of Entities can itself be treated as an Entity for the purposes of Similarity or forming another Collection.

When we say a ``Collection,'' we just mean two distinct Entities, chosen in any way you please. This axiom is \emph{the} organizing principle that causes space to exist as we experience it. It (along with the logical rules that fully explain how Collections work, in \hyperref[space_from_reason_alone:part-iii.-the-laws-of-logical-consistency]{\color{black}Part III}) is the most significant discovery of this paper.

It sounds extremely simple, but most of the power of our statements in the paper actually come from this one axiom.

When we need syntax for a Collection, we write it like \((A,B)\).

\subsubsection*{7.1 Reasoning About Collections Intuitively}\label{space_from_reason_alone:reasoning-about-collections-intuitively}
\addcontentsline{toc}{subsubsection}{7.1 Reasoning About Collections Intuitively}

You use Collections inherently all the time. Look at any three objects on your desk. Is the middle one more similar to the one on the right or the one on the left? Did you have to think about every single particle in the middle object and reason about exactly how similar it was to every particle on the left and right objects? No.~You just thought of each object as a single unit.

You can think of this in terms of space or distance, too. How far is the left object from the middle object? Did you have to think about the exact distance of every particle in each object? No.~Logically, what you probably did was pick some part of the middle object (like its edge, which really consists of many, many particles) and compared it to some part of the left object.

\subsubsection*{7.2 Using Collections to Construct a Universe}\label{space_from_reason_alone:using-collections-to-construct-a-universe}
\addcontentsline{toc}{subsubsection}{7.2 Using Collections to Construct a Universe}

The full details of Collections are in \hyperref[space_from_reason_alone:part-iii.-the-laws-of-logical-consistency]{\color{black}Part III}. The \hyperref[formalized:title]{formal proof} fully explains how those details work together to guarantee normal (Euclidean) space.

However, most importantly, our axiom means we can compare the Similarity of an Entity to a Collection. You can reason about this intuitively.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./entity_and_collection.pdf}
\captionof*{figure}{Figure 5: Comparing an Entity to a Collection.}
\end{minipage}\end{center}

There you can see that a date is more similar to the collection of (Apple, Banana) than it is to a Zebra.

In fact, when constructing space as we experience it, there's only one question you \emph{must} ask that involves a Collection:

Given three Entities A, B, and C, is A more similar to B, more similar to \((A,C)\), or equally similar to both? Well, let's imagine we drew all of these relationships as triangles, and just said that more similar means ``closer.'' (Because that's what it means.)

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./collection_three_options.pdf}
\captionof*{figure}{Figure 6: A preview of the geometry. Compare the blue line from A to B
with the green line from A to \((A,C)\).}
\end{minipage}\end{center}

You will notice that the magic is that \((A,C)\) acts identically to a point in the middle of A and C. That's not an assumption we are making---it is a proven fact, as explained in \hyperref[space_from_reason_alone:part-iv.-the-euclidean-representation-theorem]{\color{black}Part IV}.

\subsection*{8. Reasoning May Only Use Points That Exist}\label{space_from_reason_alone:reasoning-may-only-use-points-that-exist}
\addcontentsline{toc}{subsection}{8. Reasoning May Only Use Points That Exist}

Okay, we are about to get into how we build space for real, but before we do, there's a very important rule that we need to set down.

\textbf{No Imaginary Points}: Reasoning can only be done about existing points and similarities between those existing points.

In other words, when we describe how to reason or build space, we can't make up imaginary points or use some form of reasoning that exists ``outside the universe.'' That assumes that some ``other form'' of space exists where we are modeling space before space exists---nonsensical circular reasoning.

That's not a new axiom, I'm just pointing out that the axioms we have laid out do \emph{not} permit ``imagining'' a point or talking about ``all points that could possibly exist'' or something like that.

This sounds obvious, but actually, the vast majority of mathematicians, philosophers, and physicists throughout history have justified their arguments about space via arguments that explained points that \emph{do} exist by talking about points that ``could'' exist. For us, this would be like saying ``think without having a thought.''

If our premise is that space can evolve purely from reason, then the components of space \emph{are} reason. Points are just ideas, as are Similarities and Collections. You can't have an idea without having an idea.

\subsubsection*{8.1 Things That Don't Exist}\label{space_from_reason_alone:things-that-dont-exist}
\addcontentsline{toc}{subsubsection}{8.1 Things That Don't Exist}

Just to clarify, this means that the following things do not exist and never will:

\begin{itemize}
\tightlist
\item
  Infinite numbers of points (the Observer possesses infinite potential to create new ones, but may not \emph{reason} based on points it has not created)
\item
  Infinite ``background space'' or any sort of pre-existing ``space''
\item
  Any sort of universal ``ruler'' or ``compass'' that exists outside of our axioms
\end{itemize}

\subsubsection*{8.2 Collections Are Not A Loophole}\label{space_from_reason_alone:collections-are-not-a-loophole}
\addcontentsline{toc}{subsubsection}{8.2 Collections Are Not A Loophole}

\hyperref[space_from_reason_alone:part-iv.-the-euclidean-representation-theorem]{\color{black}Part IV} clarifies this, but using Collections does not allow us, when constructing actual space, to reason with imaginary points.

You may have noticed that we placed a mark halfway between A and C in Figure 6. That might look like an ``imaginary point.'' However, that mark was just there to help you, the viewer, understand the reasoning. We have not created an actual point there. The Observer is just ``considering A and C together,'' which has a certain \emph{meaning} when you do a Similarity comparison.

However, if all the Observer has is point A and point C, it can't compare them to themselves, no matter how it reasons about it. That is, it can't think ``is \((A,C)\) more similar to A or C?'' In fact, \emph{no} Similarity question can be asked in that universe, because there are only two points. If you wanted to be able to ask any Similarity question, you'd have to actually \emph{create} a third point.

\subsection*{9. Degree of Difference}\label{space_from_reason_alone:degree-of-difference}
\addcontentsline{toc}{subsection}{9. Degree of Difference}

If B is more similar to A than it is to Z, then it's also \emph{less} similar to Z than it is to A. This gives us automatically the concept of a ``degree of difference'' as the opposite of similarity. You could say, ``A and B are less different, and B and Z are more different.''

Because eventually we want to discuss ``distance'' (in terms of space) it's easier for us to talk about ``differences'' than ``similarities'' in most of this paper, so that's the terminology we mostly use from here. However, keep in mind that underneath, everything is still Similarity comparisons. This is just another way of \emph{talking} about those comparisons.

To make our lives easier, we are going to bring in two consequences of our axioms from \hyperref[space_from_reason_alone:symmetry]{\color{black}Section 40} and \hyperref[space_from_reason_alone:ordering]{\color{black}Section 41}:

\textbf{Symmetry}: A is exactly as different from B as B is from A.

\textbf{Ordering}: We can rank all the differences between points in the whole universe from the least to the greatest (allowing some differences to be equal to others).

This gives us \textbf{Comparability of Difference}: The difference between two Entities can be greater than, less than, or equal to the difference between another two Entities.

To be clear, the compared differences can share a point, so you can compare ``how different'' A and B are with ``how different'' B and Z are.

\subsubsection*{9.1 Notation for Differences and Difference Comparisons}\label{space_from_reason_alone:notation-for-differences-and-difference-comparisons}
\addcontentsline{toc}{subsubsection}{9.1 Notation for Differences and Difference Comparisons}

We can write the difference between A and B as \(AB\) and the difference between B and Z as \(BZ\). Because of Symmetry, \(AB\) and \(BA\) mean exactly the same thing.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./degree_of_difference.pdf}
\captionof*{figure}{Figure 7: The difference \(AB\) is less than the difference \(BZ\).}
\end{minipage}\end{center}

So we can write \(A \leftarrow B \mathrel{-} Z\) as \(AB < BZ\). If B is equally similar to A and Z, we would instead write \(AB = BZ\). We only ever use the \texttt{\textless{}} (less than) symbol, never the \texttt{\textgreater{}} (greater than) symbol.

The whole set of relationships in Figure 7 could be written \(AB < BZ < AZ\).

\section*{Part II. Constructing Space}\label{space_from_reason_alone:part-ii.-constructing-space}
\addcontentsline{toc}{section}{Part II. Constructing Space}

So how do we actually construct space from our axioms?

\subsection*{10. Multiple Dimensions}\label{space_from_reason_alone:multiple-dimensions}
\addcontentsline{toc}{subsection}{10. Multiple Dimensions}

When you think through Universal Similarity, you start to realize that there are perfectly logical relationships between three points that you can't ``draw'' on a single line.

For example, is the word CAT more similar to BAT or HAT? Let's say all we care about is how many letters we'd have to change to turn one word into another. Well, either way, we only have to change the first letter, so CAT is equally similar to BAT and HAT.

Now, by Universal Similarity, we can ask that same question about any of these three words, relative to the other two. So how many letters do we have to change to turn BAT into HAT? Also one! And so on.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./cat_bat_hat.pdf}
\captionof*{figure}{Figure 8: Each word is equally similar to the other two. Can we draw
that on a line?}
\end{minipage}\end{center}

If we put BAT in the middle, we've drawn CAT closer to BAT than to HAT. Try putting either of the other words in the middle. No matter which one you pick, the two on the ends are farther apart.

But draw an equilateral triangle and we can show all three Similarity relationships at once.

So this gives us the idea that some relationships have some sort of property, something like a ``dimension.'' What is that, \emph{actually}?

\subsection*{11. What Is A Dimension?}\label{space_from_reason_alone:what-is-a-dimension}
\addcontentsline{toc}{subsection}{11. What Is A Dimension?}

To understand the problem we face, imagine we have a universe consisting of only four points A, B, C, and D, with the following differences:

\[
AB = BC = AC = AD = CD < BD
\]

We have no idea if those represent a flat 2D diamond or something like a 3D paper airplane.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./hinged_diamond_2d_3d.pdf}
\captionof*{figure}{Figure 9: Four points that could either be a 2D diamond or a 3D paper
airplane.}
\end{minipage}\end{center}

This problem continues as you have more points. Ordering of differences alone can never put an \emph{upper limit} on how many dimensions points are in: even five points that \emph{could} sit on a 1D line \emph{could} be represented in 2, 3, or 4 dimensions, six points could live in up to 5 dimensions, etc.

There have been a shockingly large number of ways to try to solve this problem throughout the history of mathematics. However, nearly \emph{all} of them fail if you try to answer a single question: \textbf{what is a dimension?}

\subsubsection*{11.1 Past Attempts At Defining ``Dimension''}\label{space_from_reason_alone:past-attempts-at-defining-dimension}
\addcontentsline{toc}{subsubsection}{11.1 Past Attempts At Defining ``Dimension''}

If we start with a universe with nothing in it but ideas and the Similarities between them, what do we actually mean by ``a dimension?'' If we are \emph{creating} a universe, there is not yet any concept of ``dimension.'' Nobody has ever ``seen'' anything.

There are three classic ways to define dimensions, to try to solve this:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Maximum Equidistant Points}: How many points can be equally distant from each other in this space? If it's 2 you have 1 dimension, 3 for 2 dimensions, 4 for 3 dimensions, and so on. The problem with this is that it doesn't solve our ``diamond vs paper airplane'' problem. That rule could say ``only 3 points can be equidistant,'' but there \emph{aren't} more than three equidistant points in that whole universe, and it's still unclear whether it's in two dimensions or three. So this doesn't really do anything for us.
\item
  \textbf{Reflection Capacity}: In a flat 2D plane, for any three points A, B, and C, at most one other point can match B's exact distances to A and C. To expand it to 3D, you need to say ``for any four points,'' and so on. If that's hard to imagine or understand, don't worry about it, because it doesn't work---it requires reasoning about points that don't exist. No matter how many points you have, you have to ``imagine'' another point in order to prove the existing points are in a certain number of dimensions.
\item
  \textbf{Sweeping Out Lines}: Start with a line (1D). Take a point off that line and connect it by a straight line to every single point on the first line. That whole ``sweep'' of lines defines a 2D plane. Repeat with a point off the plane to get 3D, and so on. The problem is that it assumes pre-existing ``lines'' already filled with points that haven't been created yet, and it relies on rules saying lines must always cross somewhere (even at imaginary ``points at infinity''). Once again, it reasons about points and space that don't exist yet.
\end{enumerate}

The creators of those rules tended to assume that some sort of ``space'' \emph{already existed} so that they could reason about space. The elimination of these three systems and the rejection of pre-existing ``space'' eliminates about 12 different mathematical and philosophical theories of how to form dimensions. Going through all of those theories and explaining exactly \emph{how} they are eliminated would make for a very interesting paper, but it would be a \emph{very long} distraction from this one.

What matters is that after a comprehensive review of mathematical and philosophical literature, I found only two reasonable mechanisms for creating dimensions:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Another system involving taking the difference between differences (think ``the size of the missing gap between two lines'') and basing various calculations on that. In fact, an earlier draft of this paper was entirely based on that system, which has historical grounding going all the way back to Euclid (though it had to be slightly corrected to be used in this paper). Unfortunately, that system had numerous flaws and required the Observer to make a lot of complex and arbitrary decisions to make the universe ``work.''
\item
  The system in this paper (in particular, Collections and \hyperref[space_from_reason_alone:part-iii.-the-laws-of-logical-consistency]{\color{black}Part III}). Many \emph{components} of this system have existed in past literature. However, to my knowledge, this paper is unique in how we \emph{force} dimensions to exist through Similarity and Collections alone.
\end{enumerate}

\subsubsection*{11.2 The Dimensional Ladder}\label{space_from_reason_alone:the-dimensional-ladder}
\addcontentsline{toc}{subsubsection}{11.2 The Dimensional Ladder}

In order to establish dimensions, we will go through this process:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Create one line that we \emph{know} is straight as our one-dimensional reference frame.
\item
  We use that 1D frame as the basis for a plane, our 2D reference frame.
\item
  The 2D frame can be used as the basis for our 3D reference frame.
\end{enumerate}

This specific process is not unique to this paper, many mathematicians throughout history have built space in the same way. Our tools are different (and more powerful, in some respects) but the overall progression is similar.

\subsection*{12. The First Line}\label{space_from_reason_alone:the-first-line}
\addcontentsline{toc}{subsection}{12. The First Line}

Let's build the 1D reference frame.

First, we create 3 points, A, B, and C.

Now, what would we have to decide about these three points to get B \emph{exactly} halfway between A and C?

Well, certainly B would have to be equally similar to A and C. So let's make that our first decision.

\[
A \mathrel{-} B \mathrel{-} C
\]

In other words, \(AB = BC\). Is that enough? Well, even if we went ahead and said that \(AB = BC < AC\), we'd still have the same problem we had with the diamond and the paper airplane. We could draw those relationships in more than one way.

This is where Collections come in. If you recall, we mentioned there was going to be exactly one question we were going to have to ask with them, and here it is: Is A more similar to B or to \((A,C)\)?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_1d_midpoint.pdf}
\captionof*{figure}{Figure 10: Two ways to draw \(AB = BC < AC\). Using a Collection
comparison lets us differentiate between these two potential shapes.}
\end{minipage}\end{center}

All we have to do to get B to be exactly in the middle of that line is to say:

\[
B \mathrel{-} A \mathrel{-} (A,C)
\]

That's it! Now the picture on the right is the \emph{only} relationship we could draw between those three points.

How does that work? Well, it's fascinating to go through all the Similarity comparisons and axioms that are making that work. The full explanation is in \hyperref[space_from_reason_alone:part-iv.-the-euclidean-representation-theorem]{\color{black}Part IV} if you want to read about it. However, the simplicity is that \((A,C)\) \emph{acts} like a point exactly between A and C. So our \(B \mathrel{-} A \mathrel{-} (A,C)\) tells us that \(AB\) is exactly half of \(AC\). Our first decision tells us that \(BC\) is just as long as \(AB\).

Remember, we don't really have ``space,'' we just have reasoning about Entities. But for the first time, we now have three Entities that can have only one possible, \emph{exact} similarity relationship to each other.

This gives us four properties of classic one-dimensional geometry.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Betweenness}: B is between A and C. See \hyperref[space_from_reason_alone:betweenness]{\color{black}Section 44} for the general definition of ``between.''
\item
  \textbf{Straightness}: Points A, B, and C can be considered to be ``straight'' relative to each other. Any three points are ``straight'' if one point is between the other two.
\item
  \textbf{Midpoint}: B isn't just between A and C, it's \emph{exactly} between A and C. B is the exact midpoint of A and C if B is between A and C and \(AB = BC\).
\item
  \textbf{Unit}: We can say that the basic unit of distance measurement in our universe is \(AB\). Now \(BC\) is one unit and \(AC\) is exactly two units. (Or we could say that \(AC\) is our unit, and that \(AB\) represents exactly ``half'' of \(AC\).) We could also continue to subdivide it by placing new exact midpoints between A and B, and thus continue to get smaller measurements.
\end{enumerate}

This gives us, in terms of Entity comparisons, a one-dimensional ``line.'' (It's not a solid line, though, it's just three points with a specific relationship to each other. But when we say ``line'' going forward, we mean ``any set of mutually straight points.'')

\subsubsection*{12.1 What If We Started With Any Three Points?}\label{space_from_reason_alone:what-if-we-started-with-any-three-points}
\addcontentsline{toc}{subsubsection}{12.1 What If We Started With Any Three Points?}

You might be wondering, ``Well, what if I didn't make those particular decisions about A, B, and C? Can I still build space?''

Yes! In fact, you can start with \emph{any} three points, with any valid set of Similarity relationships between them.

If one of them is already the midpoint of the other two, we're done. We can check that by asking the same two questions we asked in \hyperref[space_from_reason_alone:the-first-line]{\color{black}Section 12}.

Otherwise, pick any two of them, say A and C, and create a fourth point D with the following relationships.

\[
A \mathrel{-} D \mathrel{-} C
\]

\[
D \mathrel{-} A \mathrel{-} (A,C)
\]

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./three_starting_arrangements.pdf}
\captionof*{figure}{Figure 11: In all three cases, the same two decisions put D exactly
halfway between A and C.}
\end{minipage}\end{center}

Now we have our 1D reference frame, A --- D --- C.

We didn't have to change a single decision we had already made about A, B, or C. In fact, we didn't even have to know what shape they formed!

\subsection*{13. The One-Dimensional Ruler: Extending and Subdividing the 1D Line}\label{space_from_reason_alone:the-one-dimensional-ruler-extending-and-subdividing-the-1d-line}
\addcontentsline{toc}{subsection}{13. The One-Dimensional Ruler: Extending and Subdividing the 1D Line}

Thanks to the way our axioms are structured, we can both extend our 1D line as far as we want and subdivide it as finely as we want.

Let's go back to our line from Figure 10, where B is the midpoint of A and C.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_1d_extend.pdf}
\captionof*{figure}{Figure 12: Extending a line past its end point.}
\end{minipage}\end{center}

\textbf{Extending past C:} Have the Observer create a new point P. Now make the same two decisions we made in \hyperref[space_from_reason_alone:the-first-line]{\color{black}Section 12}, only this time make \emph{C} the midpoint of B and P.

\[
B \mathrel{-} C \mathrel{-} P
\]

\[
C \mathrel{-} B \mathrel{-} (B,P)
\]

So \(AB = BC = CP\), and we've extended our line by exactly one unit!

You can keep repeating this indefinitely past C, or turn it around and do it past A by making A the midpoint of B and a new point.

As a side note, this gives us various interesting models for ``numbers'' that do not cleanly map onto our normal concepts of ``integers.'' There are various things we could choose to ``count'' in this model:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The number of distinct Entities.
\item
  The number of equal differences (3, but each one is actually a separate difference with a particular spatial relationship).
\item
  The \emph{order} of equal differences (AB is the first, BC is the second, CP is the third, and so on).
\item
  The total ``size'' between two points (AB is 1 unit ``wide,'' AC is 2 units ``wide,'' AP is 3 units ``wide,'' etc.)
\end{enumerate}

And for 2, 3, and 4 above, they can all be reversed---you can start from A and go the other direction. You could \emph{choose} to reason about those reversed relationships as ``negative numbers,'' but that's a pretty arbitrary way to think about it. If you want to reason about real universes, there is much more meaning and simplicity in just reasoning about points and differences between them than there is in trying to fix the whole universe into the limited concept of ``integers.''

These four ways of thinking about this system as ``numbers'' are just the most limited four initial suggestions; it is my present belief that all real mathematics that could actually describe our shared universe can be derived from these concepts of entities, similarity, and differences. The above just shows some of the most limited ways one could use it.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_1d_halve.pdf}
\captionof*{figure}{Figure 13: Subdividing AB into smaller segments.}
\end{minipage}\end{center}

\textbf{Subdividing (exact halving):} Pick any segment on the line that doesn't already have a midpoint, say AB. Have the Observer create a new point H. This time, make the \emph{new} point the midpoint.

\[
A \mathrel{-} H \mathrel{-} B
\]

\[
H \mathrel{-} A \mathrel{-} (A,B)
\]

Repeating this cuts segments into halves, quarters, eighths, and so on, to arbitrary precision.

Now, you might be wondering, ``Okay, but what if I want \emph{thirds}?'' Well, see \hyperref[space_from_reason_alone:appendix-a-how-do-i-get-thirds-in-a-single-dimension]{\color{black}Appendix A} for how to do that! There are also lots of other exact relationships you could derive. You could, in fact, choose to use \emph{any} of those as your basis of unit distance or other calculations. We just chose midpoints and halving because it's the simplest to explain and build the foundations of the universe with.

\subsection*{14. Perpendicular Points}\label{space_from_reason_alone:perpendicular-points}
\addcontentsline{toc}{subsection}{14. Perpendicular Points}

Okay, now we have our one-dimensional reference frame, and a one-dimensional ruler if we want it. Now, how do we expand this into multiple dimensions?

Well, first we need a point that we know \emph{can't} be on the 1D line.

Starting from our 1D reference frame, we create a point D with these two relationships:

\begin{itemize}
\tightlist
\item
  \(BD = AB\)
\item
  \(AD = CD\)
\end{itemize}

Those two decisions give us the complete Ordering of these four points:

\[
AB = BC = BD < AD = CD < AC
\]

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_2d_point_d.pdf}
\captionof*{figure}{Figure 14: Point D is forced to be perpendicular to AC, right at B.}
\end{minipage}\end{center}

This lets us define a new term:

\textbf{Perpendicular}: when B is the exact midpoint of A and C, a point D off line A --- B --- C is perpendicular to AC at B if AD = CD.

Now, why is D \emph{guaranteed} to be off the entire line A --- B --- C? The simplest explanation is:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  D is a new point distinct from B (the unique midpoint of A and C).
\item
  A and D are equally as different as C and D are (AD = CD).
\end{enumerate}

So even without deciding that \(BD = AB\), D \emph{can't} be on the line. B is the only point on that line equally similar to A and C.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_2d_d_locus.pdf}
\captionof*{figure}{Figure 15: Everywhere that D could be with just those relationships.}
\end{minipage}\end{center}

You can see that in any number of dimensions, the one place D \emph{cannot} be is on the line. Another thing you can see is that everywhere it \emph{could} be is somewhere that we would consider ``perpendicular'' to the line A --- B --- C when thinking of normal geometry.

\subsubsection*{14.1 Perpendicular Concepts}\label{space_from_reason_alone:perpendicular-concepts}
\addcontentsline{toc}{subsubsection}{14.1 Perpendicular Concepts}

If these are just ``entities'' we are reasoning about, what does it look like to reason about an entity that is perpendicular to another?

What we need here are two \emph{logically independent factors} to compare.

Think of your own personal scale of enjoyment---a continuous gradient from \emph{dislike} through \emph{neutral} to \emph{like}, subdividable as finely as you want---applied to two completely unrelated everyday things: soup and forests.

Consider four possible versions of your preferences:

\begin{itemize}
\tightlist
\item
  \textbf{A:} Dislike soup, neutral on forests
\item
  \textbf{B:} Neutral on soup, neutral on forests
\item
  \textbf{C:} Like soup, neutral on forests
\item
  \textbf{D:} Neutral on soup, like forests
\end{itemize}

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./soup_forests_perp.pdf}
\captionof*{figure}{Figure 16: Soup and forests have zero overlap, keeping D balanced
between A and C (AD = CD, perpendicular).}
\end{minipage}\end{center}

Let's explain some of those difference relationships:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  AB = BC: You can see that the difference between ``neutral about soup'' and ``like soup'' is the same difference as ``neutral about soup'' and ``dislike soup.''
\item
  AD = CD: The difference between liking soup and liking forests is the same as the difference between disliking soup and liking forests. (How you feel about forests is independent of how you feel about soup. That is, liking forests doesn't lean you toward liking or disliking soup.)
\item
  BD = BC: The \emph{amount} that I ``like'' forests can be measured in the same way as the amount that I ``like'' soup.
\item
  BD \textless{} AC: The range of feelings I can have about soup is greater than the range of feelings I can have about forests. (True because this diagram doesn't let you dislike forests.)
\end{enumerate}

That's not every single difference relationship, just a few to help you get the sense of how the reasoning works.

What would it look like if we have two concepts that are different, but not fully perpendicular? Well, imagine that instead, we compared stew and soup. If you have a feeling about stew, that probably influences your feeling about soup.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./soup_stew_tilted.pdf}
\captionof*{figure}{Figure 17: Related tastes like soup and stew lean toward each other (CD
\textless{} AD, tilted rather than perpendicular).}
\end{minipage}\end{center}

As you can see, liking stew and liking soup are related concepts---you get closer to liking soup as you walk up the stew scale. (But wait, what about if you dislike stew? Well, getting ahead of ourselves a bit, but that diagonal line goes down below the A --- B --- C line and you get closer to disliking soup the more you dislike stew, too.)

So that gives us some idea of what perpendicular and non-perpendicular \emph{reasoning} would be.

\subsubsection*{14.2 The Logic of Shared Midpoints}\label{space_from_reason_alone:the-logic-of-shared-midpoints}
\addcontentsline{toc}{subsubsection}{14.2 The Logic of Shared Midpoints}

The one thing we haven't yet explained, in terms of pure reason, is why B would be \emph{shared} between the concept of ``soup'' and ``forests.'' Like, why would B be the \emph{same point} on both lines?

Really there does have to be some common shared concept right at that neutral point in order for the two axes to cross. In this case, instead of saying ``neutral,'' it's probably more accurate to say ``no feeling.'' You can have ``no feeling'' about both soup and forests, and it's the same concept.

This actually gives us an interesting principle about what the ``neutral point'' of a dimension actually is:

\textbf{Neutral Point}: When we construct a new independent dimension, its neutral point is the state in which the difference represented by that dimension is absent.

When you have a normal X,Y grid and either X or Y is 0, that's what that 0 means.

\subsubsection*{14.3 Our First Four Points Are Flat}\label{space_from_reason_alone:our-first-four-points-are-flat}
\addcontentsline{toc}{subsubsection}{14.3 Our First Four Points Are Flat}

Remember the diamond we could fold into a paper airplane in Figure 9? Can we do the same thing with our four points in Figure 14?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_2d_fold_bd.pdf}
\captionof*{figure}{Figure 18: Try folding along BD. B is still equally far from A and C,
but the relationship with \((A,C)\) changes.}
\end{minipage}\end{center}

Uh oh, the relationship with \((A,C)\) is no longer the one we specified. Also, A, B, and C are no longer straight, and we guaranteed they were straight in \hyperref[space_from_reason_alone:the-first-line]{\color{black}Section 12}.

So our four points are already guaranteed to be in \emph{exactly} two dimensions.

\subsection*{15. Four Directions: The Two-Dimensional Reference Frame}\label{space_from_reason_alone:four-directions-the-two-dimensional-reference-frame}
\addcontentsline{toc}{subsection}{15. Four Directions: The Two-Dimensional Reference Frame}

Before point D existed, there was no concept of ``up'' or ``down'' or ``above'' or ``below'' or ``horizontal'' or ``vertical.'' After D exists, we know that our one-dimensional reference frame represents a certain ``direction'' and D is in \emph{one} perpendicular direction. We could say that ``up'' is defined, but not ``down.''

So let's create our fifth point E and make B the exact midpoint of D and E, just like we did when we extended our ruler in \hyperref[space_from_reason_alone:the-one-dimensional-ruler-extending-and-subdividing-the-1d-line]{\color{black}Section 13}.

\[
D \mathrel{-} B \mathrel{-} E
\]

\[
B \mathrel{-} D \mathrel{-} (D,E)
\]

That gives us our second straight 1D line D --- B --- E, perpendicular to our first line A --- B --- C, directly at B!

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_2d_point_e.pdf}
\captionof*{figure}{Figure 19: Four directions.}
\end{minipage}\end{center}

Since we can extend or subdivide both of those lines (in the same way that we could extend or subdivide the one-dimensional ``ruler'') we now have our classic X and Y axes for a two-dimensional universe: our two-dimensional reference frame!

\subsection*{16. The First Point on Our Grid}\label{space_from_reason_alone:the-first-point-on-our-grid}
\addcontentsline{toc}{subsection}{16. The First Point on Our Grid}

\emph{Note: The remaining Sections of \hyperref[space_from_reason_alone:part-ii.-constructing-space]{\color{black}Part II} are written by GPT-6.3 Astra based on many rounds of previous work by me and Gemini 4 Neon. From this point forward most of the logic is similar to other derivations of geometry, although it does specially show how to use our system to accomplish these standard steps. Exception: \hyperref[space_from_reason_alone:why-three]{\color{black}Section 21} was written by me.}

Okay, now we have two rulers that both use the same unit of measurement. How do we use them to put a point somewhere that isn't on \emph{either} ruler?

Let's say I want to go one step to the right and one step up from B. I already have C, which is one step to the right, and D, which is one step up. How do I get the fourth corner of that square?

Well, let's just create it! We'll call it R. What do we have to decide about R?

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(CR = DR = BC = BD\). That gives us four equal sides.
\item
  \(BR = CD\). That gives us two equal diagonals.
\end{enumerate}

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_2d_square.pdf}
\captionof*{figure}{Figure 20: (a) The four corners of our square. (b) How R relates to A
and E.}
\end{minipage}\end{center}

Why did we bother to say that \(BR = CD\)? Well, try folding the square along CD, just like our paper airplane. Did you change the length of any of the four sides? No! But you brought R closer to B, and now \(BR < CD\).

Now look at Figure 20(b). Did you notice that we never said \emph{anything} about how R relates to A or E? Could I decide, for example, that R was more similar to A than to E?

No.~There's only one place I can put R in the drawing and have my four equal sides and two equal diagonals. And with R there, \(AC < AR = ER\).

In fact, there's only one way left to rank \emph{all} the differences among our six points. In our usual way of writing coordinates, R is the point \texttt{(1,\ 1)}.

\subsubsection*{16.1 Another Way to Make the Square}\label{space_from_reason_alone:another-way-to-make-the-square}
\addcontentsline{toc}{subsubsection}{16.1 Another Way to Make the Square}

Look at Figure 20(a) again. Where would we put the mark for \((B,R)\)? Halfway between B and R. But that's also \emph{exactly} halfway between C and D!

So what if we just created R and made \((B,R)\) the midpoint of C and D, using the same two decisions we made in \hyperref[space_from_reason_alone:the-first-line]{\color{black}Section 12}?

\[
C \mathrel{-} (B,R) \mathrel{-} D
\]

\[
(B,R) \mathrel{-} C \mathrel{-} (C,D)
\]

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_2d_square_midpoints.pdf}
\captionof*{figure}{Figure 21: The marks for \((C,D)\) and \((B,R)\) fall in exactly the
same place.}
\end{minipage}\end{center}

Now we know exactly where R is. In the drawing, start at B and go to the middle of CD. Keep going just as far in the same direction and there's R!

What's interesting here is that these are really two ways of making \emph{the same decision}. Once we have our reference frame, giving the figure four equal sides and two equal diagonals forces the marks for \((B,R)\) and \((C,D)\) to fall in exactly the same place. And putting those marks in the same place forces the four sides to be equal and the two diagonals to be equal!

And how many points did we have to create where the diagonals cross? None!

\subsection*{17. Making Our Reference Frame Into an Actual 2D Grid}\label{space_from_reason_alone:making-our-reference-frame-into-an-actual-2d-grid}
\addcontentsline{toc}{subsection}{17. Making Our Reference Frame Into an Actual 2D Grid}

Let's go back to our first square in Figure 20(a). We got to R by going one step to the right and one step up from B.

What if I want to go \emph{two} steps to the right and just one step up?

Well, that's easy. I already went one step to the right from D to R. Just extend that line one more step, like we did with our ruler! Let's call the point we get T.

But what if I hadn't made R? Do I have to construct a whole bunch of squares to get to the point I want?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_2d_reach_plane.pdf}
\captionof*{figure}{Figure 22: Two ways to get to T, the point \texttt{(2,\ 1)}. Did we
actually need R?}
\end{minipage}\end{center}

Look at Figure 22(b). On our horizontal ruler, go two steps to the right of B to get C₂. On our vertical ruler, go one step up. We're already there at D.

Now here's a funny thing to do. Go \emph{twice as far} as you wanted to go on each ruler. That puts us at C₄ and D₂. Create a point exactly halfway between C₄ and D₂.

Where did we end up? Right back at T!

How do we know? Put one finger on B and another on D₂. Now move both fingers halfway toward C₄. Where did they end up? On C₂ and T. Your fingers are still one directly above the other, but they're only half as far apart. So T is exactly one step above C₂.

Try the same thing starting with your fingers on B and C₄ and going halfway toward D₂. You'll find that T is exactly two steps to the right of D. And what did we have to know about R to do any of that? Absolutely nothing.

(If you're wondering why that trick with your fingers always works in the space we've built, see \hyperref[space_from_reason_alone:flatness]{\color{black}Section 42}.)

You can do this in any of the four quadrants. Extend A --- B --- C left and right and D --- B --- E up and down as far as needed, and subdivide them as finely as you want. Pick a mark on each ruler, go twice as far from B in each direction, and take the midpoint between the results. If you only want to go in one direction, of course, you already have the point on the ruler.

\subsubsection*{17.1 Can We Always Keep Going?}\label{space_from_reason_alone:can-we-always-keep-going}
\addcontentsline{toc}{subsubsection}{17.1 Can We Always Keep Going?}

What if I did this \emph{both} ways? I extended the line from D through R and created T. Then I decided to put a point halfway between C₄ and D₂. Do I get another point?

No.~I find out something about T! It's the midpoint of C₄ and D₂.

Remember, creating a new point doesn't change a single relationship between the points we already have. For example, I could have created T before I'd even thought of C₄. Creating C₄ later doesn't move T.

So, can I ever run out of room to put a new point?

Well, take any two of our points. If we don't already have a point halfway between them, we can put one there. We know that because in the drawing from \hyperref[space_from_reason_alone:the-euclidean-representation-theorem]{\color{black}Section 37.1} we can leave every point exactly where it is and put a dot halfway between those two. The other half of that theorem tells us that the Similarity answers we get from the new drawing are all consistent.

And how do I know there's always \emph{some} pair that doesn't already have a midpoint? Think about whichever two points are closest together. If there were a point halfway between them, they wouldn't be the closest points!

Of course, the Observer doesn't have to go looking for the two closest points in the universe. I'm just pointing out that as long as there are only finitely many points, we can always create another one.

\subsection*{18. Which Side of the Line?}\label{space_from_reason_alone:which-side-of-the-line}
\addcontentsline{toc}{subsection}{18. Which Side of the Line?}

Okay, now we know how to put a point two steps to the right and one step up. But suppose I just \emph{showed} you T. How would you know it was to the right of B? For that matter, how would you know which way ``right'' was?

Well, which end of our horizontal ruler did we decide to call ``right''? C. Which end did we call ``left''? A.

Now remember the very first question about Similarity we asked back in \hyperref[space_from_reason_alone:similarity]{\color{black}Section 5}? Is a banana more similar to an apple or a zebra?

Take any point P in our plane, other than the four ends of our reference frame. Let's ask that exact same question about P, twice.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Is P more similar to A or C?} If \(PA < PC\), it's on the left. If \(PC < PA\), it's on the right. If \(PA = PC\), it's on the vertical axis D --- B ---

  \begin{enumerate}
  \def\labelenumii{\Alph{enumii}.}
  \setcounter{enumii}{4}
  \tightlist
  \item
  \end{enumerate}
\item
  \textbf{Is P more similar to D or E?} If \(PD < PE\), it's above AC. If \(PE < PD\), it's below AC. If \(PD = PE\), it's on the horizontal axis A --- B --- C.
\end{enumerate}

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./nine_orientations.pdf}
\captionof*{figure}{Figure 23: The nine possible pairs of answers to those two questions.}
\end{minipage}\end{center}

Try it with T. It's more similar to C than to A, and more similar to D than to E. So it's in the upper right quadrant. How about R? Exactly the same answers! I know which \emph{quadrant} those two points are in. How would I tell them apart? Well, R is equally similar to D and C. But T is more similar to C than to D!

Each question has three possible answers. Put the answers together and you get nine possibilities---four quadrants, the four directions along the axes, and one very interesting point right in the middle where \emph{both} answers are ``equally similar.''

We already have that point. It's B.

Now, what would happen if we created \emph{another} point that gave us those exact same two answers?

\subsection*{19. Building the Three-Dimensional Reference Frame}\label{space_from_reason_alone:building-the-three-dimensional-reference-frame}
\addcontentsline{toc}{subsection}{19. Building the Three-Dimensional Reference Frame}

Well, we already did this once! Remember how we got off the line A --- B --- C? We created a point D that was equally similar to A and C. The only point on the line that could give us that answer was B. And D couldn't be B.

Let's go back to our five-point cross and do the same thing again. This time we'll create a point F and make two decisions about it.

\[
AF = CF
\]

\[
DF = EF
\]

Look at Figure 23. Where in that whole picture can you put F?

Nowhere! The only point in that plane equally similar to both ends of each axis is B.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_3d_ortho_axes.pdf}
\captionof*{figure}{Figure 24: (a) F gives us a third dimension. (b) G gives us the opposite
direction along that same axis.}
\end{minipage}\end{center}

Turn the paper so you're looking at it edge-on. F can come straight out of the paper at B, at a right angle to \emph{both} axes. That's how we get our third dimension.

How far out of the paper? Well, we haven't said! Let's make \(BF = AB\) so we can use the same unit on all three rulers. That's Figure 24(a).

Now create G and make B the exact midpoint of F and G, just like we did with D and E in \hyperref[space_from_reason_alone:four-directions-the-two-dimensional-reference-frame]{\color{black}Section 15}.

\[
F \mathrel{-} B \mathrel{-} G
\]

\[
B \mathrel{-} F \mathrel{-} (F,G)
\]

How many differences are there between those seven points? Twenty-one. How many different \emph{sizes} do we have to keep track of here?

Three! We have six equal arms like \(AB\), twelve equal diagonals like \(AD\), and three equal differences all the way across the frame, \(AC = DE = FG\).

\subsection*{20. Building a Three-Dimensional Grid}\label{space_from_reason_alone:building-a-three-dimensional-grid}
\addcontentsline{toc}{subsection}{20. Building a Three-Dimensional Grid}

Let's go back to the first square we made in Figure 20. What if I want a point one step directly above R, in the direction of F?

Well, R is already one step to the right and one step up on our piece of paper. So I could tell you to go one step in each of three directions. But there's a much simpler way to think about it. How many directions do I need to get from B to R?

\emph{One.} I can go straight from B to R!

So let's use B --- R as one ruler and B --- F as the other. Now we're right back to our problem in \hyperref[space_from_reason_alone:making-our-reference-frame-into-an-actual-2d-grid]{\color{black}Section 17}.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Extend B --- R to P, with R the exact midpoint of B and P. Extend B --- F to Q in just the same way.
\item
  Create S exactly halfway between P and Q.
\end{enumerate}

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_3d_grid.pdf}
\captionof*{figure}{Figure 25: The midpoint S of PQ is one step above R, at
\texttt{(1,\ 1,\ 1)}.}
\end{minipage}\end{center}

Look at the triangle B --- P --- Q. R and S are the midpoints of two of its sides. So going from R to S takes us in the direction of F, exactly half as far as going from B to Q. That's the one step we wanted!

We could have started with \emph{any} point on our 2D grid. We could have gone two steps below it by putting Q four steps from B in the direction of G. And we can subdivide all three rulers just as finely as we want to.

In other words, if I tell you how precisely I want to locate something, you can make the grid fine enough to do it. And if I come back tomorrow and say, ``Actually, I need it ten times as precise,'' you can keep right on going without changing any of the positions you already established.

\subsubsection*{20.1 Which Side of the Plane?}\label{space_from_reason_alone:which-side-of-the-plane}
\addcontentsline{toc}{subsubsection}{20.1 Which Side of the Plane?}

Ask our two Similarity questions from \hyperref[space_from_reason_alone:which-side-of-the-line]{\color{black}Section 18} about S. You get exactly the same answers you got for R! In fact, \emph{every} point on the third axis gives us the same two answers we got for B.

So we need one more question. \textbf{Is the point more similar to F or G?}

Let's call the direction of F ``above'' the plane and the direction of G ``below'' it. So S is above the plane, because it's more similar to F. R is equally similar to F and G, so it's in the plane. As usual, we don't have to ask F or G which way it is. We picked them to \emph{define} those directions.

That gives us three questions with three possible answers each, or 27 different combinations. Eight of those are the 3D equivalent of our four quadrants, called ``octants.'' What are the other 19? Well, twelve are the four quadrants in each of our three coordinate planes, six are the directions along the axes, and one is still B.

\subsection*{21. Why Three?}\label{space_from_reason_alone:why-three}
\addcontentsline{toc}{subsection}{21. Why Three?}

Nothing in our axioms says we have to stop at three dimensions. I could create a new point equally similar to A and C, to D and E, and to F and G. The only place in our three-dimensional space that satisfies all three conditions is already occupied by B. So the new point would give us a fourth dimension, and we could go on doing this indefinitely. So why is the space we experience limited to three dimensions?

Well, I can't prove that, but I do have a thought as to why the Observer might \emph{choose} to limit space to three dimensions.

Remember that a Similarity comparison requires three objects? Well, three-dimensional space is the first time you have three \emph{axes}. It lets the Observer reason about a question like ``is the Y more similar to the X or the Z?''

\subsubsection*{21.1 An Intuitive Exercise}\label{space_from_reason_alone:an-intuitive-exercise}
\addcontentsline{toc}{subsubsection}{21.1 An Intuitive Exercise}

Look at a corner of the ceiling, where two walls meet. Hold a pencil vertically in front of you, point down, parallel to the vertical line where the two walls meet.

Now tilt the pencil so the tip goes to the left. Which edge of the ceiling is the pencil more similar to, in terms of its direction? Now tilt the pencil so the tip goes to the right of the vertical line.

You can tell which way the pencil is tilted just by looking at three \emph{lines}. Even if you knew \emph{nothing else} about the universe, you could actually use those three lines to reason about:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  How your pencil is tilted.
\item
  Where your pencil is.
\item
  The shape of your pencil.
\end{enumerate}

In other words, you don't have to personally reason about the location of every point in the universe just to know where something is. You only have to reason about the relationship of those three lines and then you can compare that to your pencil.

\section*{Part III. The Laws of Logical Consistency}\label{space_from_reason_alone:part-iii.-the-laws-of-logical-consistency}
\addcontentsline{toc}{section}{Part III. The Laws of Logical Consistency}

What is the logical system that allows us to actually do what we just did?

\subsection*{22. The Nature of Truth}\label{space_from_reason_alone:the-nature-of-truth}
\addcontentsline{toc}{subsection}{22. The Nature of Truth}

We are about to lay down a system of logic. Before we do so, there is one point that we have to make that seems obvious, but must be said:

\textbf{Truth}: There is no truth or knowledge other than the Observer's decisions.

In traditional logic, it is often said ``there are no unstated premises.'' I believe the formulation here is more precise and useful.

This principle comes \emph{before} the axiom of Existence.

There is a corollary that is important to state to understand the nature of logic itself: changing a decision also requires a decision.

\textbf{Persistence of Truth}: Any decision by the Observer remains true unless the Observer decides to cancel it.

For the purposes of our logical arguments, we assume the Observer never decides to cancel the axioms. Thus, decisions build upon each other.

\subsection*{23. The Logic of Space}\label{space_from_reason_alone:the-logic-of-space}
\addcontentsline{toc}{subsection}{23. The Logic of Space}

At this point, it is worth discussing how the fundamental nature of logic interacts with the axioms we are about to lay out, to help us understand certain things.

At no point have we laid down a rule that says the Observer \emph{must} follow our axioms. In fact, at any time, the Observer \emph{could} choose to make a decision that violates any of these axioms. After all, the fundamental power we gave the Observer is the power of decision.

Instead, what we are saying is: the Observer \emph{chooses} to follow the axioms because the axioms we are about to explain enable \emph{logic itself}, and as we have shown above in \hyperref[space_from_reason_alone:part-ii.-constructing-space]{\color{black}Part II}, thus create space as we experience it. In other words, space is constructed the way that it is because it is \emph{logical}.

In every attempt I made to dispense with these axioms, including the ones we are about to lay out, the universe or some part of it \emph{became unknowable}. You couldn't figure out where some point \emph{was}, or you got yourself into ``dead ends'' where you couldn't put down new points, or some other trouble.

Interestingly, this gets us into the Observer's \emph{values} to a certain degree. Values are what guide its intentions, and can help explain logic and illogic themselves.

Here are the first values we will lay out for the Observer:

\textbf{Knowledge}: The Observer values things being knowable over things being unknowable.

\textbf{Freedom}: The Observer values Freedom (defined, for this paper only, as the ability to keep creating Entities in order to have more that is knowable) over Restriction (defined as any state that would prevent the creation of further Entities or make something about Entities unknowable).

These are, interestingly, principles that are senior to logic. They explain ``why logic,'' at least in the context of creating space. Together these give us a key \emph{intention} that the Observer has that we have to assume if we want to make our arguments at all:

\textbf{A Logical Universe}: The Observer intends to create a logical universe.

Given that you can see around you right now the location, direction, and form of things, it would seem that you do live in a universe where those things are knowable.

This explains \emph{why} the Observer makes all the decisions we are about to lay out: they provide a logical universe.

\subsection*{24. Transitivity}\label{space_from_reason_alone:transitivity}
\addcontentsline{toc}{subsection}{24. Transitivity}

Let's start with the problem of circular reasoning.

To help us understand this, imagine that you have three people---Alice, Bob, and Zed---and you want to rank their heights. There is an \emph{illogical} way you can try to do this. You could say Alice is shorter than Bob, Bob is shorter than Zed, and Zed is shorter than Alice.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./circular_reasoning.pdf}
\captionof*{figure}{Figure 26: Circular reasoning---Zed can't be two heights at once.}
\end{minipage}\end{center}

In other words, if Zed is taller than Bob, and Bob is taller than Alice, then Zed \emph{must} be taller than Alice.

Now think about that in terms of Similarity. What if I told you:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Silence is more like a whisper than speech.
\item
  Silence is more like speech than a shout.
\item
  Silence is more like a shout than a whisper.
\end{enumerate}

All of a sudden, silence has become unknowable. We can rule all of this out with one new axiom:

\textbf{Transitivity}: If A is at least as similar to B as it is to C, and at least as similar to C as it is to D, then A must be at least as similar to B as it is to D.

By ``at least as similar'' we mean either more similar or equally similar.

In other words, for any four Entities A, B, C, and D:

\begin{itemize}
\tightlist
\item
  If \(B \leftarrow A \mathrel{-} C\) and \(C \leftarrow A \mathrel{-} D\), then \(B \leftarrow A \mathrel{-} D\).
\item
  If \(B \mathrel{-} A \mathrel{-} C\) and \(C \mathrel{-} A \mathrel{-} D\), then \(B \mathrel{-} A \mathrel{-} D\).
\item
  If \(B \mathrel{-} A \mathrel{-} C\) and \(C \leftarrow A \mathrel{-} D\), then \(B \leftarrow A \mathrel{-} D\).
\item
  If \(B \leftarrow A \mathrel{-} C\) and \(C \mathrel{-} A \mathrel{-} D\), then \(B \leftarrow A \mathrel{-} D\).
\end{itemize}

\subsection*{25. Selection}\label{space_from_reason_alone:selection}
\addcontentsline{toc}{subsection}{25. Selection}

Before we continue, we have to clarify one thing. Remember when we said that Entities have no inherent identity, and our labels are just a convenience? That applies to all of our axioms. In particular:

\textbf{Selection}: When the Observer considers multiple Entities, it considers them all simultaneously, with no inherent order.

In other words, it doesn't ``first consider the similarity of B to A and Z and then consider the similarity of A to B and Z.'' There is \emph{no sequence} in those considerations. They are logically simultaneous.

For example, asking whether A is more similar to B or C is the very same question as asking whether A is more similar to C or B. If A favors B, it favors B whichever way I ask.

Surprisingly, that property \emph{is necessary} for all the rest of our axioms to be valid, and so I had to state it here.

\subsection*{26. Collections of Collections}\label{space_from_reason_alone:collections-of-collections}
\addcontentsline{toc}{subsection}{26. Collections of Collections}

Collections can also contain other Collections.

A Collection of Collections would be written like \(((A,B), (C,D))\).

A few clarifications are necessary:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Collections Act Like Entities}: Collections can be treated as though they were Entities and be put into Collections. In this way, a Collection can actually contain any number of Entities.
\item
  \textbf{Defining ``Distinct''}: Remember that the two members must be distinct. You cannot have two ``copies'' of the same Entity in one Collection (that doesn't make sense---that would require the Observer knowing the copy exists, which inherently creates another entity). Note: Collections act like Entities, and \((A,B)\) is \emph{not} distinct from \((A,B)\).
\item
  \textbf{Order Doesn't Matter}: \((A,B)\) and \((B,A)\) are the same Collection.
\item
  \textbf{Shared Entities}: Two different Collections \emph{may} have Entities in common. For example, it is perfectly fine for the Collections \((A,B)\) and \((B,C)\) to exist and even be in one collection together, like \(((A,B),(B,C))\).
\end{enumerate}

How many times can you do this? Well, how many sets of parentheses can you write? There's no particular limit. Any Collection we actually consider has to be one we could finish writing down.

It's worth noting that I \emph{believe} we could have written the axiom of Collection to say that any number of Entities may be in a Collection (not just two), but limiting it to two and then requiring Collections to be ``nested'' inside each other makes reasoning about Collections simpler and makes it simpler to express most of our following axioms.

\subsection*{27. Similarity of Collections}\label{space_from_reason_alone:similarity-of-collections}
\addcontentsline{toc}{subsection}{27. Similarity of Collections}

Remember the question we asked in \hyperref[space_from_reason_alone:collection]{\color{black}Section 7}? Is a date more similar to an apple and a banana considered together, or to a zebra?

Well, we can ask that same sort of question about \emph{three Collections}. Is \((C,D)\) more similar to \((A,B)\) or to \((E,F)\)?

How much freedom does the Observer have in answering a question like that? Let's start with a slightly simpler example.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./collection_conflict.pdf}
\captionof*{figure}{Figure 27: If a banana and a date are each more like an apple than a
zebra, how can they be more like a zebra when you consider them
together?}
\end{minipage}\end{center}

What are the rules that prevent such illogical decisions from being made? This is what the coming sections will cover.

\subsection*{28. Participation}\label{space_from_reason_alone:participation}
\addcontentsline{toc}{subsection}{28. Participation}

Before we answer the question in Figure 27, there's something a little more fundamental we have to work out. Which questions can we \emph{ask}?

For example, is \((A,B)\) more similar to A or to B?

Count how many Entities we actually created in order to ask that question. Two! Considering A and B together didn't create a third Entity. And remember that it takes \emph{three} Entities to ask a Similarity question.

On the other hand, what if I asked you whether \((A,B)\) is more similar to A or to C? Now we \emph{do} have three Entities: A, B, and C. Thus, it should be possible (and is) to reason about how similar \((A,B)\) is to A vs C.

What's the rule that tells us which comparisons are ``allowed?'' Well, let's call each Entity or Collection in a Similarity question a ``participant,'' and then we can set this axiom:

\textbf{Participation}: A Similarity comparison requires the participation of three distinct individual (non-Collection) Entities, one from each distinct participant.

In other words, you have to have at least three distinct real Entities for \emph{any} comparison. There has to be at least one Entity from each participant, and the three have to be distinct Entities (not two of the same one).

So, you \emph{can't} compare \((A,B)\) to A and B. There are only two distinct Entities.

You can't compare \((A,B)\) to \((A,B)\) and C. There are only two distinct \emph{participants}.

On the other hand, totally fine to compare \((A,B)\) to B and C, because you can pick out A, B, and C separately from the three participants.

So, what if we want to compare \(((A,B),C)\) to A and C? Here's how that ends up working:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  We select \((A,B)\) from \(((A,B),C)\).
\item
  That's a Collection, not an individual Entity, so we select B from \((A,B)\).
\item
  Now, we have B, A, and C.
\end{enumerate}

This isn't so much a reasoning process the Observer goes through. It's more us here clarifying in the paper which comparisons are \emph{impossible} due to how the axiom of Similarity is fundamentally constructed, and then setting a rule about our \emph{axioms}:

\textbf{Axioms and Participation}: Axioms about Similarity comparisons only apply when every Similarity comparison they involve is possible per Participation.

If we can select three distinct Entities, one from each of three distinct participants, we \emph{can} ask the question. Per Universal Similarity, it has exactly one answer. If we can't, it has no answer at all. That's different from answering ``equally similar.''

For example, in Figure 6 we can select B from B, A from A, and C from \((A,C)\). Does that mean we just ask whether A is more similar to B or C? Well, no! Picking out C tells us we can ask the question. We still have to consider \emph{all} of \((A,C)\) when we answer it.

\subsection*{29. Agreement}\label{space_from_reason_alone:agreement}
\addcontentsline{toc}{subsection}{29. Agreement}

Okay, so something is obviously wrong with Figure 27. But what, specifically? This leads us into our next axiom:

\textbf{Agreement}: If both members of a Collection give the same answer to a Similarity question, the Collection gives that answer. If one member is equally similar to both alternatives, the Collection gives the other member's answer.

In other words, if both of \((B,C)\) are more similar to A than Z, then \((B,C)\) is more similar to A. But if B is equally similar to A and Z, then we go with C's answer.

So, when both members can answer the question, the \emph{only} situation in which Agreement leaves the Collection's answer up to the Observer is when either:

\begin{itemize}
\tightlist
\item
  B is more similar to A and C is more similar to Z
\item
  B is more similar to Z and C is more similar to A.
\end{itemize}

(That is, when they are similar to opposite items.) However, other axioms may also prevent those decisions, as we go.

The problem with the example in Figure 27 is that the Banana and the Date are \emph{both} more similar to the Apple, and so the Collection \emph{can't} be more similar to the Zebra.

Notice that in Figure 6 it's A that is answering the question. \((A,C)\) is one of the things we're asking A \emph{about}. Agreement doesn't give us that answer.

\subsection*{30. Equal Contribution}\label{space_from_reason_alone:equal-contribution}
\addcontentsline{toc}{subsection}{30. Equal Contribution}

Let's say Alice and Bob are on a committee considering two proposals, P and Q. Alice favors P and Bob favors Q. So we have \(P \leftarrow A \mathrel{-} Q\) and \(P \mathrel{-} B \rightarrow Q\).

The committee is \((A,B)\) (Alice and Bob together). Since Alice and Bob disagree, Agreement doesn't tell us what the committee thinks. Let's say I decide that the committee favors both proposals equally.

\[
P \mathrel{-} (A,B) \mathrel{-} Q
\]

Now, if I'm Alice's friend, I might instead think of it as ``Alice and the Committee.'' That would be \((A,(A,B))\). The way that Agreement works, if I'm the Observer, that means I must choose \(P \leftarrow (A,(A,B)) \mathrel{-} Q\). (Which makes sense, I value Alice's opinion equally with how I value the Committee's opinion.)

If I'm Bob's friend, I might think of it as ``Bob and the Committee,'' \((B,(A,B))\). Per Agreement, that gives me \(P \mathrel{-} (B,(A,B)) \rightarrow Q\).

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./grouping_committee.pdf}
\captionof*{figure}{Figure 28: Alice and the committee give us one answer. Bob and the same
committee give us the opposite answer.}
\end{minipage}\end{center}

How many Alices are there on the left side of Figure 28? Just one! I considered Alice's opinion and I considered the opinion of a committee that Alice was on.

This gives us an intuitive understanding of our next axiom:

\textbf{Equal Contribution}: The two members of a Collection contribute equally to it.

By ``contribute'' we mean they have equal participation in any Similarity comparison (even if one collection is smaller or larger than the other).

If a member is itself a Collection, its two members share \emph{its} contribution equally, and so on.

\subsection*{31. Uniqueness of Collections}\label{space_from_reason_alone:uniqueness-of-collections}
\addcontentsline{toc}{subsection}{31. Uniqueness of Collections}

Another problem we have is that there are an infinite number of ways you could \emph{choose} to group the same Entities. However, some of those groupings are just the same Collection in a different form. We already know this for simple collections like \((A,B)\) vs \((B,A)\). How can we tell when two nested Collections are actually the same?

Yes, there is an axiom that handles this for us:

\textbf{Uniqueness of Collections}: Two Collections are the same Collection if and only if each individual Entity makes the same \emph{total contribution} to both.

So now, what is a ``total contribution?'' Well, basically, if we come across the same individual Entity more than once when looking over a whole collection, we ``add up'' all of its contributions.

\emph{(Note: It may sound like we are inventing arithmetic here for ``adding'' things, which would be outside of our axioms. However, there is a way to do this entirely \emph{without} arithmetic, that is covered more completely and formally in the \hyperref[formalized:title]{formal paper}. I just thought it was unnecessarily complex to describe it here---this ``total contribution'' concept is easier to understand.)}

To understand this, let's bring in Carol (C) to our committee. I could consider Carol's opinion together with the opinion of Alice and Bob's committee. Or I could consider the opinions of two committees, one with Carol and Alice on it and one with Carol and Bob on it. How much of a say does Carol get either way?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./grouping_contributions.pdf}
\captionof*{figure}{Figure 29: The width of each person's share shows how much of a say that
person has. Carol serves on both committees in the second example.}
\end{minipage}\end{center}

Here, each person gets the same amount of say in both groupings.

\begin{itemize}
\tightlist
\item
  In \((C,(A,B))\), Carol contributes as much as Alice and Bob together. Alice and Bob contribute equally.
\item
  In \(((C,A),(C,B))\), Carol contributes as much as Alice in the first committee and as much as Bob in the second. So again, Carol contributes as much as Alice and Bob together. And since the two committees contribute equally, so do Alice and Bob.
\end{itemize}

So yes, they're the same Collection. In fact, you couldn't put those two Collections together into a new Collection. Remember, the two members of a Collection have to be \emph{distinct}!

Anywhere we use one, we can write the other instead, even inside another Collection. It can't change which questions we can ask or any of the answers.

\subsection*{32. Separation}\label{space_from_reason_alone:separation}
\addcontentsline{toc}{subsection}{32. Separation}

Let's go back to Alice and Bob. If I asked you, ``Which one is Alice?'' you could point at the picture of Alice in Figure 28. But what if there were no pictures, just dots with no labels? That's what Entities are really like. Could you still tell Alice and Bob apart?

You could, actually: ask them about P and Q. Alice favors P and Bob favors Q. Even if they agreed about every other proposal ever made, \emph{one} question lets us tell them apart.

This gives us a concept that we have to define so that we can talk about it:

\textbf{Distinguishability}: Two participants are \textbf{distinguishable} if there is at least one Similarity question which they answer differently.

Remember that the Entities the Observer creates have \emph{no} inherent qualities. If there's absolutely nothing about any Similarity comparison that can ever tell them apart, they are \emph{the same Entity}. (In other words, there are not two Entities, there is only one.)

This gives us our next axiom:

\textbf{Separation}: Once there are at least three individual Entities in the universe, any two distinct individual Entities must be distinguishable.

Why three? Well, before there are three we can't ask any Similarity questions, so the rule doesn't make sense. (Note that this is one of the reasons the Observer has to exist---something has to be making a \emph{sequence} of decisions as the universe is constructed, otherwise you get inconsistencies when there are only one or two points.)

This is a requirement on the individual Entities the Observer creates. For Collections, we already have the rule in \hyperref[space_from_reason_alone:uniqueness-of-collections]{\color{black}Section 31}. (Two Collections can have different contributions and still give us exactly the same answers to every question we can ask about both of them, so Separation does not work the same way for them.)

\subsubsection*{32.1 Separation of Just Three entities}\label{space_from_reason_alone:separation-of-just-three-entities}
\addcontentsline{toc}{subsubsection}{32.1 Separation of Just Three entities}

There is a bit of a trick to apply Separation in a universe with just three Entities, because you can't \emph{ask} one Entity two different Similarity questions about other Entities in that universe. (Like, B can only say whether it's more similar to A or C.)

The trick here is that B actually has four participants it can compare itself to: A, C, \((A,C)\), \((B,C)\), \((A,B)\) and all sorts of Collections of Collections. So you can apply Separation that way.

\subsection*{33. Balance}\label{space_from_reason_alone:balance}
\addcontentsline{toc}{subsection}{33. Balance}

Now, let's put Carol on two committees, one with Alice and one with Bob. Alice favors P and Bob favors Q. Carol is equally in favor of P and Q.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./committee_agreement.pdf}
\captionof*{figure}{Figure 30: Our two committees and what they favor.}
\end{minipage}\end{center}

We can tell these two committees apart, because they have different opinions about P and Q.

Now I have a \emph{different} question. If I consider the two committees together, \(((A,C),(B,C))\), which of the two committees is that Collection more similar to?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./committee_comparison.pdf}
\captionof*{figure}{Figure 31: The two committees are themselves the members of the
Collection in the middle.}
\end{minipage}\end{center}

Just looking at that, it looks pretty obvious that the Collection in the middle is equally similar to both \((A,C)\) and \((B,C)\). We can see that when we look at it, none of our axioms actually \emph{say} that, yet. Thus, our next axiom:

\textbf{Balance}: A Collection is equally similar to its two members.

\subsection*{34. Affinity}\label{space_from_reason_alone:affinity}
\addcontentsline{toc}{subsection}{34. Affinity}

Now, let's take the exact same example we were working on in the Balance section, above, and ask a different question: is \((A,C)\) more similar to the Collection in the middle of Figure 31 or the committee on the right?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./committee_member_comparison.pdf}
\captionof*{figure}{Figure 32: This time we're asking \((A,C)\) the question.}
\end{minipage}\end{center}

That's a bit tougher, because Carol is in all three groups. You can't compare Carol to herself, but as long as you have three distinct Entities in three distinct participants, you \emph{can} compare Carol to Collections containing Carol, per Participation. (That can be hard to think about, but you can reason about it intuitively: are you and your friend together more similar to you and your mom or you and your dad?)

Well, to answer this, let's go back to Equal Contribution and analyze how much ``say'' each person has.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./committee_balance.pdf}
\captionof*{figure}{Figure 33: Carol has half the say in all three Collections, but Alice's
and Bob's say changes in the big Collection.}
\end{minipage}\end{center}

Okay, look at that figure. Is \((A,C)\) more similar to \(((A,C),(B,C))\) or to \((B,C)\)? Well, at least in \(((A,C),(B,C))\), Alice has \emph{some} say. She has \emph{no} say in \((B,C)\). And Carol's contribution is the same either way. So it looks like \((A,C)\) is pretty clearly more similar to \(((A,C),(B,C))\).

The interesting thing here, and the key point of this section is: \((B,C)\) would \emph{also} be more similar to the big group than it is to \((A,C)\). This is an example that helps us understand our next axiom:

\textbf{Affinity}: If the two members of a Collection are distinguishable, each is more similar to the Collection than it is to the other member.

\subsection*{35. Stability}\label{space_from_reason_alone:stability}
\addcontentsline{toc}{subsection}{35. Stability}

Let's say Alice, Bob, and Carol are trying to schedule a meeting. Each of them has a proposal for when the meeting should end. Those three proposals are our Entities A, B, and C.

Bob has one rule: he wants to get out of the meeting as early as possible. He wants to end by 9:00, but Alice wants to end at 10:40. Carol wants to end even later, at 11:00!

So if we ask Bob whose proposal he prefers, it's pretty obvious.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./stability_individuals.pdf}
\captionof*{figure}{Figure 34: Bob picks Alice. He gets out twenty minutes earlier.}
\end{minipage}\end{center}

What could I do to give Carol an advantage? Well, I could put Bob himself on a committee with her. Let's give them equal say by splitting their proposals down the middle. Thus, the committee proposes the meeting end at 10:00.

Now which proposal does Bob pick?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./stability_committee.pdf}
\captionof*{figure}{Figure 35: Now Bob picks the committee. He gets out at 10:00.}
\end{minipage}\end{center}

However, what if Bob only had a \emph{quarter} of the say on the committee? We could do that by making a Collection out of the committee and Carol: \(((B,C),C)\). Bob has half the say on the committee, but the committee itself only has half the say. So altogether Bob has a quarter of the say.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./stability_quarter.pdf}
\captionof*{figure}{Figure 36: Bob gets half of the committee's half.}
\end{minipage}\end{center}

Now that whole group's proposal is 10:30. That's still better than Alice's proposal, though.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./stability_quarter_comparison.pdf}
\captionof*{figure}{Figure 37: Bob still doesn't want Alice's proposal.}
\end{minipage}\end{center}

Now, let's do it one more time. Let's make yet another Collection with Carol, again.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./stability_eighth.pdf}
\captionof*{figure}{Figure 38: Bob now only has an eighth of the say.}
\end{minipage}\end{center}

This reduces Bob's say quite a bit, which makes the overall Collection's proposal 10:45.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./stability_eighth_comparison.pdf}
\captionof*{figure}{Figure 39: Bob goes back to picking Alice.}
\end{minipage}\end{center}

The important fact here is: we did not have to take away \emph{all} of Bob's say in order for him to go back to preferring Alice. We just had to reduce his say sufficiently in the Collection that he could eventually change his mind back to Alice.

The example demonstrates our final axiom:

\textbf{Stability}: If B is more similar to A than to C, consider C together with B. Then consider the resulting Collection together with C, and so on. At some finite step, B must be more similar to A than to the Collection.

In other words, if Bob favors Alice over Carol, at some point his own contribution to the Collection \emph{must} become small enough that he favors Alice again. It could happen the very first time, or it could take a million steps. In our example it took three.

\subsection*{36. Proof vs Construction}\label{space_from_reason_alone:proof-vs-construction}
\addcontentsline{toc}{subsection}{36. Proof vs Construction}

There is a different sort of reason that the Observer uses when \emph{constructing} a universe from when we are \emph{proving} things about that universe.

In any universe the Observer is actually \emph{constructing}, they cannot do an infinite amount of reasoning. That is, no rule can require them to construct an infinitely-nested set of Collections. No such Collections \emph{actually exist}. The same goes for creations, as we noted in \hyperref[space_from_reason_alone:reasoning-may-only-use-points-that-exist]{\color{black}Section 8}.

However, when we need to \emph{prove} things about the universe, we can make statements about infinite things if the properties we are proving are inherently guaranteed by the axioms.

For example, in \hyperref[space_from_reason_alone:stability]{\color{black}Section 35}, Bob went back to preferring Alice after three steps. But there's no upper limit on how many steps it \emph{could} take for Stability to kick in. So when we prove things about Stability, we have to reason about arbitrarily deep nestings of Collections.

This gives us two important principles about how we \emph{use} our axioms:

\textbf{Construction Reasoning}: Every construction in any real universe has to finish in a finite number of steps. That includes \emph{all} the reasoning the Observer does along the way.

\textbf{Proof Reasoning}: We can prove that something is true for an infinite number of possible cases without having to consider each case individually.

In other words, we can \emph{prove} that our axioms create geometry by reasoning about arbitrarily large numbers of points, Similarity questions, Collections, etc. However, when the Observer actually \emph{constructs} the universe, there is always a finite amount of reasoning involved.

Whenever we use these axioms, we should be clear about which one of these two things we are doing.

\subsubsection*{36.1 Collections of Collections in Proofs vs Construction}\label{space_from_reason_alone:collections-of-collections-in-proofs-vs-construction}
\addcontentsline{toc}{subsubsection}{36.1 Collections of Collections in Proofs vs Construction}

If you recall, back in \hyperref[space_from_reason_alone:using-collections-to-construct-a-universe]{\color{black}Section 7.2}, I said that we \emph{could} build our grid by just asking one type of Collection question: ``is A equally similar to B and \((A,C)\)?'' So why do we need Collections of Collections in our axioms? We need them mostly only to prove things, not to construct our grid.

That said, you \emph{can} use Collections of Collections while constructing a universe! \hyperref[space_from_reason_alone:appendix-a-how-do-i-get-thirds-in-a-single-dimension]{\color{black}Appendix A} gives an example of how you can create exact thirds using them (as opposed to a midpoint) if you want. It's just not \emph{necessary} to do anything other than midpoint construction purely to build the grid in \hyperref[space_from_reason_alone:part-ii.-constructing-space]{\color{black}Part II}.

\section*{Part IV. The Euclidean Representation Theorem}\label{space_from_reason_alone:part-iv.-the-euclidean-representation-theorem}
\addcontentsline{toc}{section}{Part IV. The Euclidean Representation Theorem}

Now, how do all the axioms in \hyperref[space_from_reason_alone:part-i.-the-foundations-of-space]{\color{black}Part I} and \hyperref[space_from_reason_alone:part-iii.-the-laws-of-logical-consistency]{\color{black}Part III} actually justify what we did in \hyperref[space_from_reason_alone:part-ii.-constructing-space]{\color{black}Part II}?

\subsection*{37. Euclidean Space Is Formed From Logical Consistency}\label{space_from_reason_alone:euclidean-space-is-formed-from-logical-consistency}
\addcontentsline{toc}{subsection}{37. Euclidean Space Is Formed From Logical Consistency}

Let's say the Observer has created some finite number of Entities. By Universal Similarity, every Similarity question we can ask about those Entities and their Collections has exactly one answer (\hyperref[space_from_reason_alone:participation]{\color{black}Section 28}). Even if the Observer never ``asks'' such a question, the relationships \emph{exist} (\hyperref[space_from_reason_alone:proof-vs-construction]{\color{black}Section 36}).

Now, what happens if we insist that all those answers make sense \emph{together} (that is, every single one follows the axioms in this paper)? Magic happens: you get \textbf{Euclidean space}.

\subsubsection*{37.1 The Euclidean Representation Theorem}\label{space_from_reason_alone:the-euclidean-representation-theorem}
\addcontentsline{toc}{subsubsection}{37.1 The Euclidean Representation Theorem}

Assume you know every Similarity relationship and Entity in the universe. If those Entities and relationships obey all of the axioms in this paper, then there is a way to draw each individual Entity as a distinct point in Euclidean space that preserves all of those Similarity relationships.

Conversely, the relative position of any finite set of points in Euclidean space can be described exactly by a set of Entities and Similarity relationships that follow the axioms in this paper.

(In other words, you can start from Similarity decisions and get space, or start from space and know the Similarity decisions.)

Given any drawing in N-dimensional Euclidean space:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  To answer ``Is B more similar to A or to C?'' look at which is closer to B in the drawing. If they're equally far from B, the answer is ``equally similar.'' Any of the three can be a Collection.
\item
  When comparing a Collection, put a mark halfway between its two members in the drawing. If either member is itself a Collection, find its mark the same way. If the two marks coincide, the Collection's mark goes right there, too.
\end{enumerate}

If two drawings give us the same answer to \emph{every} Similarity question, including the ones about Collections, they have to be the same shape. You could move the whole drawing, turn it around, flip it over, or enlarge or shrink it uniformly. Even the number of dimensions you \emph{need} to draw it is fixed. (See \hyperref[formalized:proof-of-symmetry-comparison-and-uniqueness-t3]{Section 28 of the formal proof}.)

\subsubsection*{37.2 Why Halfway?}\label{space_from_reason_alone:why-halfway}
\addcontentsline{toc}{subsubsection}{37.2 Why Halfway?}

Wait a minute. In the second instruction above, I told you to put a mark \emph{halfway} between the two members of a Collection. How did I get away with that?

All we said in Equal Contribution was that each member of a Collection has half the say. How did half the \emph{say} turn into half the \emph{distance}?

\subparagraph{37.2.1 An Intuitive Explanation}\label{space_from_reason_alone:an-intuitive-explanation}

Let's go back to our old friends Alice, Carol, and Bob. Remember the meeting in \hyperref[space_from_reason_alone:stability]{\color{black}Section 35}? Alice wanted it to end at 10:40 and Carol wanted it to end at 11:00.

First, Bob considers just Alice's proposal. Then he gives Alice and Carol an equal say. Let's say they split the difference and propose 10:50. Finally, Bob considers just Carol's proposal.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./alice_carol_contributions.pdf}
\captionof*{figure}{Figure 40: How much of a say does each person have?}
\end{minipage}\end{center}

What changed the first time? Bob took half the say away from Alice and gave it to Carol.

What changed the second time? He did \emph{exactly the same thing}.

Now let's draw that. Where do we put the mark for \((A,C)\)?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./contributions_to_midpoint.pdf}
\captionof*{figure}{Figure 41: Each time, the meeting ends ten minutes later.}
\end{minipage}\end{center}

\subparagraph{37.2.2 Why Does a Collection Represent A Halfway Point?}\label{space_from_reason_alone:why-does-a-collection-represent-a-halfway-point}

Up until this point, every time we have talked about splitting a ``say'' we have just said that we \emph{decided} the members would split the difference. It turns out, that's not an arbitrary decision---in our system of axioms, they \emph{have} to do so.

Let's go back to Alice and Carol. Is \((A,C)\) equally similar to A and C? We can't ask that question---we need a third Entity. So let's bring in Bob.

Now, let's put Alice, Bob, and Carol on a committee. We'll call it the Full Committee. Now let's create three \emph{more} Collections:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The Full Committee plus Alice.
\item
  The Full Committee plus Alice and Carol.
\item
  The Full Committee plus Carol.
\end{enumerate}

Here's what that looks like:

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./meeting_balance.pdf}
\captionof*{figure}{Figure 42: Our three big Collections.}
\end{minipage}\end{center}

By Uniqueness of Collections (\hyperref[space_from_reason_alone:uniqueness-of-collections]{\color{black}Section 31}), the middle Collection \emph{is} the Collection of the two outside Collections.

By Balance (\hyperref[space_from_reason_alone:balance]{\color{black}Section 33}), when comparing a Collection to its members, it is equally similar to both.

The \hyperref[formalized:part-ii.-the-euclidean-representation-theorem]{formal proof} shows how we can use this logic to get a drawing with a halfway mark between two points for \emph{every} Collection, starting with just the Similarity relationships.

\subsection*{38. How This Is Represented as Space}\label{space_from_reason_alone:how-this-is-represented-as-space}
\addcontentsline{toc}{subsection}{38. How This Is Represented as Space}

Okay, so now we know that \((A,C)\) can be represented as a ``mark'' halfway between A and C. How do we put an actual \emph{point} there?

Look back at \hyperref[space_from_reason_alone:the-first-line]{\color{black}Section 12} where we first made a midpoint.

What if we'd only made our first decision, \(A \mathrel{-} B \mathrel{-} C\)?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./midpoint_first_decision.pdf}
\captionof*{figure}{Figure 43: B is equally far from A and C.}
\end{minipage}\end{center}

You can see that \emph{could} be a triangle, so we don't know if those points are a triangle or a line.

What if we'd only made our second decision, \(B \mathrel{-} A \mathrel{-} (A,C)\)?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./midpoint_second_decision.pdf}
\captionof*{figure}{Figure 44: B and the mark for \((A,C)\) are equally far from A.}
\end{minipage}\end{center}

Once again, that \emph{could} be a triangle (or a line).

We must make both decisions to get three points that can \emph{only} be drawn as a line:

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./two_midpoint_decisions.pdf}
\captionof*{figure}{Figure 45: Together the two decisions give us our first straight line.}
\end{minipage}\end{center}

\subsubsection*{38.1 Why Does This Work?}\label{space_from_reason_alone:why-does-this-work}
\addcontentsline{toc}{subsubsection}{38.1 Why Does This Work?}

\(B \mathrel{-} A \mathrel{-} (A,C)\) says that the distance from A to B is half the distance from A to C.

\(A \mathrel{-} B \mathrel{-} C\) says that the distance from B to C is just as long as the distance from A to B.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./midpoint_two_steps.pdf}
\captionof*{figure}{Figure 46: Two steps take me exactly from A to C.}
\end{minipage}\end{center}

So, with just three Entities, we can make two decisions about Similarity that tell us \emph{exactly} where B is in relation to A and C. That gives us the start of our ruler, and from there, the rest of Euclidean space as we described in \hyperref[space_from_reason_alone:part-ii.-constructing-space]{\color{black}Part II}.

\subsection*{39. Why Distinguishability Matters}\label{space_from_reason_alone:why-distinguishability-matters}
\addcontentsline{toc}{subsection}{39. Why Distinguishability Matters}

If you recall, the axiom of Affinity was:

\begin{quote}
If the two members of a Collection are distinguishable, each is more similar to the Collection than it is to the other member.
\end{quote}

Why did we have to say ``if the two members of a Collection are distinguishable.'' It's because sometimes you can't distinguish an Entity from a Collection, in terms of Similarity.

Look at the blue dot inside the green circle in Figure 45. B is an individual Entity, and \((A,C)\) is a Collection, but they would answer all Similarity questions identically.

So what would happen if we had a Collection \((B,(A,C))\)? B and \((A,C)\) are two members of that Collection, but they are not distinguishable.

Well, where would we draw the mark for \((B,(A,C))\)? Well, just like with all Collections, it would go halfway between B and \((A,C)\), which is just right on top of B. (That Collection is also not distinguishable from B.)

Now, let's ask: is B more similar to \((B,(A,C))\) or to \((A,C)\)? Obviously, it's equally similar to both, because it's in the same place as both of them.

(By the way, if you think that it's weird that you can have multiple Collections that point to the same place, just think: how many different ways could you \emph{describe} your location right now? But there's still only one body there.)

But if we hadn't put that qualification into Affinity, we would have been forced to say that B is \emph{more} similar to \((B,(A,C))\) than to \((A,C)\). That's impossible, those two things are in the same place per our other axioms. It also would break the formal proof of the Euclidean Representation Theorem, which requires \((B,(A,C))\) and \((A,C)\) to be in the same place.

\subsubsection*{39.1 Reasoning Intuitively About Why Distinguishability Matters.}\label{space_from_reason_alone:reasoning-intuitively-about-why-distinguishability-matters.}
\addcontentsline{toc}{subsubsection}{39.1 Reasoning Intuitively About Why Distinguishability Matters.}

Let's look at this intuitively with our friends Alice, Bob, and Carol again.

Suppose Alice and Carol are on a committee together. Every time I ask Bob and the committee the same question, I get exactly the same answer. Here are three questions I asked them about some proposals P, Q, and R.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./committee_same_answers.pdf}
\captionof*{figure}{Figure 47: Bob and the Committee completely agree.}
\end{minipage}\end{center}

If I covered up the pictures and the names, could you tell me which answers were Bob's?

Despite that, can Bob join the committee? Of course! Let's give Bob half the say and Alice and Carol's committee the other half. That's \((B,(A,C))\).

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./committee_bob_joins.pdf}
\captionof*{figure}{Figure 48: A committee with all three of them.}
\end{minipage}\end{center}

Did Bob's joining the committee change a single answer? No.~By Agreement (\hyperref[space_from_reason_alone:agreement]{\color{black}Section 29}), every time Bob and the committee agree, that's the answer they have to give when we consider them together. And they \emph{always} agree!

So did adding Bob make the committee \emph{more} like Bob? How could it? It already gave exactly the same answers he did.

\section*{Part V. Derived Theorems}\label{space_from_reason_alone:part-v.-derived-theorems}
\addcontentsline{toc}{section}{Part V. Derived Theorems}

There are many other principles that, in other forms of geometry, are considered to be axioms. In our system, we derive them as theorems.

\subsection*{40. Symmetry}\label{space_from_reason_alone:symmetry}
\addcontentsline{toc}{subsection}{40. Symmetry}

Back in \hyperref[space_from_reason_alone:degree-of-difference]{\color{black}Section 9}, we borrowed two results we hadn't proved yet, Symmetry and Ordering. Let's start with Symmetry.

How different is A from B? Exactly as different as B is from A.

That sounds obvious when you're looking at the distance between two points. But look at the question we started with in \hyperref[space_from_reason_alone:similarity]{\color{black}Section 5}. We asked B whether it was more similar to A or to Z. We didn't ask A \emph{anything}. So how do we know that when we turn around and ask A a question about B, we're talking about the very same difference?

Because the theorem in \hyperref[space_from_reason_alone:the-euclidean-representation-theorem]{\color{black}Section 37.1} gives us \emph{one drawing} that answers both questions. In that drawing, the distance from A to B is the same whichever way we go. So \(AB\) and \(BA\) are two ways of writing the same difference.

\subsection*{41. Ordering}\label{space_from_reason_alone:ordering}
\addcontentsline{toc}{subsection}{41. Ordering}

We can put \emph{all} the differences into a single ordering, from smallest to largest, allowing ties. How do we know? We can reproduce every Similarity answer in the \emph{same drawing}. So we can rank all the lengths in that drawing together.

\subsection*{42. Flatness}\label{space_from_reason_alone:flatness}
\addcontentsline{toc}{subsection}{42. Flatness}

How do we know that lines in our universe are straight and not curved? You might think that we already settled that in \hyperref[space_from_reason_alone:why-does-this-work]{\color{black}Section 38.1} when we showed how one point is exactly between two others. However, there is another situation in which that \emph{could} be true.

Get a globe. Put A on the equator and C at the North Pole. Follow a line between those two points and put a new point B right between them. If we measure distances along the surface of the globe, B is in fact halfway between A and C.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./flatness_globe.pdf}
\captionof*{figure}{Figure 49: It's just as far from A to B as it is from B to C.}
\end{minipage}\end{center}

So how do we \emph{know} if any space we have created is actually \emph{flat}?

To demonstrate this, we have to draw triangles, not lines. Let's try drawing a flat triangle and a triangle on the surface of our globe, just by adding a new point, D.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./flatness_triangles.pdf}
\captionof*{figure}{Figure 50: On the globe, we put D a quarter of the way around the
equator from A.}
\end{minipage}\end{center}

If you look, you will see that both of those are triangles where \(AC = CD = AD\).

However, now let's say we have B, which is the same midpoint between A and C that we were talking about earlier, and we add a new midpoint M between C and D.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_2d_diagonals.pdf}
\captionof*{figure}{Figure 51: Is B more similar to A or to M?}
\end{minipage}\end{center}

Now, notice something interesting: BCM in the flat triangle is also an equilateral triangle. In fact, they \emph{must} have this relationship. Our axioms force this statement:

\textbf{Flatness}: If B is equally similar to A and C, then \((B,C)\) is equally similar to \((A,C)\) and C.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./flatness_comparison.pdf}
\captionof*{figure}{Figure 52: If the two blue sides are equal, the two orange sides are
equal.}
\end{minipage}\end{center}

The \hyperref[formalized:proof-of-flatness-paper-42-t6]{formal proof} explains how this is forced.

This means that the sides of the smaller triangle must have the relationship \(BC = CM = MB\). But if you look carefully at the globe, you will see that the sides have the relationship \(CB = CM < BM\). So that sort of curvature is ruled out. That's why this principle is called ``flatness.''

\subsubsection*{42.1 Changing Scale}\label{space_from_reason_alone:changing-scale}
\addcontentsline{toc}{subsubsection}{42.1 Changing Scale}

What if we wanted to shrink a triangle toward a point that wasn't one of its corners?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./collection_preservation.pdf}
\captionof*{figure}{Figure 53: You can make Collections in between D and the triangle that
would let you place points there and scale the triangle in the direction
of D.}
\end{minipage}\end{center}

You can see that there are Collections involving D that we could use to shrink that triangle toward D. That changes the scale of the triangle without changing any of the Similarity relationships among its three points. A very similar rule to Flatness guarantees we can do this and preserve those Similarity relationships.

\textbf{Preservation}: If A is more similar to B than to C, then \((A,D)\) is more similar to \((B,D)\) than to \((C,D)\). If A is equally similar to B and C, then \((A,D)\) is equally similar to \((B,D)\) and \((C,D)\).

\subsection*{43. Roundness}\label{space_from_reason_alone:roundness}
\addcontentsline{toc}{subsection}{43. Roundness}

How do we know that a circle has to be round?

First off, what is a circle? Well, just to simplify this for our explanation, to draw a circle, you pick a point on some flat plane and then draw all the points that are a specific distance from that point.

That all sounds normal, but what if we change our definition of ``distance?''

Ordinarily, to find the distance between two points, we square the horizontal and vertical distances, add the squares together, and take the square root.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./ordinary_distance.pdf}
\captionof*{figure}{Figure 54: The old Pythagorean Theorem.}
\end{minipage}\end{center}

So if you draw a circle using that rule, it looks like this:

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./roundness_circle.pdf}
\captionof*{figure}{Figure 55: A circle drawn using squares and a square root.}
\end{minipage}\end{center}

What if instead we raised the horizontal and vertical distances to the \emph{fourth} power, added the results together, and took the fourth root? That would make a ``circle'' look like this:

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./roundness_square.pdf}
\captionof*{figure}{Figure 56: A circle drawn using fourth powers and a fourth root.}
\end{minipage}\end{center}

If we measure the sides of an equilateral triangle that way and then shrink it by half, it's still an equilateral triangle. So Flatness doesn't solve this. What \emph{does} prevent circles in our universe from looking like that? It's this rule:

\textbf{Roundness}: If P and Q are each equally similar to A and B, then \((P,Q)\) is equally similar to A and B.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./roundness_comparison.pdf}
\captionof*{figure}{Figure 57: If P and Q are each equally similar to A and B, so is
\((P,Q)\).}
\end{minipage}\end{center}

Basically, this says that if two points are equally far from A and B, their midpoint must be, too. The \hyperref[formalized:proof-of-roundness-paper-43-t6]{formal proof} explains how our axioms force this.

\subsubsection*{43.1 Preventing Our Rounded Square}\label{space_from_reason_alone:preventing-our-rounded-square}
\addcontentsline{toc}{subsubsection}{43.1 Preventing Our Rounded Square}

How does Roundness prevent a circle from looking like our fourth-power rounded square from before? Let's draw them side by side. In each drawing, call the center P. Put A at the top. To find B, go diagonally up and to the right from P. On the rounded square, that takes us to the ``corner.''

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./roundness_top_corner.pdf}
\captionof*{figure}{Figure 58: An ordinary circle and a fourth-power rounded square, side by
side.}
\end{minipage}\end{center}

The center P is equally far from A and B. Where else could we put a point that's equally far from A and B?

Well, how about right between them? Let's call that point Q.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./roundness_midpoint_q.pdf}
\captionof*{figure}{Figure 59: In both drawings, \(QA = QB\).}
\end{minipage}\end{center}

All good so far. But now put M halfway between P and Q.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./roundness_midpoint_m.pdf}
\captionof*{figure}{Figure 60: M is halfway between P and Q.}
\end{minipage}\end{center}

By Roundness, M has to be equally far from A and B. In other words, \(MA = MB\) must be true.

Well, we know that \(PA = PB\), because that's how we defined ``a circle.'' Let's call the length of \(PA\) 1. How long are \(MA\) and \(MB\)?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./roundness_corner.pdf}
\captionof*{figure}{Figure 61: Length measurements.}
\end{minipage}\end{center}

So you can see, circles in our universe must be round.

\subsection*{44. Betweenness}\label{space_from_reason_alone:betweenness}
\addcontentsline{toc}{subsection}{44. Betweenness}

We know how to put B exactly halfway between A and C. How would we know if other points are between A and C?

Let's pick two Collections in our universe. We'll draw one as a green circle and the other as an orange circle.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./betweenness_agreement.pdf}
\captionof*{figure}{Figure 62: Which circle is closer to B?}
\end{minipage}\end{center}

We aren't going to name them, because then we'd have to draw a bunch of other points and complicate the example. Just imagine those Collections exist somehow.

You'll notice that A, B, and C all agree about how similar they are to the two Collections (they are all more similar to the green one and less similar to the orange one).

In fact, that is what it means for one point to be ``between'' two other points in our universe.

\textbf{Betweenness}: B is between A and C if it agrees with A and C every time they both favor the same Collection.

The \hyperref[formalized:proof-of-betweenness-t5]{formal proof of Betweenness} provides the full explanation of how our axioms force this rule.

\subsection*{45. The Pythagorean Theorem}\label{space_from_reason_alone:the-pythagorean-theorem}
\addcontentsline{toc}{subsection}{45. The Pythagorean Theorem}

Let's put B halfway between A and C. Now let's add a fourth point D that's equally similar to A and C.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./pythagoras_perpendicular.pdf}
\captionof*{figure}{Figure 63: \(BD\) meets \(AC\) at a right angle.}
\end{minipage}\end{center}

Now let's consider the Collection \((A,D)\). Per Flatness (\hyperref[space_from_reason_alone:flatness]{\color{black}Section 42}), that gives us a smaller triangle with the same proportions.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./pythagoras_flatness.pdf}
\captionof*{figure}{Figure 64: Flatness forces the two orange sides to be equal when we
scale our triangle down.}
\end{minipage}\end{center}

Now look at just the right triangle \(ABD\).

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./pythagoras_radii.pdf}
\captionof*{figure}{Figure 65: Just the right triangle ABD.}
\end{minipage}\end{center}

You can see that the distance from \((A,D)\) to each corner of the triangle is the same. Surprisingly, this \emph{is} the core principle that becomes the Pythagorean Theorem:

\textbf{The Pythagorean Theorem}: If B is halfway between A and C, and D is equally similar to A and C, then \((A,D)\) is equally similar to A and B.

Making that into the full Pythagorean Theorem that we actually know requires a bit more work in the \hyperref[formalized:proof-of-the-parallelogram-identity]{formal proof}, but the above rule is the conceptual core of it.

\subsubsection*{45.1 Where Do the Squares Come From?}\label{space_from_reason_alone:where-do-the-squares-come-from}
\addcontentsline{toc}{subsubsection}{45.1 Where Do the Squares Come From?}

Okay, but when I went to school, the Pythagorean Theorem had a bunch of squares in it. Where are those?

We just divided \(AD\) into two equal pieces. Let's see what happens if we divide that same line a different way.

Let's say \(AB\) is 4 units long and \(BD\) is 3 units long. We don't know how long \(AD\) is, so let's call its length \(L\).

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./pythagoras_lengths.pdf}
\captionof*{figure}{Figure 66: A right triangle with sides of different lengths.}
\end{minipage}\end{center}

Now, in the Euclidean drawing that \hyperref[space_from_reason_alone:the-euclidean-representation-theorem]{\color{black}Section 37.1} guarantees we can make, draw a dotted line from B that meets \(AD\) at a right angle. We're just measuring things in our drawing here, for the sake of this explanation.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./pythagoras_altitude.pdf}
\captionof*{figure}{Figure 67: The dotted line from B divides \(ABD\) into two right
triangles.}
\end{minipage}\end{center}

Okay, so you can see that we have a big right triangle and two smaller right triangles inside of it. What if we turn all three triangles to face the same way?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./pythagoras_similar.pdf}
\captionof*{figure}{Figure 68: Three triangles of the same shape, with corresponding sides
in matching colors.}
\end{minipage}\end{center}

How much did we shrink the original triangle to get the middle triangle? Well, its longest side used to be \(L\). Now it's 4. So we multiplied every length by \(4/L\).

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./pythagoras_blue_piece.pdf}
\captionof*{figure}{Figure 69: The blue piece of \(AD\) next to A is \(4 \times 4/L\) units
long.}
\end{minipage}\end{center}

And how about the last little triangle on the right of Figure 68? Its longest side is 3, so this time we multiplied every length by \(3/L\). Look at what happened to the red side that used to be 3 units long.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./pythagoras_red_piece.pdf}
\captionof*{figure}{Figure 70: The red piece of \(AD\) next to D is \(3 \times 3/L\) units
long.}
\end{minipage}\end{center}

Now put those two pieces back together.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./pythagoras_total.pdf}
\captionof*{figure}{Figure 71: The blue and red pieces together span the full length \(L\)
of \(AD\).}
\end{minipage}\end{center}

So:

\[
L = \frac{4^2}{L} + \frac{3^2}{L}
\]

Multiply both sides by \(L\), and what do we get?

\[
L^2 = 4^2 + 3^2
\]

There's the traditional Pythagorean Theorem: \(AD^2 = AB^2 + BD^2\).

\subsection*{46. The Triangle Inequality}\label{space_from_reason_alone:the-triangle-inequality}
\addcontentsline{toc}{subsection}{46. The Triangle Inequality}

Back in \hyperref[space_from_reason_alone:the-first-line]{\color{black}Section 12}, we decided that B was equally similar to A and C. Then we asked, ``Is A more similar to B or to \((A,C)\)?''

We drew two answers to that question.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./triangle_inequality.pdf}
\captionof*{figure}{Figure 72: A's two possible comparisons of B and \((A,C)\).}
\end{minipage}\end{center}

What happened to the third answer? Could A be more similar to B than to \((A,C)\)?

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./triangle_third_answer.pdf}
\captionof*{figure}{Figure 73: Our first decision about B and the third possible answer
about A.}
\end{minipage}\end{center}

Um, something is weird in that picture. It looks like \(AC\) has two different lengths. That can't be true, according to our Euclidean Representation Theorem in \hyperref[space_from_reason_alone:the-euclidean-representation-theorem]{\color{black}Section 37.1}.

This shows us the simplest form of the Triangle Inequality as expressed in our system: If B is equally similar to A and C, then A cannot be more similar to B than to (A,C).

\subsubsection*{46.1 The Full Triangle Inequality as Logic}\label{space_from_reason_alone:the-full-triangle-inequality-as-logic}
\addcontentsline{toc}{subsubsection}{46.1 The Full Triangle Inequality as Logic}

Wildly, what we just described above in simple terms as a basic version of the Triangle Inequality actually extends to a broad general principle of our logic, forced by our axioms:

\textbf{Two Entities cannot both be more similar to a third Entity than to a Collection composed entirely of themselves.}

This lets us state the Triangle Inequality more precisely:

\textbf{Triangle Inequality}: Let T be any Collection composed entirely of A and C. If A is more similar to B than to T, then C must be more similar to T than to B. If A and C are both equally similar to B and T, then B and T are indistinguishable.

That gives us the full Triangle Inequality: \(AC \leq AB + BC\).

In our formal proof, we actually \hyperref[formalized:proof-of-a-numerical-measure-for-the-ranking]{prove the Triangle Inequality} before we even know we can draw our points in Euclidean space.

\subsubsection*{46.2 Collection Member Similarity}\label{space_from_reason_alone:collection-member-similarity}
\addcontentsline{toc}{subsubsection}{46.2 Collection Member Similarity}

Believe it or not, we can generalize this even further, beyond just three points to a relationship that any Collection must have. Let's go back to Alice, Bob, and Carol again to demonstrate this.

Bob wants the meeting to end at 9:00, Alice at 10:40, and Carol at 11:00. We put Alice and Carol on a committee \((A,C)\). They propose 10:50.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./committee_pair_time.pdf}
\captionof*{figure}{Figure 74: Alice and Carol's joint proposal.}
\end{minipage}\end{center}

Now let's have the two of them, together, split the difference with Bob. That gives us our Full Committee, \(((A,C),B)\). It proposes to end the meeting at 9:55.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./committee_full_time.pdf}
\captionof*{figure}{Figure 75: The Full Committee's proposal.}
\end{minipage}\end{center}

Now a visitor walks in and says, ``How about 10:25?'' The point in between that and the Full Committee's proposal is 10:10.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./committee_visitor_time.pdf}
\captionof*{figure}{Figure 76: The dotted line is halfway between the two proposals.}
\end{minipage}\end{center}

But now, let's ask each person on the Full Committee, ``Which of those two times is closer to the time you wanted?''

Alice and Carol both prefer the visitor's proposal. Bob prefers the Full Committee's.

Here is now the key question: \textbf{Could we have had a committee where \emph{nobody} preferred 9:55 to 10:25?} The answer is \emph{no}.

\textbf{Collection Member Similarity}: Compare a Collection to something distinguishable from it. If every individual member can make that comparison, at least one must favor the Collection.

Look at the dotted line in Figure 76. For the Full Committee to be on its side of that line, at least one of its individual members \emph{must} also be on that side. That's true no matter how you group the Collections and compare them to something else.

\subsection*{47. Non-Coincidence}\label{space_from_reason_alone:non-coincidence}
\addcontentsline{toc}{subsection}{47. Non-Coincidence}

In Figure 45, B and the mark for \((A,C)\) were in exactly the same place. Could two different \emph{points} be in the same place?

No.~The Euclidean Representation Theorem (\hyperref[space_from_reason_alone:the-euclidean-representation-theorem]{\color{black}Section 37.1}) gives each individual Entity its own position in the drawing.

What causes the theorem to guarantee that? Well, if two points occupied the same position, they'd give the same answer to every Similarity question we could ask them both. Once we have at least three individual Entities, that would violate Separation (\hyperref[space_from_reason_alone:separation]{\color{black}Section 32}).

\subsection*{48. Euclid's Common Notions}\label{space_from_reason_alone:euclids-common-notions}
\addcontentsline{toc}{subsection}{48. Euclid's Common Notions}

At the beginning of Book I of the \emph{Elements}, Euclid gives us five \workcite{ref-euclid}{Common Notions}. Surprisingly, we can derive \emph{all} of them as theorems from our axioms.

In the examples below we talk about the concept of ``lengths,'' but we could compare two areas or volumes instead, too and it would all still work.

\subsubsection*{48.1 Two Things Equal to the Same Thing Are Equal to Each Other}\label{space_from_reason_alone:two-things-equal-to-the-same-thing-are-equal-to-each-other}
\addcontentsline{toc}{subsubsection}{48.1 Two Things Equal to the Same Thing Are Equal to Each Other}

Let's put four points A, B, C, and D on our ruler from \hyperref[space_from_reason_alone:the-one-dimensional-ruler-extending-and-subdividing-the-1d-line]{\color{black}Section 13}. Suppose the first and last parts are each as long as the middle one. That is, \(AB = BC\) and \(CD = BC\).

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./common_notions_ruler.pdf}
\captionof*{figure}{Figure 77: Each blue segment is as long as the green one.}
\end{minipage}\end{center}

Per our Ordering rule (\hyperref[space_from_reason_alone:ordering]{\color{black}Section 41}) \(AB = CD\), even though those two parts of the ruler don't have a single point in common.

\subsubsection*{48.2 If We Add Equals to Equals, the Wholes Are Equal}\label{space_from_reason_alone:if-we-add-equals-to-equals-the-wholes-are-equal}
\addcontentsline{toc}{subsubsection}{48.2 If We Add Equals to Equals, the Wholes Are Equal}

Let's draw two blue lines of equal length, one directly above the other. So \(AB = DE\).

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./common_notions_blue.pdf}
\captionof*{figure}{Figure 78: Two blue lines of equal length.}
\end{minipage}\end{center}

Now extend each line to the right by the same amount.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./common_notions.pdf}
\captionof*{figure}{Figure 79: The dotted lines show where the ends of the blue and green
parts line up.}
\end{minipage}\end{center}

The green parts are the extensions, and you can see that \(BC = EF\).

The Euclidean Representation Theorem (which does \emph{not} assume any of Euclid's Common Notions) means that C and F, B and E, and A and D all have to line up, as long as we line up A and D and then draw the two lines in parallel.

So the two whole lines are the same length, \(AC = DF\).

\subsubsection*{48.3 If We Subtract Equals from Equals, the Remainders Are Equal}\label{space_from_reason_alone:if-we-subtract-equals-from-equals-the-remainders-are-equal}
\addcontentsline{toc}{subsubsection}{48.3 If We Subtract Equals from Equals, the Remainders Are Equal}

Given the drawings above in Figure 79, this is pretty obvious. Delete the blue lines and the green lines are still equal to each other.

What's interesting is that we never gave the Observer the ability to add or subtract. All we had to do to get ``addition'' and ``subtraction'' of lengths was create Similarity relationships that put one point between two others and said which lengths were equal.

\subsubsection*{48.4 Things That Coincide Are Equal}\label{space_from_reason_alone:things-that-coincide-are-equal}
\addcontentsline{toc}{subsubsection}{48.4 Things That Coincide Are Equal}

Let's go back to our first straight line, with B halfway between A and C. Draw a line from A to B. Now draw a line from A to the mark for \((A,C)\).

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./coincident_segments.pdf}
\captionof*{figure}{Figure 80: B and the mark for \((A,C)\) are in exactly the same place.}
\end{minipage}\end{center}

As you can see, the two lengths can't differ. Once again, our Euclidean Representation Theorem guarantees this without us ever having to assume it.

\subsubsection*{48.5 The Whole Is Greater Than the Part}\label{space_from_reason_alone:the-whole-is-greater-than-the-part}
\addcontentsline{toc}{subsubsection}{48.5 The Whole Is Greater Than the Part}

Look at Figure 79 again. \(AB\) can't be as long as \(AC\).

We know the two lines form a ``whole'' (a single line, in this case) because of Betweenness (\hyperref[space_from_reason_alone:betweenness]{\color{black}Section 44}). Thus, \(AB = AC\) would put B in the same place as C, which we already know is forbidden by Non-Coincidence (\hyperref[space_from_reason_alone:non-coincidence]{\color{black}Section 47}). So \(AB < AC\), and going the other way, \(BC < AC\).

\section*{Part VI. Acknowledgements}\label{space_from_reason_alone:part-vi.-acknowledgements}
\addcontentsline{toc}{section}{Part VI. Acknowledgements}

I am deeply indebted to thousands of years of mathematicians and philosophers. I have attempted to cite every work that I depended on while drafting this in the \hyperref[formalized:referenced-works]{Referenced Works in the formal paper}, but it is certainly possible that I missed somebody.

The single person who I am the most indebted to is L. Ron Hubbard, for \href{https://www.scientologyreligion.org/background-and-beliefs/the-factors.html}{The Factors} and \href{https://www.scientologyreligion.org/background-and-beliefs/the-axioms-of-scientology.html}{The Axioms of Scientology}. Although the reasoning in this paper represents hundreds of hours of my personal work (with some particular inspiration from OpenAI's GPT-6.3 Astra on the Laws of Logical Consistency), Hubbard's work gave me the confidence that I \emph{could} build space from nothing but reason, even when I hit multiple seemingly-insurmountable barriers along the way. It also provided the framework of the Observer and its most fundamental capabilities.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section*{Appendix A: How Do I Get Thirds In a Single Dimension?}\label{space_from_reason_alone:appendix-a-how-do-i-get-thirds-in-a-single-dimension}
\addcontentsline{toc}{section}{Appendix A: How Do I Get Thirds In a Single Dimension?}

Look back at Figure 12 in \hyperref[space_from_reason_alone:the-one-dimensional-ruler-extending-and-subdividing-the-1d-line]{\color{black}Section 13}. We took three equal steps from A to P. If I decide that AP is my unit, AB is exactly a third of it! And AC is two thirds of it. I can do the same thing with any number of equal steps. If I use five steps as my unit, two of them give me two fifths.

``Wait a minute. I already decided that \emph{AB} was my unit. How do I get a third of \emph{that}?''

Well, if all I do is extend the ruler one AB at a time and cut segments in half, I can get as close as I want to a third of AB, but I'll never get there exactly.

So let's have the Observer create one new point T with these two Similarity relationships:

\[
A \mathrel{-} T \mathrel{-} (T,B)
\]

\[
T \mathrel{-} A \mathrel{-} (A,(T,B))
\]

How many points did we use? A, T, and B. You can pick all three of them out of either comparison.

Now, wherever you see \((T,B)\), read it as X. Do you recognize those two decisions? They're the ones we used in \hyperref[space_from_reason_alone:the-first-line]{\color{black}Section 12} to make a midpoint! Only this time we've put T halfway between A and \emph{X}.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_1d_third.pdf}
\captionof*{figure}{Figure A1: Finding a third of AB without changing our unit.}
\end{minipage}\end{center}

How far is it from A to T? Exactly as far as it is from T to X, by the two decisions we just made. And how far is it from X to B? Well, X is the mark for \((T,B)\), so it's exactly halfway between T and B.

That's three equal steps from A to B. So \(AT\) is exactly one third of \(AB\)!

\subsection*{A.1 Starting With a Midpoint}\label{space_from_reason_alone:a.1-starting-with-a-midpoint}
\addcontentsline{toc}{subsection}{A.1 Starting With a Midpoint}

Could we do it using just the kind of question in \hyperref[space_from_reason_alone:using-collections-to-construct-a-universe]{\color{black}Section 7.2}?

Well, let's go back to Figure 13. We've already created H and put it exactly halfway between A and B. This time, let's create T with these two relationships:

\[
A \mathrel{-} T \mathrel{-} (T,B)
\]

\[
H \mathrel{-} T \mathrel{-} (T,A)
\]

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./frame_1d_third_from_midpoint.pdf}
\captionof*{figure}{Figure A2: A, H, and B stay right where they were. Only T is new. The
open circles are the marks for the two Collections.}
\end{minipage}\end{center}

The first says that \(AT\) is half of \(TB\). The second says that \(TH\) is half of \(AT\). Together they put T exactly a third of the way from A to B, even if we haven't decided in advance that T is on the line. \hyperref[formalized:proof-of-exact-thirds-paper-appendix-a-t5]{Section 36 of the formal proof} shows why.

\clearpage
\phantomsection\label{formalized:title}
\pdfbookmark[0]{Space From Reason Alone --- Mathematical formalization}{formalized}
\fancyhead[L]{\small\color{MutedColor}\textit{Space From Reason Alone --- Mathematical formalization}}
\thispagestyle{plain}

\begin{center}
  {\LARGE\bfseries\color{black!92} Space From Reason Alone --- Mathematical formalization\par}
      \vspace{0.75em}
  {\normalsize\itshape\color{black!78} Written by GPT-6.3 Astra under the direction of Max Kanat-Alexander.\par}
      \vspace{0.75em}
  {\color{RuleColor}\rule{0.35\textwidth}{0.6pt}\par}
\end{center}

\vspace{0.4em}
\begin{tcolorbox}[
  colback=AbstractBg,
  colframe=RuleColor,
  boxrule=0.5pt,
  arc=2pt,
  left=14pt,
  right=14pt,
  top=10pt,
  bottom=10pt,
  before skip=0.2em,
  after skip=1.2em
]
  {\small\sffamily\bfseries\color{AccentColor} ABSTRACT}\par
  \vspace{0.35em}
  {\small\setstretch{1.12} We present a series of logical axioms that force Euclidean space up to similarity without assuming any geometry or geometric concepts in advance.

Comparisons of similarity alone can determine the exact shape of a finite set of points, down to the ratio of any two distances, without assuming distances, coordinates or dimension at the outset.

The key idea that enables this is that we can also compare groups of points similarly to how we compare individual points. Take two points together as a Collection, with each contributing equally. We can then compare that Collection with individual points or other Collections. Collections can also be nested inside other Collections and follow the same laws.

We give six independent laws for these comparisons. If the answers obey all six, we prove that we can draw the points in Euclidean space so that distance reproduces every Similarity answer: more similar things are closer together, and equally similar things are equally far away. We prove that in this drawing, our axioms force each Collection to lie halfway between its members.

Conversely, every such drawing gives Similarity answers that obey all six laws.

To the author's knowledge, this is the first characterization of Euclidean geometry up to similarity without assuming any geometry in advance, using only comparisons among finitely many points and the Collections we can form from them in this way.

The \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/README.md}{Lean development} verifies \hyperref[formalized:lean-proof-index]{both directions of the theorem and the independence of the six laws}.\par}
\end{tcolorbox}

\clearpage
\etocdepthtag.toc{formalized}
\etocsettagdepth{space_from_reason_alone}{none}
\etocsettagdepth{formalized}{none}
\etocsettagdepth{formalized}{subsection}
\tableofcontents
\clearpage
\section*{Part I. Foundations and axioms}\label{formalized:part-i.-foundations-and-axioms}
\addcontentsline{toc}{section}{Part I. Foundations and axioms}

\subsection*{1. The Observer and a stage of creation}\label{formalized:the-observer-and-a-stage-of-creation}
\addcontentsline{toc}{subsection}{1. The Observer and a stage of creation}

\textbf{Existence and Entities (paper §§1--3).} A designated Observer can make decisions. There may be individual Entities distinct from the Observer.

\textbf{Creation and Point Difference (paper §§3--4).} At each \textbf{stage} let \(S\) be a finite set of labels, one per individual Entity created so far. A \textbf{point} is an individual Entity. Its label serves only to identify it. Write \(n=|S|\). Initially \(S\) is empty. Each creation adds one Entity distinct from the Observer and all existing Entities.

\textbf{Participants.} Each point is a participant. Two distinct participants can form a Collection, which is in turn a participant. A Similarity question asks which of two alternatives the subject is more similar to, allowing a tie.

\textbf{No Imaginary Points (paper §8).} A decision about Similarity can use only current labels and their Collections. Creation introduces one label together with the answers concerning it. No earlier question mentions that label. Every old answer stands, even if the Observer never asked the question. A history may contain any finite number of creations and decisions.

\textbf{A Logical Universe (paper §23).} The Observer intends to reason consistently, values being able to know things (Knowledge) and wants to be able to keep creating Entities to learn more (Freedom). These premises motivate the rules. For another finite construction approach see \workcite{ref-suppes-finitism}{Suppes 2001}. The geometric conclusions require only the formal rules. They make no claim about the physical origin of the universe or the laws of every logic.

\subsection*{2. Mathematical conventions}\label{formalized:mathematical-conventions}
\addcontentsline{toc}{subsection}{2. Mathematical conventions}

Section numbers refer to this formalization unless marked ``paper,'' which refers to \hyperref[space_from_reason_alone:title]{Space From Reason Alone}. Figures here have an F prefix.

Parts I and II state the axioms and prove the Euclidean representation theorem (T1). The remaining parts can be read by topic. Part III asks what the answers determine. Part IV derives betweenness, midpoints and Euclid's Common Notions. Parts V and VI construct rulers and grids. Part VII tests the independence of the laws.

The identifiers T1--T9 match the Lean proof index. Letters distinguish individual conclusions. We prove results as needed, so continuation (T8) precedes the ruler construction (T5c).

Write \(i,j,\ldots\) or \(A,B,C,\ldots\) for individual labels and \(P,X,Y,\ldots\) for participants in general. A dyadic rational has the form \(m/2^k\) with \(m\in\mathbb Z\) and \(k\) a nonnegative integer.

The proof uses arithmetic and limits. The Observer has no primitive for measuring distances, adding lengths, taking limits or referring to uncreated points. Every Similarity question, even in a proof, must satisfy the formation and participation rules.

\subsection*{3. Finite expressions and contributions}\label{formalized:finite-expressions-and-contributions}
\addcontentsline{toc}{subsection}{3. Finite expressions and contributions}

A \textbf{description} is a finite binary tree with existing labels at its leaves. Read each branch \([X,Y]\) from the leaves up. If \(X,Y\) name distinct participants, the branch names their \textbf{Collection} \(J(X,Y)\), also written \((X,Y)\). If both name the same participant, keep it. Repeated references never form a Collection of a participant with itself.

The \textbf{support} of a description is the set of labels occurring in it. For the proof, assign a list \(w\) to each description. A single label \(i\) has list \(e_i\), with entry one at \(i\) and zero elsewhere. At a branch put

\[
w([X,Y])=(w(X)+w(Y))/2.
\]

Each entry gives one label's share. In \(J(A,J(B,C))\), \(A\) contributes half and \(B,C\) divide the other half. We can count these shares before we know a single Similarity answer or have any positions to average.

At a common depth \(k\) in a binary expression, a leaf at depth \(j\) counts for \(2^{k-j}\) of the \(2^k\) slots. The labels with positive share are precisely the support. Write \(P_i\) for label \(i\)'s share in \(P\) and use \(P\) itself for the list \(w(P)\) in calculations. Two descriptions name the same participant exactly when their lists agree, entry by entry.

For example, \(J(J(A,C),J(B,C))\) gives shares \(1/4,1/4,1/2\) to \(A,B,C\), respectively. The description \([[A,B],[C,C]]\) gives the same list. Since \([C,C]\) refers to \(C\) twice, we read it as \(J(J(A,B),C)\). Both descriptions name the same participant.

\subsection*{4. Questions, answers and distinguishability}\label{formalized:questions-answers-and-distinguishability}
\addcontentsline{toc}{subsection}{4. Questions, answers and distinguishability}

\textbf{Participation.} May we ask whether \(P\) is more similar to \(X\) or to \(Y\)? The question is \textbf{permissible} if and only if \(P,X,Y\) are distinct participants and we can select three distinct individual labels, one from each support. The label selected from a support is that participant's \textbf{representative}.

For example, at \(A\) we can compare \(B\) with \(J(A,C)\). We can select \(A,B,C\), respectively. At \(J(A,B)\) we cannot compare \(A\) with \(B\). The three participants are distinct, but between them they have only two labels.

\textbf{Answers.} Write \(\sigma(P;X,Y)\) for the answer. It is \(+\) if \(P\) is more similar to \(X\) (we say it favors \(X\)), \(-\) if it favors \(Y\), and \(0\) if it is equally similar to both. Reversing the alternatives reverses the sign and leaves the subject fixed. We order the signs by \(-<0<+\).

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Notation & Meaning & Signs \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(X\succ_P Y\) & \(P\) strictly favors \(X\) over \(Y\) & \(+\) \\
\(X\sim_P Y\) & \(P\) ties \(X\) and \(Y\) & \(0\) \\
\(X\succeq_P Y\) & \(P\) weakly favors \(X\) over \(Y\) & \(+\) or \(0\) \\
\end{longtable}

Thus \(X\succ_P Y\) reads \(X\leftarrow P\mathrel{-}Y\) in the paper.

\textbf{Totality and the domain convention.} We can express each answer by two truth values (bits), \(X\succeq_P Y\) and \(Y\succeq_P X\). At least one must be true for every permissible question (totality). Both are true at a tie. For a forbidden question we set both to false, meaning that there is no answer.

\textbf{Distinguishability (paper §32).} Participants \(P,Q\) are distinguishable if they give different answers about the same alternatives. For some \(X,Y\), both questions must be permissible and \(\sigma(P;X,Y)\ne\sigma(Q;X,Y)\). Equivalently, exactly one subject weakly favors \(X\) over \(Y\) for some ordered pair \(X,Y\). Testing both orders catches a tie against a strict preference. Distinct participants can be indistinguishable.

\subsection*{5. Records and consistency}\label{formalized:records-and-consistency}
\addcontentsline{toc}{subsection}{5. Records and consistency}

A \textbf{complete system} answers every permissible question on the current labels and their Collections, even questions the Observer never asks. The answers must satisfy §§8--9.

A \textbf{record} is a finite set of decisions about permissible questions. It supplies premises for a proof. The axioms give the Observer no operation for keeping or consulting a record.

A \textbf{completion} is a complete system on the same labels that agrees with the record. A record is \textbf{consistent} if it has a completion. A consistent record \textbf{forces} a fact if the fact holds in every completion. A contrary decision leaves no completion. We can still reason from any consistent part of the record.

The Observer need never enumerate a complete system (paper §37). Collections may be nested arbitrarily deeply. Every expression is finite.

\subsection*{6. Finite reasoning in a construction (paper §§7.2 and 36--39)}\label{formalized:finite-reasoning-in-a-construction-paper-7.2-and-3639}
\addcontentsline{toc}{subsection}{6. Finite reasoning in a construction (paper §§7.2 and 36--39)}

Every construction must finish in finitely many steps, including the reasoning used to choose each step. The number may depend on the input and on earlier answers. Every sequence of answers consistent with the premises must lead to termination. No step may require an infinite search or a limit.

The proof may quantify over all finite expressions and completions. One completion suffices to show that a decision is possible. A construction might ask only individual questions and questions of the form \(\sigma(A;B,J(A,C))\) for distinct individuals. Each completion must still obey the laws at every finite nesting depth.

\subsection*{7. Representation and dimension}\label{formalized:representation-and-dimension}
\addcontentsline{toc}{subsection}{7. Representation and dimension}

In §3 we counted the shares of \(J(A,J(B,C))\) from its description alone. To draw it we need positions for \(A,B,C\).

A \textbf{drawing} assigns each individual label \(i\) a \textbf{mark} \(p_i\) in a real finite-dimensional inner product space. Different labels must have different marks. To draw a Collection, put its mark halfway between its members' marks. For \(J(A,J(B,C))\), mark the midpoint of \(B\) and \(C\), then the midpoint of \(A\) and that mark.

Thus \(p_{J(X,Y)}=(p_X+p_Y)/2\). Applying this rule at each branch gives \(p_X=\sum_i X_i p_i\) by §3. In our example the mark is \(p_A/2+p_B/4+p_C/4\). Different participants may have the same mark. A Collection's mark need not be occupied by an individual point.

A drawing \textbf{represents} an answer \(\sigma(P;X,Y)\) if the nearer alternative is the one favored and equal distances give a tie. Thus \(+\) means \(\|p_X-p_P\|<\|p_Y-p_P\|\), \(-\) means the reverse, and \(0\) means equality.

For participants \(X,Y\) write \(XY\) for the distance \(\|p_X-p_Y\|\) between their marks. Ordering the \textbf{differences} between pairs of points in a drawing means ordering these distances. The \textbf{dimension} of the drawing is the dimension of its affine span, the maximum number of linearly independent displacements \(p_i-p_j\) we can take from one fixed mark \(p_j\). We take it to be zero for the empty drawing. A set of answers is \textbf{realizable} if one drawing represents all of them.

\textbf{Can the answers distinguish a line from a triangle?} Ask each of \(A,B,C\) which of the other two it favors. In both drawings in Figure F1, \(A\) and \(C\) favor \(B\), and \(B\) ties \(A\) and \(C\). Up to reversal, these are all the questions we can ask using the three individuals alone.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./formal_three_answers.pdf}
\captionof*{figure}{Figure F1: The dots mark \(A,B,C\). The ring marks the Collection
\(M=J(A,C)\). Only on the left does \(B\) coincide with \(M\).}
\end{minipage}\end{center}

Now ask \(A\) about \(B\) and \(M\), as in §4. Put \(A=(0,0)\) and \(C=(2,0)\) in both drawings, so \(AM=1\). On the left \(B=(1,0)\) and \(AB=1\). On the right \(B=(1,1)\) and \(AB=\sqrt{2}\). The tie becomes a preference for \(M\). We asked one more question without adding a fourth point.

Here we started with drawings and read off answers. Our main problem runs in the other direction. Given only answers, when can we draw the individuals so that the same drawing gives every answer, including those about Collections?

\subsection*{8. Formation and domain}\label{formalized:formation-and-domain}
\addcontentsline{toc}{subsection}{8. Formation and domain}

These rules specify what we can ask. Section 9 constrains the answers.

\textbf{Collection (paper §§7 and 26).} Any two distinct participants may form a Collection, even if their supports overlap. It can serve in any role in a Similarity question or be a member of another Collection.

\textbf{Regrouping (paper §§30--31).} Two descriptions name the same participant exactly when a finite sequence of these replacements connects them. We can make each replacement in either direction inside any description.

\[
[X,Y]\leftrightarrow[Y,X],\qquad
[[X,Y],[U,V]]\leftrightarrow[[X,U],[Y,V]],\qquad
[X,X]\leftrightarrow X.
\]

Each replacement preserves support. The last concerns references only. When reading a description from the leaves up, keep the common participant whenever the two children name the same one. Regrouping any of the three descriptions in a question leaves the answer unchanged.

We can also tell whether two descriptions name the same participant by counting contributions. Section 13 proves that the following formulation gives exactly the same identifications.

\textbf{Equal Contribution (paper §30).} Each member contributes half of a Collection's total. The contribution of an individual label is the sum of its shares over all its occurrences, as in §3.

\textbf{Uniqueness of Collections (paper §31).} Two descriptions identify the same participant exactly when every individual label makes the same total contribution to both. Either description may replace the other inside any larger description.

\textbf{Participation (paper §28).} A question is permissible exactly when its three participants are pairwise distinct and admit three different representatives, one label from each support. Every question in an application of a rule, including its conclusion, must be permissible. There is no answer outside this domain.

\textbf{Similarity, Universal Similarity and Selection (paper §§5--6, 25, 27).} Each permissible question has exactly one of the three answers. There is no priority among questions. The order of the names of the alternatives has no significance, so \(\sigma(P;Y,X)=-\sigma(P;X,Y)\). The subject remains the subject.

\subsection*{9. Laws of comparison}\label{formalized:laws-of-comparison}
\addcontentsline{toc}{subsection}{9. Laws of comparison}

Throughout these laws, every comparison in the premises and the conclusion must pass Participation.

\textbf{Transitivity (paper §24).} If \(X\succeq_P Y\) and \(Y\succeq_P Z\), then \(X\succeq_P Z\).

\textbf{Agreement (paper §29).} If \(X\succeq_P Y\) and \(X\succeq_Q Y\), then \(X\succeq_{J(P,Q)}Y\), strictly if either premise is strict.

\textbf{Separation (paper §32).} For \(n\ge3\) any two distinct individual Entities are distinguishable.

\textbf{Balance (paper §33).} For \(T=J(X,Y)\), \(X\sim_T Y\).

\textbf{Affinity (paper §34).} If \(T=J(X,Y)\) and \(X,Y\) are distinguishable, then \(T\succ_X Y\) and \(T\succ_Y X\).

\textbf{Stability (paper §35).} Suppose \(X\succ_P Y\). Start with \(J(P,Y)\). At each further step, group the result with \(Y\) again. At some finite step we must obtain a Collection \(Z\) for which the question \(\sigma(P;X,Z)\) is permissible and \(X\succ_P Z\). No intermediate answer is required. In particular, a step at which the Collection is \(X\) must be skipped.

The laws assume no numerical measure of difference, no ordering of differences between disjoint pairs of points and no dimension for the universe.

\section*{Part II. The Euclidean Representation Theorem}\label{formalized:part-ii.-the-euclidean-representation-theorem}
\addcontentsline{toc}{section}{Part II. The Euclidean Representation Theorem}

\subsection*{10. Representation theorem (paper §37)}\label{formalized:representation-theorem-paper-37}
\addcontentsline{toc}{subsection}{10. Representation theorem (paper §37)}

\textbf{T1. Euclidean representation.} Fix the participants and permissible questions of §8 on \(n\) labels, identifying participants by regrouping. Give each permissible question one answer, with reversal of the alternatives as in §8. The following conditions are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The answers satisfy all six laws of §9.
\item
  There is a drawing as in §7 representing every answer simultaneously.
\end{enumerate}

One can take the dimension to be at most \(\max(0,n-1)\). In such a drawing the mark of \(J(X,Y)\) is \((p_X+p_Y)/2\). Distinct labels must have distinct marks, but distinct participants can have the same mark.

\subsection*{11. Proof strategy}\label{formalized:proof-strategy}
\addcontentsline{toc}{subsection}{11. Proof strategy}

How can we construct a drawing from the laws alone? Conversely, does every choice of distinct individual marks give answers that obey the laws?

In the forward direction we assume the laws and construct a drawing. For \(n<3\) no question passes Participation. The empty drawing, a single mark or two distinct marks on a line suffice. For the rest of the forward proof assume \(n\ge3\) and the six laws of §9.

\textbf{The same comparison in three forms.} Recall the question in Figure F1. Does \(A\) favor \(B\) or \(M=J(A,C)\)? We will see it again in two questions where every participant contains every label.

Consider a stage with four labels, listed in the order \(A,B,C,E\). The fourth label lets us vary a share that neither transfer touches.

A \textbf{change} is a list of signed dyadic entries summing to zero, such as the difference of two lists of shares. Start at either subject in the table. To get the first alternative, transfer two eighths from \(A\) to \(B\). To get the second, start again and transfer one eighth from \(A\) to \(C\).

\[
\begin{array}{c|cc}
\text{Subject} & \text{First alternative} & \text{Second alternative}\\
P=(3,3,1,1)/8 & (1,5,1,1)/8 & (2,3,2,1)/8\\
Q=(3,1,1,3)/8 & (1,3,1,3)/8 & (2,1,2,3)/8
\end{array}
\]

Each list describes a Collection. Fill eight slots according to the numerators and pair them in three rounds as in §3. In either row \(A,B,C\) serve as representatives. The changes \(v=(-2,2,0,0)/8\) and \(w=(-1,0,1,0)/8\) describe the transfers. Neither is a participant.

If we had a drawing, the distances in either row would be \(AB/4\) and \(AC/8\). These are exactly a quarter of the distances from \(A\) to \(B\) and to \(M\). So both rows would have to give the same answer as \(A\). How can we deduce this from the laws before we have a drawing?

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Compare changes at one list (§§13--16).} Start where every label has a positive share. Any two changes can then be made small enough to compare. Balance and Transitivity allow opposite changes to replace one another. Agreement lets us vary the scale without changing the answer.
\item
  \textbf{Pass from one list to all lists (§§17--21).} Shifting the starting list along either change lets us combine comparisons. Affinity identifies the changes that count as zero. Stability lets us compare rankings at different lists against a common standard. The rankings agree at all lists with positive shares.
\item
  \textbf{Recover every answer (§§22--23).} Choose a unit and measure a change by comparing it with dyadic multiples of the unit. We prove the triangle inequality and recover the original answers, including those involving lists with zero entries. This last step covers the individual labels.
\item
  \textbf{Identify the geometry (§§24--26).} Equal measures imply a reflection identity. From it we derive the parallelogram identity, which gives an inner product after changes of measure zero are identified. Separation ensures that different individual labels have different images.
\end{enumerate}

Section 27 proves the converse directly in a drawing. All changes, auxiliary lists and limits in the forward argument concern the same finite set of labels.

\subsection*{12. Notation for the forward proof}\label{formalized:notation-for-the-forward-proof}
\addcontentsline{toc}{subsection}{12. Notation for the forward proof}

The \textbf{base} \(P\) is the starting list. A change \(v\) shifts it to \(P+v\), entry by entry. The mean of two distinct lists describes their Collection. A \textbf{weak order} ranks every pair transitively, allowing ties. A change's \textbf{rank} is its place in this order at \(P\). We drop the subscript \(P\) once we prove that the rank and sign are independent of the base.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.1728}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6667}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.1605}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Notation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Introduced in
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(D\) & Signed dyadic changes whose entries sum to zero & §13 \\
\(R_P(z,u)\) & Answer at \(P\) with alternatives \(P+z-u\) and \(P+z+u\) & §16 \\
\(F_P(z,u)\) & Sign obtained by scaling the two arguments separately & §16 \\
\(L_P(v)\) & Rank of the change \(v\), smaller for more similar & §§16, 19 \\
\(L(v), F(z,u)\) & Common rank and sign, independent of the starting list & §21 \\
\(N(v)\) & Numerical measure in a chosen unit & §22 \\
\end{longtable}

\subsection*{13. Proof of the list description and the domain test}\label{formalized:proof-of-the-list-description-and-the-domain-test}
\addcontentsline{toc}{subsection}{13. Proof of the list description and the domain test}

\begin{formalbox}

\textbf{Lemma 13 (lists and permissible questions).} Participants correspond exactly to nonnegative dyadic lists of sum one. Regrouping identifies exactly the descriptions with the same list. For \(n\ge3\), three distinct lists admit a question if at least one is \textbf{full}, meaning that every share is positive.

\end{formalbox}

\textbf{Proof of the identity test.} Each replacement in §8 preserves the list of total contributions in §3. For the converse, take two descriptions with equal lists and let \(k\) be the maximum of their depths. Extend each shallower leaf to depth \(k\) using \(X\mapsto[X,X]\). Only references repeat. Each label \(i\) now occurs \(2^k w_i\) times in each tree.

Any two leaves in a tree of uniform depth can trade places. For siblings use the first replacement. For leaves in the same half use induction within that half. For leaves in opposite halves, write the tree as \([[X,Y],[U,V]]\), using swaps to put the chosen leaves in \(X\) and \(U\). Regroup to \([[X,U],[Y,V]]\), exchange the leaves inside \([X,U]\) by induction, then undo the regrouping and the preliminary swaps. Thus no other leaf has moved. Matching the leaves one at a time and reversing the extension of the second tree gives a finite sequence of replacements.

To test identity, match occurrences of each label at the common depth. We need never search through rewrites. Every description names a legal participant by induction. If the two children name the same one, replace one description by the other and replace \([X,X]\) by \(X\). Otherwise form the Collection.

\textbf{Available lists.} Induction on expressions gives nonnegative dyadic entries summing to one. Conversely clear denominators to \(2^k\) and fill that many slots with labels according to the numerators. Combine the halves recursively. If two halves give the same list, retain just one of those participants. Thus every such list has a finite description using existing labels. The construction introduces no new point. For dyadic distributions in free midpoint algebras see \workcite{ref-jezek-kepka}{Ježek and Kepka 1976}. The averaging identities are related to the midpoint algebra of \workcite{ref-escardo-simpson}{Escardó and Simpson 2001}.

\textbf{Transferring answers.} To compare three such lists, choose a description of each. A label has positive share exactly when it occurs in the description. Together with the identity test, this shows that Participation permits exactly the same questions in both languages. Regrouping preserves the answers, so the choice of descriptions cannot affect which participants we can distinguish.

Joining descriptions takes the mean of their lists. Thus each pairing in Stability corresponds to one step of \(Y_0=P\), \(Y_{k+1}=J(Y_k,Y)\). Every positive step count gives such a finite chain, and every chain gives a positive step count. All six laws therefore carry over in both directions.

\textbf{Full lists.} For \(n\ge 3\), form a full list by attaching the labels one at a time. Any three distinct lists including a full one pass Participation. The other two admit distinct representatives, since otherwise both would be concentrated on the same single label. Choose a third from the full list. A pair with a full member is full.

\textbf{Changes.} Let \(D\) be the additive group of signed dyadic lists of sum zero. For a full \(P\), any finite family of shifts \(P+2^{-k}v\) with \(v\in D\) is full for sufficiently large finite \(k\), by the positive minimum share. In each calculation below, a shift is used as a participant only when it is a nonnegative list of sum one. Multiples along a line of lists are restricted to available dyadic lists.

\subsection*{14. Proof of the local comparison rules}\label{formalized:proof-of-the-local-comparison-rules}
\addcontentsline{toc}{subsection}{14. Proof of the local comparison rules}

\begin{formalbox}

\textbf{Lemma 14 (substitution).} At one subject we may replace a tied alternative in any common comparison.

\end{formalbox}

\textbf{Proof.} Suppose \(X\sim_P Y\) and all the comparisons with \(Z\) are permissible. If \(X\succeq_P Z\), then \(Y\succeq_P X\) and Transitivity give \(Y\succeq_P Z\). Interchanging \(X,Y\) gives the converse. With \(Z\) first, the same argument gives \(Z\succeq_P X\) exactly when \(Z\succeq_P Y\). Both truth values of §4 are unchanged, so the answer is unchanged.

\textbf{Correspondence with the paper.} A weak preference is either a tie or a strict preference. The four cases in paper §24 therefore imply the Transitivity rule of §9. Conversely, under §9 a strict premise forces a strict conclusion. The reverse weak conclusion would contradict that premise by Transitivity. Two ties give both directions. Splitting the premises of Agreement gives the tie, strict and mixed cases of paper §29 in either order. Opposed strict preferences give no premise for Agreement.

\textbf{Agreement on ties.} If two distinct subjects both tie the alternatives, Agreement applied in both orders gives a tie at their mean whenever the question is permissible. Identical lists equal their own mean.

\subsection*{15. Proof of constancy along a ray of subjects}\label{formalized:proof-of-constancy-along-a-ray-of-subjects}
\addcontentsline{toc}{subsection}{15. Proof of constancy along a ray of subjects}

Fix distinct alternatives \(X,Y\) with full mean \(M\). By §13 we can ask \(M\) about \(X,Y\), and by Balance it ties them. If a subject \(P\) favors \(X\), Agreement says that \(J(P,M)\) still favors \(X\) whenever the question is permissible. This halves the change from \(M\) to \(P\). How far can we vary the size of that change and keep the answer?

Two lists lie on the same \textbf{open ray} from \(M\) if their differences from \(M\) are nonzero positive multiples of one another. This is a condition on shares.

\begin{formalbox}

\textbf{Lemma 15 (one ray).} Fix distinct alternatives \(X,Y\) whose mean \(M=J(X,Y)\) is full. If two permissible subjects lie on the same open ray from \(M\) in the space of lists, they give the same answer about \(X,Y\).

\end{formalbox}

\textbf{Proof.} Fix a nonzero change \(v\) and write \(f(t)=\sigma(M+tv;X,Y)\) whenever the list and question are available. Here \(t\) parametrizes a change in shares. We use only values for which \(tv\) is dyadic. Balance gives \(f(0)=0\). Whenever both answers exist, \(f(-t)=-f(t)\). Otherwise the two subjects would weakly favor the same alternative, at least one strictly, and Agreement would force a strict answer at their mean \(M\).

\textbf{Near the mean.} For sufficiently small arguments the subjects are full and avoid \(X,Y\). In that interval, averaging with \(M\) preserves an answer by Agreement. Thus \(f(t/2)=f(t)\). If \(f(a),f(b)\) are nonnegative and \(a+b\) is still in the interval, first average the subjects and then undo the halving. This gives \(f(a+b)\ge0\), strictly if either sign was positive. Reversal gives the corresponding rule for nonpositive signs.

Any two available positive arguments \(a,b\) here are integer multiples of a common positive step \(d\) with \(dv\) dyadic. Indeed a nonzero entry of \(v\) shows \(a/b\) is rational. Write \(a=md,b=nd\) with coprime positive integers \(m,n\). Bézout's identity writes \(dv\) as an integral combination of \(av,bv\). Repeated addition stays in the interval and gives \(f(a)=f(d)=f(b)\).

\textbf{A strict answer farther out.} Successive halvings toward \(M\) preserve a strict answer as long as the resulting subject differs from both alternatives. Suppose \(f(t)=+\) and the next subject, at \(t/2\), equals one of them. The other alternative is at \(-t/2\). We can reach a smaller argument without asking either forbidden question.

\begin{itemize}
\tightlist
\item
  If \(f(t/4)=+\), continue from \(t/4\).
\item
  Otherwise \(f(-t/4)\ge0\). Averaging the subjects at \(t\) and \(-t/4\) gives \(f(3t/8)=+\) by Agreement.
\end{itemize}

These new subjects are full, and all later halvings avoid both alternatives. The case \(f(t)=-\) follows by reversing \(X,Y\). Thus every strict answer agrees with the sign near the mean.

\textbf{A tie farther out.} Suppose \(t>0\), \(f(t)=0\), and the nearby positive arguments give a strict answer. Choose a small positive dyadic multiple \(s\) of \(t\) with \(s<t\). Then \(f(-s)\) has the opposite strict sign. We can avoid the at most two values of \(s\) that make the subject at \((t-s)/2\) an alternative. Agreement forces that opposite strict sign at a positive argument, contradicting the preceding step. This proves the lemma, including subjects with some zero shares.

\subsection*{16. Proof of separate scaling at a full subject}\label{formalized:proof-of-separate-scaling-at-a-full-subject}
\addcontentsline{toc}{subsection}{16. Proof of separate scaling at a full subject}

Recall the two transfers \(v\) and \(w\) in §11. Starting at \(Q=(3,1,1,3)/8\) we can make either transfer. But to use Balance we would also like to take the opposite changes. This fails even for the first one. \(Q-v=(5,-1,1,3)/8\) has a negative share. Shrinking both changes by a common factor makes all four lists available (§13). Does the choice of factor affect the answer?

\textbf{The two arguments.} Fix a full list \(P\). For alternatives \(X,Y\) put \(z=(X+Y)/2-P\) and \(u=(Y-X)/2\). Then \(P+z\) is their mean and the alternatives differ from that mean by \(-u\) and \(+u\). Whenever the question is permissible, write

\[
 R_P(z,u)=\sigma(P;P+z-u,P+z+u).
\]

A positive sign favors the alternative with \(-u\). If \(z=0\), Balance gives a tie. If \(u=0\) the alternatives coincide, and if \(z=\pm u\) one of them is the subject. In either of these last two cases there is no question.

\textbf{Reflection conditions.} Reflecting a list \(P+v\) about \(P\) means taking \(P-v\). To compare both alternatives and their reflections we require \(z,u\ne0\), \(z\ne\pm u\) and all four lists \(P\pm z\pm u\) to be full. They are then distinct from one another and from \(P\), so §13 permits every comparison between them at \(P\).

\begin{formalbox}

\textbf{Lemma 16 (separate scaling).} For positive factors \(a,b\),

\[
 R_P(az,bu)=R_P(z,u)
\]

\end{formalbox}

whenever both pairs of arguments are dyadic changes satisfying the reflection conditions. This lets us define a sign for arbitrary pairs of changes and rank all nonzero changes at \(P\), allowing ties.

Figures F2--F4 depict lists of shares. They illustrate identities among lists. No length or angle in the figures is used to infer an answer.

\textbf{Proof by reflection.} Balance ties \(P+v\) with \(P-v\) at \(P\), since their mean is \(P\). In particular we can replace \(P+z-u\) by \(P-z+u\) using Lemma 14. The second alternative \(P+z+u\) stays fixed. This single replacement interchanges the arguments. Reversing the alternatives negates \(u\). Together these operations give

\[
 R_P(z,u)=R_P(u,z),\qquad
 R_P(z,-u)=-R_P(z,u),\qquad R_P(-z,u)=-R_P(z,u).
\]

\textbf{Changing the first argument.} By symmetry it suffices to scale \(z\). Lemma 15 lets us change the subject while holding the alternatives fixed. We seek a second subject at which Balance relates the two comparisons at \(P\).

Let \(t>0\) and suppose \((z,u)\) and \((tz,u)\) both satisfy the reflection conditions. Compare the two rows in the indicated order of alternatives.

\[
\begin{array}{c|cc}
\text{Mean} & \text{First alternative} & \text{Second alternative}\\
P+z   & P+z-u  & P+z+u\\
P-tz  & P-tz-u & P-tz+u
\end{array}
\]

Take \(Q=P+(1-t)z/2\), the mean of the two row means. Suppose first that \(Q\) differs from every alternative. The first entry of either row and the second entry of the other row have mean \(Q\). At \(Q\) these opposite entries tie by Balance. Write the rows as \((X_1,Y_1)\) and \((X_2,Y_2)\). Since \(X_1-X_2=(1+t)z\ne0\), the middle question below is permissible. Substitute \(X_2\) for \(Y_1\) and then \(Y_2\) for \(X_1\) by Lemma 14.

\[
 \sigma(Q;X_1,Y_1)=\sigma(Q;X_1,X_2)=\sigma(Q;Y_2,X_2)
 =-\sigma(Q;X_2,Y_2).
\]

For the first row, \(P\) and \(Q\) are on the same ray from \(P+z\). Their offsets are \(-z\) and \(-(1+t)z/2\). For the second row the offsets from \(P-tz\) are \(tz\) and \((1+t)z/2\). Lemma 15 therefore gives opposite answers at \(P\) too. Using the sign reversal just proved,

\[
 R_P(z,u)=-R_P(-tz,u)=R_P(tz,u).
\]

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./formal_reflection.pdf}
\captionof*{figure}{Figure F2: Reflection through \(Q\) exchanges the two pairs and reverses
the offsets. Each dashed segment has midpoint \(Q\).}
\end{minipage}\end{center}

If \(Q\) coincides with an alternative, insert an intermediate first argument \(rz\). For sufficiently small positive dyadic \(r\), all four lists \(P\pm rz\pm u\) are full because \(P\pm u\) are full. Each coincidence to avoid has the form \(rz=\pm u\), \((1+r)z/2=\pm u\) or \((r+t)z/2=\pm u\). Since \(z\ne0\), only finitely many \(r\) are excluded. Compare first with \((rz,u)\) and then with \((tz,u)\). Interchanging the arguments proves the same result for scaling the second one.

\textbf{Extending the sign.} Given arbitrary nonzero \(z,u\in D\), define

\[
 F_P(z,u)=R_P(az,bu)
\]

using small positive dyadic \(a,b\) satisfying the reflection conditions. Such choices exist by §13, avoiding \(az=\pm bu\). To connect any two choices \((a,b),(a',b')\), first reduce \(a\) to a common smaller value \(c\) for which \(cz\) differs from \(\pm bu\) and \(\pm b'u\). Change \(b\) to \(b'\) and then \(c\) to \(a'\). The intermediate lists are full because reducing just one argument takes each list toward the mean of two full lists. Each step preserves the answer by separate scaling.

Set \(F_P(z,u)=0\) when either argument is zero. On \(D\times D\), \(F_P\) is symmetric, odd in each argument and invariant under separate positive scaling that preserves dyadic entries. It agrees with \(R_P\) under the reflection conditions. To compute \(F_P(v,v)\) for \(v\ne0\), scale the two arguments differently. This keeps \(P\) out of its own alternatives.

\textbf{Ranking changes.} For distinct nonzero changes \(v,w\), compare \(P+sv\) and \(P+sw\) at \(P\) for a common sufficiently small positive dyadic \(s\). Substituting \(z=s(v+w)/2\) and \(u=s(w-v)/2\) in \(R_P\) and removing the common scale gives

\[
 \sigma(P;P+sv,P+sw)=F_P\left(\frac{v+w}{2},\frac{w-v}{2}\right).
\]

For \(v=-w\) both sides vanish by Balance and the definition at zero. Otherwise separate scaling gives the equality. Thus the answer is independent of \(s\). Give identical changes the same rank. For any three distinct nonzero changes, one sufficiently small scale works for all three comparisons. Transitivity at \(P\) gives a weak order.

Write \(L_P(v)\) for the rank of \(v\). Tied changes share a rank. A positive sign gives \(L_P(v)<L_P(w)\), so the more similar alternative has the smaller rank. We still need to rank zero and compare rankings at different subjects.

\subsection*{17. Proof of invariance for shifts along the two arguments}\label{formalized:proof-of-invariance-for-shifts-along-the-two-arguments}
\addcontentsline{toc}{subsection}{17. Proof of invariance for shifts along the two arguments}

Could two full lists rank the same changes differently? First consider lists we can reach from one another using the changes being compared.

\begin{formalbox}

\textbf{Lemma 17 (moving the starting list).} Let \(P,Q\) be full. If \(Q-P\) is a dyadic linear combination of \(z,u\), then \(F_Q(z,u)=F_P(z,u)\). Consequently, the comparison of nonzero \(v,w\) is unchanged by shifting the starting list by a dyadic linear combination of \(v,w\).

\end{formalbox}

\textbf{Proof.} Zero arguments are immediate. Otherwise choose small \(az,bu\) as in §16. Keep the two alternatives \(P+az\pm bu\) fixed and move the subject to \(P'=P+\delta z\). At this subject the same alternatives are \(P'+(a-\delta)z\pm bu\). For sufficiently small dyadic \(\delta\) with \(|\delta|<a/2\) the reflection conditions still hold and both subjects lie on one ray from the common mean of the alternatives. Thus

\[
 F_P(z,u)=R_P(az,bu)=R_{P'}((a-\delta)z,bu)=F_{P'}(z,u).
\]

The middle equality uses Lemma 15, and the outer equalities use Lemma 16. Symmetry of \(F_P\) gives the same conclusion for a small move along \(u\).

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./formal_shift.pdf}
\captionof*{figure}{Figure F3: Moving the subject along \(z\) leaves the alternatives fixed.
The offset of their center from the subject changes from \(az\) to
\((a-\delta)z\).}
\end{minipage}\end{center}

To pass from a small move to \(Q-P=\alpha z+\beta u\), subdivide the move into \(2^k\) equal steps. Perform each step first along \(z\) and then along \(u\). Every entry on the segment of lists from \(P\) to \(Q\) is bounded below by the smallest entry of either endpoint. We can therefore choose one pair \(a,b\) small enough for the whole segment and then take \(k\) large enough that the intermediate lists and their reflections remain full. Further halving avoids any exceptional nonzero step sizes. Applying the small-move result finitely many times proves the claim. For the last assertion use \(z=(v+w)/2\) and \(u=(w-v)/2\), so that \(v=z-u\) and \(w=z+u\).

\subsection*{18. Proof of addition of signs}\label{formalized:proof-of-addition-of-signs}
\addcontentsline{toc}{subsection}{18. Proof of addition of signs}

To combine two signs at \(P\) by Agreement, we need two subjects facing the same alternatives. Lemma 17 lets us move the subjects so the alternatives match. Averaging the subjects then averages the first arguments of \(F_P\). By separate scaling, their average and sum give the same sign.

\begin{formalbox}

\textbf{Lemma 18 (addition of signs).} Fix a full \(P\) and a change \(u\). If \(F_P(z,u)\) and \(F_P(z',u)\) are nonnegative, then \(F_P(z+z',u)\) is nonnegative. It is positive if either premise is positive. Two zeros give zero. The same rules hold in the other argument.

\end{formalbox}

\textbf{Proof.} If \(u=0\) all signs are zero. Otherwise, for the three changes \(v=z,z',(z+z')/2\), choose one positive dyadic \(t\) avoiding \(tv=\pm u\) in all three cases. Take a positive dyadic \(s\) sufficiently small that the lists and reflections used here are full (§13).

Fix the alternatives \(P-su,P+su\). For each \(v\) use the subject \(Q_v=P-stv\). Its offset to the mean of the alternatives is \(stv\). Hence

\[
 \sigma(Q_v;P-su,P+su)=F_{Q_v}(v,u)=F_P(v,u).
\]

The first equality follows by §16 (or Balance for \(v=0\)), the second by §17.

The mean of \(Q_z,Q_{z'}\) is \(Q_{(z+z')/2}\). Agreement gives the desired sign at this mean, and separate scaling removes the factor \(1/2\). If the two subjects coincide, scaling alone suffices. Reversing the alternatives proves the assertion for two zeros. Symmetry exchanges the arguments.

\subsection*{19. Proof of the null subgroup and the least rank}\label{formalized:proof-of-the-null-subgroup-and-the-least-rank}
\addcontentsline{toc}{subsection}{19. Proof of the null subgroup and the least rank}

\begin{formalbox}

\textbf{Lemma 19 (zero rank).} Fix a full \(P\). Call a change \(v\) \textbf{null at \(P\)} if \(F_P(v,w)=0\) for every \(w\in D\). The null changes form an additive subgroup closed under halving. They comprise the least rank when the ranking of §16 is extended to zero. Every non-null change has \(F_P(v,v)>0\).

\end{formalbox}

\textbf{Proof. Why Affinity is needed.} Comparing \(v\) directly with zero at \(P\) would make \(P\) its own alternative. Instead compare moving halfway with moving the whole way. For \(v\ne0\) and sufficiently small positive dyadic \(s\), separate scaling gives

\[
 F_P(v,v)=R_P(3sv/4,sv/4)=\sigma(P;P+sv/2,P+sv).
\]

The first alternative is the Collection of the subject and the second alternative. If \(F_P(v,v)\le0\), Affinity implies that \(P\) and \(P+sv\) are indistinguishable. This holds for every sufficiently small \(s\).

Fix \(w\ne0,\pm v\). Take \(s\) small enough for both subjects to compare \(P-sw\) and \(P+sw\), with all reflected lists full. Balance gives a tie at \(P\), hence also at \(P+sv\). The mean of the alternatives is \(P\), so the second tie gives

\[
 0=F_{P+sv}(-v,w)=F_P(-v,w)
\]

by §17. Taking \(w=2v\) and using scaling and sign reversal covers \(w=\pm v\) as well. The case \(w=0\) is automatic. Thus \(v\) is null. Conversely a null change has \textbf{diagonal sign} \(F_P(v,v)=0\) by definition.

\textbf{Removing null changes.} Sign reversal, separate scaling and Lemma 18 show that the null changes contain zero and are closed under negation, halving and addition. Applying Lemma 18 in both orders shows that adding a null change to either argument preserves every sign.

Two nonzero null changes therefore tie in the ranking of §16. A nonzero null change \(w\) ranks below any non-null \(v\), since

\[
 F_P\left(\frac{v+w}{2},\frac{v-w}{2}\right)=F_P(v,v)>0.
\]

Give zero this same least rank, inserting a new least rank if there was no nonzero null change. We can now compare \(z-u\) with \(z+u\) even when one of them is zero. For all \(z,u\) we have

\[
 F_P(z,u)=+
 \quad\Longleftrightarrow\quad L_P(z-u)<L_P(z+u).
\]

Equality of ranks gives sign zero and the reverse inequality gives sign \(-\). For nonzero distinct changes this is §16. The new cases \(z=\pm u\) follow from the diagonal sign just proved and its reversal.

\textbf{Consequences.} Opposite changes tie by Balance, so \(L_P(-v)=L_P(v)\). Adding a null change to a ranked change preserves its rank by the comparison formula. Multiplying both changes by a common positive dyadic preserves their order. Finally, if \(v\) is non-null and \(0<a<b\) are dyadic, the comparison of \(av\) with \(bv\) has arguments \((a+b)v/2\) and \((b-a)v/2\). Both factors are positive, so the sign is \(F_P(v,v)>0\). Hence \(L_P(av)<L_P(bv)\).

\subsection*{20. Proof of the Archimedean bounds}\label{formalized:proof-of-the-archimedean-bounds}
\addcontentsline{toc}{subsection}{20. Proof of the Archimedean bounds}

Can any non-null change \(h\) serve as a standard? It would fail if some change outranked every multiple of \(h\). The third bound rules this out. The first two show how to derive it from a finite witness to Stability.

\begin{formalbox}

\textbf{Lemma 20 (finite comparison bounds).} Fix a full \(P\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(z\) lies between two changes on a line of lists, its rank cannot exceed both endpoint ranks. Explicitly, for \(z,t\in D\) and \(a,b>0\) with \(at,bt\in D\), \(L_P(z)\le\max\{L_P(z-at),L_P(z+bt)\}\).
\item
  If \(L_P(x)<L_P(y)\), then \(L_P(x)<L_P(qy)\) for some \(q=1-2^{-k}\) with \(k\ge1\).
\item
  For every non-null \(h\) and every \(v\), some positive integer multiple of \(h\) ranks strictly above \(v\).
\end{enumerate}

\end{formalbox}

The third bound is the Archimedean property.

\textbf{Proof of 1.} For a change \(t\) and positive dyadic \(a,b\), suppose that \(L_P(z)\) exceeds both \(L_P(z-at)\) and \(L_P(z+bt)\). By §19 and separate scaling these inequalities give

\[
 F_P(2z-at,t)>0,\qquad F_P(2z+bt,t)<0.
\]

But \(2z+bt=(2z-at)+(a+b)t\), and \(F_P((a+b)t,t)\ge0\) by the diagonal sign. Lemma 18 contradicts the second inequality. The same argument works for any positive \(a,b\) with \(at,bt\in D\), since separate scaling requires only that the resulting changes be dyadic.

\textbf{Proof of 2.} If \(x=0\), take \(q=1/2\). Otherwise choose a common positive dyadic \(s\) small enough to compare \(P+sx\) and \(P+sy\) at \(P\). The subject strictly favors the first. At step \(k\) of Stability the second alternative has become \(P+s(1-2^{-k})y\). Each of these changes remains small enough to use §16. The finite witness supplied by Stability gives the required strict inequality, skipping any unavailable question.

\textbf{Proof of 3.} We may reverse \(h\) so that \(F_P(v,h)\ge0\). Since \(F_P(h,h)>0\) and \(F_P(2v,h)\ge0\), Lemma 18 gives \(F_P(2v+h,h)>0\). This compares \(2v\) with \(2(v+h)\), so \(L_P(v+h)>L_P(v)\). Part 2 gives \(m=2^k\) and \(q=1-1/m\) with \(L_P(q(v+h))>L_P(v)\). Now

\[
 q(v+h)=qv+\frac{1}{m}(m-1)h.
\]

The change on the left lies between \(v\) and \((m-1)h\). By part 1, the other endpoint must rank at least as high as \(q(v+h)\) and therefore strictly above \(v\). This supplies the bound used in Archimedean measurement (\workcite{ref-holder}{Hölder 1901}) from the finite witness in Stability.

\subsection*{21. Proof that the ranking is independent of the full base}\label{formalized:proof-that-the-ranking-is-independent-of-the-full-base}
\addcontentsline{toc}{subsection}{21. Proof that the ranking is independent of the full base}

Neither transfer in §11 affects \(E\). No combination of them can move us from \(P\) to \(Q\), since \(E\)'s share rises from \(1/8\) to \(3/8\). So Lemma 17 cannot compare the two rows directly.

Instead try the change \(h=Q-P\) itself as a common standard. Compare \(v\) with \(h\), then \(w\) with \(h\). In each comparison the move from \(P\) to \(Q\) is now along one of the changes being compared, exactly the move Lemma 17 permits. We will need these comparisons at different scales.

\begin{formalbox}

\textbf{Lemma 21 (common order).} For any full lists \(P,Q\) and changes \(v,w\),

\[
 L_P(v)\le L_P(w)\quad\Longleftrightarrow\quad L_Q(v)\le L_Q(w).
\]

\end{formalbox}

Consequently \(F_P=F_Q\).

\textbf{Proof. A common standard.} If \(P=Q\) the orders agree. Otherwise compare positive dyadic multiples of each nonzero change with \(h\) at both bases. These comparisons will recover the whole order, including its least rank.

First suppose \(h\) is non-null at \(P\). Then \(L_P(h)<L_P(2h)\), so the same is true at \(Q\). At either list, a change \(v\) is non-null exactly when some positive multiple of \(v\) ranks above \(h\), by §20. The two lists therefore agree on which changes are null.

\textbf{How much of \(v\) reaches the rank of \(h\)?} For non-null \(v\) define the \textbf{cut} as the supremum of the positive dyadic factors \(a\) for which \(av\) ranks at or below \(h\).

\[
 b_P(v)=\sup\{a>0\text{ dyadic}:L_P(av)\le L_P(h)\}.
\]

This is positive and finite. A sufficiently large multiple of \(v\) exceeds \(h\), and a sufficiently large power-of-two multiple of \(h\) exceeds \(v\). Scaling the latter comparison down gives a positive member of the set. Since every test defining the set has the same result at \(Q\), we have \(b_P(v)=b_Q(v)\). Strict increase along a non-null ray gives a strict comparison below the cut and the opposite strict comparison above it. No answer at the cut itself is needed.

\textbf{Recovering the order from the cuts.} Suppose \(L_P(v)<L_P(w)\) and both changes are non-null. By §20 choose \(0<q<1\) dyadic with \(L_P(v)<L_P(qw)\). For every positive dyadic \(a<b_P(w)/q\) we have

\[
 L_P(av)<L_P(aqw)<L_P(h).
\]

Thus \(b_P(v)\ge b_P(w)/q>b_P(w)\). A larger change reaches the standard with a smaller multiplier. Choose a dyadic \(a\) strictly between the two cuts. They are unchanged at \(Q\), so

\[
 L_Q(av)<L_Q(h)<L_Q(aw).
\]

Thus \(L_Q(v)<L_Q(w)\). Interchanging \(P,Q\) proves the converse. Totality then gives agreement on ties. Null changes already occupy the least rank at both lists.

\textbf{When \(h\) is null.} If some \(v\) is non-null at \(P\), take a small positive dyadic \(s\) for which \(T=Q+sv\) is full. The change \(T-P=h+sv\) is non-null at \(P\) by §19. The preceding argument therefore gives the same order at \(P\) and \(T\). In that order \(Q-T=-sv\) is non-null, so the argument applies again from \(T\) to \(Q\). If every change is null at \(P\) but some change is non-null at \(Q\), starting at \(Q\) gives a contradiction by the cases just proved.

We may now write \(L\) for the common order and \(F\) for the common sign, since §19 recovers the sign from the order. For distinct individual labels \(A,B\), the change from \(A\) to \(B\) is \(e_B-e_A\). Reversal negates it and preserves its rank. We can rank even disjoint pairs by comparing small common multiples at one full list. This constructs a symmetric order before assigning numbers to ranks. It remains to verify that the order recovers questions asked at individual labels, whose lists are never full here.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./formal_ranking.pdf}
\captionof*{figure}{Figure F4: The dashed segments translate one comparison to the other.
For sufficiently small common \(s\), the two subjects give the same
ranking of \(v\) and \(w\).}
\end{minipage}\end{center}

In §11 the two rows therefore agree for sufficiently small transfers. What about the original amounts? And what about the question at \(A\)?

\subsection*{22. Proof of a numerical measure for the ranking}\label{formalized:proof-of-a-numerical-measure-for-the-ranking}
\addcontentsline{toc}{subsection}{22. Proof of a numerical measure for the ranking}

In §21 we scaled the change \(v\) to reach a fixed standard. Now reverse the roles. How much of a fixed unit can we take before exceeding the rank of \(v\)?

\begin{formalbox}

\textbf{Lemma 22 (measurement).} There is a nonnegative function \(N\) on \(D\) with

\[
 L(v)\le L(w)\quad\Longleftrightarrow\quad N(v)\le N(w).
\]

\end{formalbox}

Its zeros are precisely the null changes. It satisfies \(N(av)=|a|N(v)\) for dyadic \(a\) and the triangle inequality \(N(v+w)\le N(v)+N(w)\).

\textbf{Proof. Choosing a unit.} If all changes are null, take \(N=0\). Otherwise choose a non-null change \(e\) and define

\[
 N(v)=\sup\{r\ge0\text{ dyadic}:L(re)\le L(v)\}.
\]

In particular \(N(e)=1\). The bounds of §20 give finiteness and positivity on non-null changes. The definition gives monotonicity, evenness and value zero on the null subgroup.

\textbf{Scaling and strict comparisons.} For non-null \(v\) choose dyadics \(0\le r<N(v)<t\). Then \(L(re)<L(v)<L(te)\). Scaling by a positive dyadic \(a\) gives \(ar\le N(av)\le at\). Taking \(r,t\) arbitrarily close to \(N(v)\) proves \(N(av)=aN(v)\). Null changes and zero factors are immediate, and evenness handles negative factors. If \(L(x)<L(y)\), §20 gives \(q<1\) with \(L(x)<L(qy)\). Hence \(N(x)\le qN(y)<N(y)\). The numerical measure thus preserves and reflects the entire order.

\textbf{Triangle inequality.} Choose positive dyadics \(a>N(x)\) and \(b>N(y)\). We want \(N(x+y)\le a+b\). By §20 it suffices to put a multiple of \(x+y\) between two changes whose measures we can bound. Multiplying \(x\) by \(b\) and \(y\) by \(a\) gives both the same upper bound \(ab\). To combine the two without dividing by \(a+b\), put \(z=ab(x+y)\) and \(t=ay-bx\). Then

\[
 z-bt=(a+b)bx,\qquad z+at=(a+b)ay.
\]

Both have measure at most \(ab(a+b)\) by homogeneity. The measure at \(z\) cannot exceed both, so \(abN(x+y)\le ab(a+b)\). Divide by \(ab\) and take \(a,b\) down to \(N(x),N(y)\). This proves \(N(x+y)\le N(x)+N(y)\) and in particular

\[
 \big|N(x)-N(y)\big|\le N(x-y).
\]

This estimate lets us perturb a list while preserving a strict comparison.

\subsection*{23. Proof that the measure recovers every answer}\label{formalized:proof-that-the-measure-recovers-every-answer}
\addcontentsline{toc}{subsection}{23. Proof that the measure recovers every answer}

\begin{formalbox}

\textbf{Lemma 23 (recovery).} For every permissible question,

\[
 X\succeq_P Y \quad\Longleftrightarrow\quad N(X-P)\le N(Y-P).
\]

\end{formalbox}

\textbf{Proof.} At a full list we could reflect small changes (§16). At an individual label only one share is positive. Even a small reflection may produce a negative entry. How can we recover the answer without that reflection?

Write \(M=(X+Y)/2\), \(z=M-P\) and \(u=(Y-X)/2\). Then \(X-P=z-u\) and \(Y-P=z+u\). By §§19--22, comparing \(N(z-u)\) with \(N(z+u)\) predicts the sign \(F(z,u)\). We must show that \(\sigma(P;X,Y)\) actually has that sign. If \(z=0\), Balance gives the predicted tie. Assume \(z\ne0\).

\textbf{Step 1. Both alternatives are full.} Move the subject toward \(M\) to \(P'=M-sz\) with \(s>0\) dyadic and small, avoiding \(sz=\pm u\). This is a full list, and Lemma 15 preserves the answer. The four lists for reflection at \(P'\) are

\[
 P'+sz-u=X,\quad P'+sz+u=Y,\quad
 P'-sz-u=X-2sz,\quad P'-sz+u=Y-2sz.
\]

All are full for sufficiently small \(s\) because every entry of both \(X,Y\) is positive. Thus the actual answer at \(P'\) is \(R_{P'}(sz,u)=F(z,u)\) by separate scaling and the common order.

\textbf{Step 2. One alternative is full.} Suppose it is \(Y\). The mean \(M\) is still full, so we can move to \(P'\) as above. We need just one reflection,

\[
 X'=2P'-X=Y-2sz.
\]

For sufficiently small \(s\), \(X'\) is full and differs from \(Y\) since \(z\ne0\). Balance ties \(X\) and \(X'\) at \(P'\). Lemma 14 allows substitution, and Step 1 applies to \(X',Y\). The prediction is also unchanged by the substitution, since \(X'-P'=-(X-P')\) and \(N\) is even. Thus the answer at \(P'\) is \(F(sz,u)=F(z,u)\). Reversal covers the case where only \(X\) is full.

When neither alternative is full, three cases remain.

\textbf{Step 3. Unequal measures.} Suppose \(N(X-P)<N(Y-P)\). Choose a dyadic \(0<a<1\) with

\[
 N(X-P)<aN(Y-P)<N(Y-P).
\]

The list \(Z=(1-a)P+aY\) has the intermediate measure from \(P\). To obtain a full list, take a full \(T\) and set \(U=(1-b)Z+bT\) for a small positive dyadic \(b<1\). By §22 the change in the intermediate measure is at most \(bN(T-Z)\). Choose \(b\) so that both inequalities remain strict.

Now \(U\) differs from \(P,X,Y\) and is full. Both new comparisons pass Participation. Step 2 gives \(X\succ_P U\) and \(U\succ_P Y\), so Transitivity gives the required \(X\succ_P Y\). Reverse the alternatives for the other strict order.

\textbf{Step 4. Equal positive measures.} Suppose both measures equal \(d>0\) but \(P\) strictly favors \(X\). Stability gives a permissible comparison in which \(P\) still favors \(X\) over \(Y_k\). Yet

\[
 N(Y_k-P)=(1-2^{-k})d<d.
\]

The preceding steps force \(P\) to favor \(Y_k\). The same contradiction rules out a strict preference for \(Y\).

\textbf{Step 5. Both measures are zero.} Shortening the losing change would now leave its measure zero. Instead change the subject. The triangle inequality gives \(N(X-Y)=0\), so the two measures agree at every subject.

Every full subject \(T\) must tie \(X,Y\). Indeed, if \(T\) favored \(X\), Stability would give a permissible comparison with \(Y_k=2^{-k}T+(1-2^{-k})Y\) still losing. But \(Y_k\) is full, and its measure from \(T\) is at most that of \(X\). Step 2 excludes this preference, and reversal excludes the other one.

If \(P\) is full we are done. Otherwise choose any full \(T\). Both \(T\) and \(J(P,T)\) are full and therefore tie the two nonfull alternatives. A strict answer at \(P\) would force the same strict answer at \(J(P,T)\) by Agreement. Thus \(P\) also gives a tie.

\textbf{The three answers in §11.} We can now return to the original transfers. Since \(M=(e_A+e_C)/2\) as a list, we have

\[
 v=(e_B-e_A)/4,\qquad w=(M-e_A)/4.
\]

Thus both rows compare \(N(e_B-e_A)/4\) with \(N(M-e_A)/4\). Canceling the common factor gives precisely the comparison at \(A\). By Lemma 23,

\[
 \sigma(P;P+v,P+w)=\sigma(Q;Q+v,Q+w)=\sigma(A;B,M).
\]

We have proved the agreement predicted by a drawing. It remains to show that \(N\) gives Euclidean distances.

\subsection*{24. Proof of extension and reflection}\label{formalized:proof-of-extension-and-reflection}
\addcontentsline{toc}{subsection}{24. Proof of extension and reflection}

A \textbf{real change} is a list of real entries summing to zero. A \textbf{seminorm} satisfies the nonnegativity, scaling and triangle laws of Lemma 22 with all real factors allowed. It may vanish on a nonzero change. We call a real change \textbf{null} if its measure is zero, extending the terminology of §19 by Lemma 22.

\begin{formalbox}

\textbf{Lemma 24 (reflection and exchange).} The measure \(N\) extends uniquely to a continuous seminorm on the real space of lists of sum zero. In this space we have the reflection law

\[
 N(x-y)=N(x+y)\quad\Longrightarrow\quad
 N(x-ty)=N(x+ty)\quad(t\in\mathbb R)
\]

\end{formalbox}

and the exchange law

\[
 N(u)=N(v)\quad\Longrightarrow\quad
 N(au+bv)=N(bu+av)\quad(a,b\in\mathbb R).
\]

\textbf{Why reflection matters.} The triangle inequality alone would allow the taxicab norm \(m(a,b)=|a|+|b|\). Take \(x=(1,2)\) and \(y=(1,-1)\). Then

\[
 m(x-y)=m(x+y)=3,\qquad m(x-2y)=5,\quad m(x+2y)=3.
\]

Doubling \(y\) breaks the tie. We will show that separate scaling in §16 rules this out for \(N\). The hypothesis \(N(x-y)=N(x+y)\) is the isosceles orthogonality relation studied by \workcite{ref-james}{James 1945}. It makes sense before we have an inner product.

\textbf{Proof of extension.} We know \(N\) on dyadic changes. To assign a value to a real change by approximation, we must ensure that small errors in individual entries give a small error in \(N\). Fix a label \(o\). In the basis \(e_i-e_o\) for \(i\ne o\), the lists in \(D\) are those with dyadic coefficients. They are dense in the real space. By §22,

\[
 N\left(\sum_{i\ne o} a_i(e_i-e_o)\right)
 \le \sum_{i\ne o}|a_i|N(e_i-e_o).
\]

Together with the bound on \(|N(x)-N(y)|\), this gives a unique continuous extension. Approximation of both lists and scalars by dyadic ones gives the triangle inequality and real absolute homogeneity. The real space enters only in constructing the representation.

\textbf{Proof of reflection.} A strict comparison survives small perturbations. A tie can break when we approximate real changes by dyadic ones. We approach the tie from both sides to obtain both inequalities.

Fix a positive integer \(k\). For dyadic changes, separate scaling of the sign carries \(N(x-y)<N(x+y)\) to the same strict inequality with \(ky\) in place of \(y\). If the original inequality is strict for real vectors, it persists along sufficiently close dyadic approximations. Continuity therefore gives \(N(x-ky)\le N(x+ky)\) in the limit.

Suppose now that \(N(x-y)=N(x+y)>0\). To make the sum larger while keeping the difference fixed, add the same small multiple of the sum to both arguments. Put

\[
 x'=x+s(x+y),\qquad y'=y+s(x+y),\qquad s>0.
\]

Then \(x'-y'=x-y\) and \(x'+y'=(1+2s)(x+y)\). This produces the strict premise just treated. Letting \(s\) decrease to zero gives \(N(x-ky)\le N(x+ky)\). Replace \(y\) by \(-y\) to get the reverse inequality. If both original measures vanish, the triangle inequality applied to the sum and difference shows \(N(x)=N(y)=0\).

For \(t=m/n\) with positive integers \(m,n\), first replace \(y\) by \(my\), then interchange the arguments using evenness and replace \(x\) by \(nx\). Divide the resulting equality by \(n\). Reversal and continuity give every real \(t\).

\textbf{Proof of exchange.} Swapping the coefficients in \(au+bv\) leaves the contribution along \(u+v\) unchanged and reverses the one along \(u-v\). This is the sign change that reflection allows. Set \(x=(u+v)/2\) and \(y=(u-v)/2\). The hypothesis \(N(u)=N(v)\) gives the reflection hypothesis for \(x,y\). The combinations \(au+bv\) and \(bu+av\) are \((a+b)x\pm(a-b)y\). For \(a+b\ne0\) use reflection with \(t=(a-b)/(a+b)\) and homogeneity. For \(a+b=0\) use evenness.

\textbf{Remark. Why a neutral answer matters.} Suppose \(P\) favors \(X\) over \(Y\) and put \(M=J(X,Y)\). When all three questions are permissible, Balance says that \(M\) ties the alternatives and Agreement says that \(J(P,M)\) still favors \(X\). How much of this conclusion do we need? Given the continuous seminorm above and the recovery of answers in §23, it suffices to rule out a reversal.

Fix a full list \(P\) on at least three labels. Choose nonzero dyadic changes \(x,y\) with \(x\ne\pm y\) and \(x\ne\pm 2y\). For a sufficiently small positive dyadic \(s\), put

\[
 X=P+s(x-y),\qquad Y=P+s(x+y).
\]

Then \(M=P+sx\) and \(J(P,M)=P+sx/2\). All five lists are full and distinct, so all three questions pass Participation (§13). From \(P\) the changes to \(X,Y\) are \(s(x-y),s(x+y)\). From \(J(P,M)\) they are \((s/2)(x-2y),(s/2)(x+2y)\). Thus the rule against reversing a preference gives

\[
 N(x-y)<N(x+y)\quad\Longrightarrow\quad N(x-2y)\le N(x+2y).
\]

The allowed dyadic pairs are dense. The strict premise and continuity therefore give the same implication for real changes. Approaching a tie from both sides as in the proof of reflection gives \(N(x-2y)=N(x+2y)\) whenever \(N(x-y)=N(x+y)\).

Identifying changes whose difference is null gives a normed space. By \workcite{ref-lorch}{Lorch's criterion}, preserving ties for this single factor \(2\) already forces its norm to come from an inner product. The proof below establishes the parallelogram identity directly.

\subsection*{25. Proof of the parallelogram identity}\label{formalized:proof-of-the-parallelogram-identity}
\addcontentsline{toc}{subsection}{25. Proof of the parallelogram identity}

\begin{formalbox}

\textbf{Lemma 25 (parallelogram law).} For all real changes \(x,y\),

\[
 N(x+y)^2+N(x-y)^2=2N(x)^2+2N(y)^2.
\]

\end{formalbox}

\textbf{Proof.} Call \(x,y\) a \textbf{reflecting pair} if \(N(x-y)=N(x+y)\). We first prove \(N(ax+by)^2=a^2+b^2\) for a reflecting pair of unit measure. This suffices because the sum and difference of any two unit vectors form a reflecting pair.

To prove two nonnegative coefficients equal, we will compare measures. For a reflecting pair \(z,x\) with \(N(x)=1\), we will show that \(N(z+ax)\) determines \(a\) uniquely for \(a\ge0\). First consider a step that leaves the measure unchanged in both directions.

\textbf{Three equal values.} Suppose \(N(z+w)=N(z-w)=N(z)\). We can repeat the step \(w\) any whole number of times without changing the measure. The coefficients \(k+1,-k\) sum to one, so exchanging them keeps the \(z\) term fixed and relates two consecutive steps. Exchange the equal-measure vectors \(z+w\) and \(z\) with these coefficients. Reflection then gives

\[
 N(z+(k+1)w)=N(z-kw)=N(z+kw).
\]

Induction gives \(N(z+kw)=N(z)\) for every nonnegative integer \(k\). Hence \(kN(w)\le N(z+kw)+N(z)=2N(z)\) for every \(k\), forcing \(N(w)=0\).

\textbf{Uniqueness on one side.} Suppose \(N(x)=1\) and \(N(z-x)=N(z+x)\). Let \(a,b\ge0\) and suppose \(N(z+ax)=N(z+bx)\). If \(a\ne b\), we can reduce to the three equal values just considered. Choose coefficients that sum to one to retain \(z\), and whose weighted sum of \(a,b\) is zero to cancel \(x\). These are \(-b/(a-b),a/(a-b)\). Exchanging the coefficients makes the coefficient of \(x\) equal to \(a+b\). Thus

\[
 N(z)=N(z+(a+b)x)=N(z-(a+b)x),
\]

where the last equality uses reflection. The preceding paragraph would give \(N((a+b)x)=0\), impossible since \(a+b>0\). Therefore \(a=b\).

\textbf{The sum of squares for a reflecting pair.} Take \(N(x)=N(y)=1\) and \(N(x-y)=N(x+y)\). By reflection and homogeneity we can reverse the sign of either coefficient in \(ax+by\) without changing its measure. Put \(w=ax+by\) and \(r=N(w)\). Since \(2ax\) is the sum of \(ax+by\) and \(ax-by\), the triangle inequality gives \(|a|\le r\).

We want \(r^2-a^2=b^2\). Both sides are nonnegative, so we can use them as the two coefficients of \(x\) in the uniqueness result. We need the same \(y\) term on both sides and the same measure. To obtain \(r^2-a^2\), form \(r(rx)-aw\). This leaves \(-ab y\) as the other term. Since \(w\) and \(rx\) both have measure \(r\), we can exchange them. The \(x\) terms then cancel.

\[
\begin{aligned}
 N((r^2-a^2)x-ab y)
 &=N(-aw+r(rx))\\
 &=N(rw-a(rx))=|rb|.
\end{aligned}
\]

Next exchange \(x,y\) in \(bw=ab x+b^2y\). This gives \(N(b^2x+ab y)=|b|r\). Reversing the sign of the \(y\) component in the first calculation now yields

\[
 N((r^2-a^2)x+ab y)=N(b^2x+ab y).
\]

Apply uniqueness on one side with \(z=ab y\). Both coefficients of \(x\) are nonnegative, so \(r^2-a^2=b^2\). Normalization gives the same conclusion for any reflecting pair of non-null vectors. Adding a null vector leaves the measure unchanged by the triangle inequality.

\textbf{An arbitrary pair.} For non-null \(x,y\) write \(u=x/N(x)\) and \(v=y/N(y)\). The vectors \(u+v,u-v\) satisfy the reflection hypothesis because their sum and difference are \(2u,2v\). To handle \(x+y\) and \(x-y\) together, keep the coefficients variable for now. Writing \(au+bv=\tfrac12(a+b)(u+v)+\tfrac12(a-b)(u-v)\) and applying the sum of squares formula gives

\[
 N(au+bv)^2=\tfrac14(a+b)^2N(u+v)^2+\tfrac14(a-b)^2N(u-v)^2.
\]

Setting \(a=1,b=0\) gives \(N(u+v)^2+N(u-v)^2=4\). Adding the formulas for \(b\) and \(-b\) therefore gives \(2(a^2+b^2)\). Taking \(a=N(x),b=N(y)\) proves the parallelogram law. If either vector is null the identity follows directly from invariance under addition of a null vector.

\subsection*{26. Proof of the forward representation (T1)}\label{formalized:proof-of-the-forward-representation-t1}
\addcontentsline{toc}{subsection}{26. Proof of the forward representation (T1)}

\textbf{Proof of T1, forward direction.} Identify two real changes when their difference has measure zero. Write \([v]\) for the resulting class of \(v\). On this quotient the value \(\|[v]\|=N(v)\) is well defined by the triangle inequality and vanishes only on the zero class. This norm satisfies the parallelogram identity of §25. We use the real version of the \workcite{ref-jordan-von-neumann}{Jordan--von Neumann characterization} to obtain the inner product

\[
 \langle [x],[y]\rangle=\tfrac14\big(N(x+y)^2-N(x-y)^2\big).
\]

\textbf{Locating the labels.} Use the fixed label \(o\) as origin and set \(p_i=[e_i-e_o]\). For a participant \(X\) the shares sum to one, so its mark and its distance from the mark of \(P\) satisfy

\[
 p_X=\sum_i X_i p_i=[X-e_o],\qquad
 \|p_X-p_P\|=N(X-P).
\]

Thus averaging shares averages marks. Lemma 23 now tells us that this one drawing gives every answer. Separation ensures that different labels have different marks, since coincident marks give identical answers to all common questions. The space of real changes has dimension \(n-1\), so the quotient has dimension at most \(n-1\).

\textbf{On the characterization.} The 1935 paper treats complex spaces and notes the analogous real case. The \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Representation/InnerProduct/Inner.lean\#L16}{Lean construction} verifies the parallelogram identity on the quotient and applies \workcite{ref-mathlib}{mathlib's real inner product construction}.

\subsection*{27. Proof of the converse (T1)}\label{formalized:proof-of-the-converse-t1}
\addcontentsline{toc}{subsection}{27. Proof of the converse (T1)}

\textbf{Proof of T1, reverse direction.} Assign arbitrary distinct positions to the current labels. Evaluate lists by weighted sums. Equality of lists implies equality of positions, and every pair averages the two positions. Restrict comparison of distances to the permitted questions. Numerical order gives Selection and Transitivity. For fixed alternatives the expression

\[
 \|p_P-p_Y\|^2-\|p_P-p_X\|^2
 =2\langle p_P,p_X-p_Y\rangle+\|p_Y\|^2-\|p_X\|^2
\]

is affine in the subject. Its value at a pair is the average of the two values, which proves Agreement, including strictness. This is the intermediate-preference property discussed in \workcite{ref-demange}{Demange 2012, §2.1}.

The pair ties its members, proving Balance. For Affinity, distinguishable members have different positions, since coincident marks never distinguish participants. Each member is then half as far from the pair as from the other member, so each strictly prefers the pair.

\textbf{Separation.} When \(n\ge3\), start with a full list and pair it repeatedly with each of two distinct labels separately. The resulting full lists can be put within a third of the separation of the corresponding marks in finitely many steps. The two labels favor opposite lists and §13 permits both questions.

\textbf{Stability.} By induction on \(k\), \(p_{Y_k}-p_P=(1-2^{-k})(p_Y-p_P)\). For a strict preference choose a finite \(k\) making this length greater than \(\|p_X-p_P\|\). The new list retains every label of \(Y\) and thus the original distinct representatives work. Strictness excludes equality with \(X\), and the positive length excludes equality with \(P\). This proves T1.

\section*{Part III. What the answers determine}\label{formalized:part-iii.-what-the-answers-determine}
\addcontentsline{toc}{section}{Part III. What the answers determine}

By §27 each drawing in Figure F1 gives a complete system obeying all six laws. The individual answers agree even though the dimensions differ. We saw how one Collection question separates these drawings. Can two different shapes still agree on \emph{all} the answers? And how much can a finite record settle?

\subsection*{Comparison rules (paper §§24, 42.1)}\label{formalized:comparison-rules-paper-24-42.1}
\addcontentsline{toc}{subsection}{Comparison rules (paper §§24, 42.1)}

\textbf{T2a. Substitution and choice.} At a fixed subject, tied alternatives are interchangeable in every comparison available for both. Every nonempty finite family of pairwise comparable alternatives has a most similar member.

\textbf{T2b. Common context.} Pairing the subject and both alternatives with the same participant \(T\) preserves the answer. In symbols,

\[
 \sigma(J(P,T);J(X,T),J(Y,T))=\sigma(P;X,Y)
\]

whenever all three pairings and both questions are permissible.

\subsection*{Proof of the comparison rules (T2)}\label{formalized:proof-of-the-comparison-rules-t2}
\addcontentsline{toc}{subsection}{Proof of the comparison rules (T2)}

\textbf{T2a. Substitution and choice.} Lemma 14 gives substitution directly. To find a most similar member, start with any member. Compare it with the next, keeping the one the subject favors or either at a tie. Continue through the family. By Transitivity each retained member is at least as similar to the subject as all others considered so far. Neither argument needs T1.

\textbf{T2b. Common context.} In the drawing supplied by T1, pairing \(P,X,Y\) each with \(T\) changes the two displacements from \(p_X-p_P,p_Y-p_P\) to \((p_X-p_P)/2,(p_Y-p_P)/2\). Both distances are halved, preserving the comparison including ties. This calculation allows the support of \(T\) to overlap any of the other supports.

\subsection*{Shape and distinguishability (paper §§9--11, 32, 40--41, 46--47)}\label{formalized:shape-and-distinguishability-paper-911-32-4041-4647}
\addcontentsline{toc}{subsection}{Shape and distinguishability (paper §§9--11, 32, 40--41, 46--47)}

\textbf{T3a. Symmetry and ordering.} All comparisons of individual points agree with one weak order on unordered pairs of distinct labels. The answers determine this order even for pairs with no endpoint in common. Distances are positive for distinct labels and satisfy the triangle inequality.

\textbf{T3b. Ratios and rigidity.} Any two drawings of the same complete system give the same ratios of pairwise distances. After choosing a common unit and translating corresponding origins to zero, there is a linear isometry of the spans carrying each mark to its counterpart. In particular, the dimension of the affine span is determined. With fewer than two labels the span has dimension zero and no unit is needed.

\textbf{T3c. Distinguishability.} For \(n\ge3\), two participants give the same answers as subjects to all common questions exactly when their marks coincide. For every \(n\), indistinguishable participants may replace one another as alternatives whenever both questions are permissible.

\subsection*{28. Proof of symmetry, comparison and uniqueness (T3)}\label{formalized:proof-of-symmetry-comparison-and-uniqueness-t3}
\addcontentsline{toc}{subsection}{28. Proof of symmetry, comparison and uniqueness (T3)}

\textbf{T3a. Symmetry and ordering.} In any drawing the separation of two marks is symmetric. Distinct labels have positive separation by §26. The triangle inequality holds for the inner product norm. For pairs \(AB,CD\) with no endpoint in common, ask \(J(A,C)\) about \(J(B,C)\) and \(J(A,D)\). These three lists are distinct and representatives \(A,B,D\) work. The two lengths being compared are \(AB/2,CD/2\). For pairs sharing an endpoint, ask at that endpoint. The cycle in Figure 4 of the paper would require \(AB<AZ\), \(BZ<AB\) and \(AZ<BZ\) simultaneously.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./formal_disjoint.pdf}
\captionof*{figure}{Figure F5: From \((A,C)\) the heavy segments to \((B,C)\) and \((A,D)\)
are parallel to \(AB\) and \(CD\), respectively, and half as long.}
\end{minipage}\end{center}

\textbf{T3b. Ratios.} The transfers in §11 tested \(AB/AC\) against \(1/2\). Varying the amounts lets us test any positive rational ratio. Suppose \(n\ge3\). To compare \(AB/CD\) with \(a/b\) for positive integers \(a,b\), take the two changes

\[
 v=b(e_B-e_A),\qquad w=a(e_D-e_C).
\]

Choose a full list \(P\) and a positive dyadic \(s\) small enough that \(P+sv\) and \(P+sw\) are full. If \(v=w\), the ratio is \(a/b\) in every drawing. Otherwise §13 permits the question at \(P\) about those two lists. In every drawing their distances from \(P\) are \(sb\,AB\) and \(sa\,CD\). Thus one question compares \(AB/CD\) with \(a/b\). If two drawings gave different ratios, a rational strictly between them would give opposite answers. With two labels there is only one length to normalize.

\workcite{ref-tversky-krantz}{Tversky and Krantz 1970}, Theorem 1(b), give conditions under which dissimilarity judgments determine an interval scale within each specified dimension. Here one choice of unit fixes every pairwise distance.

\textbf{Rigidity.} For zero or one label both spans are zero. Otherwise use the same pair of labels as the unit of length in both drawings and translate the same label to the origin. The \textbf{Gram matrix} lists all inner products of the resulting vectors, one row and column per label. The distances determine every entry by the identity \(2\langle x,y\rangle=\|x\|^2+\|y\|^2-\|x-y\|^2\). Sending corresponding generators to each other preserves all inner products and is well defined since every zero combination has squared length zero in both drawings. The isometry fixes relative shape and intrinsic dimension. Translation and common positive scaling preserve all answers.

\subsubsection*{28.1 Proof that answers as subjects suffice (T3)}\label{formalized:proof-that-answers-as-subjects-suffice-t3}
\addcontentsline{toc}{subsubsection}{28.1 Proof that answers as subjects suffice (T3)}

\textbf{T3c. Distinguishability.} Suppose \(n\ge3\) and participants \(P,Q\) have marks at distance \(d>0\). Form \(J(P,Q)\) and mix it once with \(P\). Its mark is now at distance \(d/4\) from the mark of \(P\). Mix this list with a full list in a sufficiently small positive dyadic share. The resulting full list \(X\) has distance strictly between \(0\) and \(d/2\) from \(P\). Do the same for \(Q\) to obtain \(Y\). These are finite Collections on the existing labels.

By the triangle inequality \(P\) strictly favors \(X\) and \(Q\) strictly favors \(Y\). Both alternatives differ from each other and from both subjects. Their full support permits both questions. Conversely, coincident marks give the same answer to every common question by T1. Substitution as either alternative then also leaves the comparison unchanged. For \(n<3\) there are no permissible questions in any role.

\subsection*{Consistency of a finite record}\label{formalized:consistency-of-a-finite-record}
\addcontentsline{toc}{subsection}{Consistency of a finite record}

For a list of coefficients \(v\), the squared length of \(\sum_i v_i p_i\) is \(v^{\mathsf T}Gv\) when \(G\) is the Gram matrix of the marks. In particular \(G\) is \textbf{positive semidefinite}, meaning it is symmetric and this expression is nonnegative for every real \(v\). Taking \(v=X-P\) gives the squared distance between the marks of \(X\) and \(P\).

\textbf{T3d. Finite consistency.} A finite record is consistent exactly when a single drawing realizes all its decisions. This is equivalent to feasibility of a finite system of linear constraints on a positive semidefinite matrix indexed by the labels. An answer is forced by a consistent record exactly when adding that answer preserves feasibility and adding either other answer does not.

\subsection*{29. Proof of the finite record test (T3)}\label{formalized:proof-of-the-finite-record-test-t3}
\addcontentsline{toc}{subsection}{29. Proof of the finite record test (T3)}

\textbf{T3d. Finite consistency.} Take a symmetric positive semidefinite \(n\) by \(n\) matrix \(G\). If \(n\ge1\) we may put a chosen label \(o\) at the origin, fixing row \(o\) to zero. Set \(q(v)=v^{\mathsf T}Gv\). Require \(q(e_i-e_j)>0\) for distinct labels. A recorded answer \(+\) imposes \(q(X-P)<q(Y-P)\), a tie imposes equality and \(-\) reverses the inequality. The entries of \(P,X,Y\) are fixed by the descriptions. Thus \(q(X-P)\) and \(q(Y-P)\) are linear in the unknown entries of \(G\), even though \(q\) is quadratic in its argument.

For example, take the two ties on the left of Figure F1 with \(A\) at the origin. The tie at \(A\) between \(B\) and \(J(A,C)\) gives \(G_{BB}=G_{CC}/4\). The tie at \(B\) between \(A\) and \(C\) gives \(2G_{BC}=G_{CC}\). Each answer fixes a relation between entries without requiring a choice of coordinates for \(B\) or \(C\).

If a completion exists, §26 gives such a Gram matrix. Conversely \(q\) induces an inner product on the quotient by its kernel. Indeed nonnegativity of \(q(u+tv)\) for all real \(t\) forces \(u^{\mathsf T}Gv=0\) whenever \(q(v)=0\). Send \(i\) to the class of \(e_i\). These images are distinct and §27 completes all the decisions. The empty record on the empty set is immediate. This is the Gram criterion of distance geometry (\workcite{ref-schoenberg}{Schoenberg 1935}) applied to finite shares. Equivalently one can use \(n\) real coordinates per label and write just a finite system of polynomial equalities and strict inequalities after clearing powers of two. The test uses only existing labels. It gives no uniform depth at which one can stop forming Collections and declare a record consistent.

For a permissible question, test each possible answer in turn. A consistent record admits at least one. By §5 it forces an answer exactly when only one of the three tests succeeds.

\subsubsection*{29.1 Checking a rational witness}\label{formalized:checking-a-rational-witness}
\addcontentsline{toc}{subsubsection}{29.1 Checking a rational witness}

Given a record and rational coordinates for each label, we can check the drawing without taking square roots.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Reject the drawing if any two labels have identical coordinates.
\item
  For each question, compute the shares of each participant by averaging up its description. Reject repeated participants, even if their descriptions differ. Check for three distinct representatives with positive shares in their respective roles.
\item
  Average the coordinates up the same descriptions. Sum the squared coordinate differences from the subject to each alternative. Check that the order of the two sums, including equality, matches the recorded answer.
\end{enumerate}

The shares in step 2 give the identity and support tests of §8. By induction on the descriptions, step 3 computes the marks in T1 and compares their squared Euclidean distances. All arithmetic is rational. By §27 an accepted drawing supplies a complete system satisfying the record. Rejection rules out only that drawing.

\subsection*{Dimension from the ordering of individual differences (paper §§10--11)}\label{formalized:dimension-from-the-ordering-of-individual-differences-paper-1011}
\addcontentsline{toc}{subsection}{Dimension from the ordering of individual differences (paper §§10--11)}

\textbf{T4. Point orderings and dimension.} For \(n\ge1\) every weak order on the unordered pairs of distinct labels has a realization of dimension \(n-1\). Equidistance forces that dimension. In contrast, the same ordering of the six differences among four labels can hold in both a planar and a nonplanar drawing. A Collection comparison can distinguish the two.

\subsection*{30. Proof of the dimension claim about point orderings (T4)}\label{formalized:proof-of-the-dimension-claim-about-point-orderings-t4}
\addcontentsline{toc}{subsection}{30. Proof of the dimension claim about point orderings (T4)}

\textbf{T4. Realizing the ordering.} A singleton is immediate. For \(n\ge2\) number the tie classes from shortest to longest, starting at one. Write \(r_{ij}\) for the number assigned to the pair \(i,j\). We seek squared distances \(S_{ij}=1+\varepsilon r_{ij}\) for \(i\ne j\), a small perturbation of equal distances. Set \(S_{ii}=0\). On coefficient lists of sum zero set \(q(c)=-\tfrac12\sum_{i,j}c_i c_j S_{ij}\). At zero perturbation this is \(\tfrac12\sum_i c_i^2\). If the largest rank is \(R\), the perturbation is at most \(\varepsilon R n\sum_i c_i^2/2\) in absolute value. Choose \(0<\varepsilon<1/(Rn)\) for \(n\ge2\). This is a positive definite form on an \((n-1)\)-dimensional space. Choose a label \(o\) and map \(i\) to \(e_i-e_o\). Squared separations are \(S_{ij}\) and the images affinely span the space. This proves the point-order result including ties, as in \workcite{ref-almendra-martinez}{Almendra-Hernández and Martínez-Sandoval, Prop. 8}.

For equal distances \(\ell\) the same calculation gives the positive definite form \(\ell^2\sum_i c_i^2/2\), forcing dimension \(n-1\) by the Gram identity. In particular an equilateral triple is never collinear.

\subsection*{31. Proof for the diamond and the fold (T4)}\label{formalized:proof-for-the-diamond-and-the-fold-t4}
\addcontentsline{toc}{subsection}{31. Proof for the diamond and the fold (T4)}

\textbf{T4. The same ordering in a plane and in three dimensions.} Here we write each label for its mark in the drawing. Take \(A=(-1,-1,0)\), \(C=(1,1,0)\) and \(B=(1,-1,2)\). For the flat diamond take \(D=(-1,1,-2)\), and for the fold take \(D=(1,-1,-2)\). In both drawings the five squared distances other than \(BD^2\) are eight. The values of \(BD^2\) are respectively 24 and 16, so the orderings agree.

The origin lies halfway between \(A\) and \(C\). In the flat drawing \(D=-B\), so the two independent vectors \(B,C\) span the drawing. In the fold, \(B+D=(2,-2,0)\) and \(B-D=(0,0,4)\) are independent of each other and perpendicular to \(C\). Thus the second drawing spans three dimensions.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./formal_fold.pdf}
\captionof*{figure}{Figure F6: The midpoint \(O\) of \(AC\) coincides with the midpoint
\(M\) of \(BD\) in the flat diamond (left). In the fold (right,
projected), the midpoints separate.}
\end{minipage}\end{center}

Ask \(A\) about \((A,C)\) and \((B,D)\), choosing representatives \(A,C,B\). The mark of \((A,C)\) is the origin in both drawings. In the flat drawing the mark of \((B,D)\) is also the origin. In the fold it is \((1,-1,0)\), at squared distance four from \(A\) instead of two. The same permissible question therefore gives a tie in the first drawing and a preference for \((A,C)\) in the second. This distinguishes the two arrangements in Figure 9 of the paper.

\section*{Part IV. Betweenness, midpoints and magnitudes}\label{formalized:part-iv.-betweenness-midpoints-and-magnitudes}
\addcontentsline{toc}{section}{Part IV. Betweenness, midpoints and magnitudes}

\subsection*{Definitions for a straight line (paper §§12 and 44)}\label{formalized:definitions-for-a-straight-line-paper-12-and-44}
\addcontentsline{toc}{subsection}{Definitions for a straight line (paper §§12 and 44)}

For distinct individual labels \(A,B,C\), \textbf{Between}\((A,B,C)\) holds if, for every pair of Collections \(U,V\) built from those labels for which all three questions are permissible,

\[
 U\succ_A V\ \land\ U\succ_C V\quad\Longrightarrow\quad U\succ_B V.
\]

Here \(U,V\) can equivalently range over participants supported on \(A,B,C\). An individual among them would prevent one of the three questions, since that individual would have to serve as both subject and alternative.

A triple is \textbf{straight} if one point is between the other two. A set of points lies on a \textbf{line} if every triple of distinct points in it is straight. A \textbf{midpoint} is between its endpoints and ties them.

Define the \textbf{two decisions} \(M(X,T,Y)\) for participants by

\[
 X\sim_T Y,\qquad T\sim_X J(X,Y).
\]

They can be requested only when the expressions and both questions are permissible. This syntax covers decisions about a point and decisions about a Collection. It says nothing in advance about the positions of their marks.

\subsection*{Betweenness and the two midpoint decisions}\label{formalized:betweenness-and-the-two-midpoint-decisions}
\addcontentsline{toc}{subsection}{Betweenness and the two midpoint decisions}

\textbf{T5a. Betweenness.} For three distinct labels, \(\operatorname{Between}(A,B,C)\) holds exactly when the mark of \(B\) is in the open segment from \(A\) to \(C\). Equivalently, \(AB+BC=AC\).

\textbf{T5b. Midpoints.} For any participants for which both questions are permissible, \(M(X,T,Y)\) holds exactly when \(p_T=(p_X+p_Y)/2\). For individual points this is equivalent to betweenness and equal distance to the endpoints. At most one individual can occupy the midpoint.

\subsection*{32. Proof of betweenness (T5)}\label{formalized:proof-of-betweenness-t5}
\addcontentsline{toc}{subsection}{32. Proof of betweenness (T5)}

\textbf{T5a. Betweenness.} For a mark on the segment, the affine formula in §27 preserves every strict agreement of the ends. Conversely write \(a,b,c\) for the three marks and suppose \(b\) lies outside \([a,c]\). Choose in the proof the nearest \(q\) on that closed segment. Moving toward either endpoint \(x\) cannot decrease squared distance to first order. Hence \(\langle b-q,x-q\rangle\le0\). For \(0<t\le1\),

\[
 \|x-(q+t(b-q))\|^2\ge\|x-q\|^2+t^2\|b-q\|^2>\|x-q\|^2.
\]

For each of \(t=1\) and \(t=1/2\), the strict comparison of the outer terms persists at both endpoints when we replace \(q\) by a sufficiently close mark \(u=(1-s)a+sc\) with \(0<s<1\) dyadic. Such choices approximate any point of \([a,c]\), including its endpoints. By §13 this is the mark of a Collection \(U\) of \(A,C\). No point at \(q\) is requested.

The case \(t=1\) lets both endpoints favor \(U\) over \(B\). This alone would suffice for a test asking only the endpoints. On the segment the triangle inequality rules out any such joint improvement. But \(B\) cannot answer that question, since it would be one of its own alternatives.

For the test in the definition of Between put \(V=J(U,B)\). The case \(t=1/2\) says that \(A,C\) both favor \(U\) over \(V\). Since \(u\ne b\), \(B\) strictly favors \(V\). For each question choose the subject itself, a different label from \(U\), then the remaining label from \(V\), which contains all three labels. The lists are distinct, so every question is permissible. Distinct labels exclude the endpoints. This gives ordinary metric betweenness (\workcite{ref-menger}{Menger 1928}, \workcite{ref-chvatal}{Chvátal 2002, §6}). For the contrast with a test requiring a fourth point see \workcite{ref-van-benthem-bezhanishvili}{van Benthem and Bezhanishvili}.

\textbf{Equality in the triangle inequality.} On the segment, writing \(b=(1-s)a+sc\) with \(0<s<1\) gives \(AB=s\,AC\) and \(BC=(1-s)AC\), so \(AB+BC=AC\). Conversely, put \(u=b-a\) and \(v=c-b\). Equality in \(\|u+v\|\le\|u\|+\|v\|\) gives \(\langle u,v\rangle=\|u\|\|v\|\) by squaring. Thus \(\|u\|v-\|v\|u\) has squared norm zero. The two nonzero vectors point in the same direction, placing \(b\) strictly between \(a\) and \(c\).

\subsection*{33. Proof of the midpoint test and the first line (T5)}\label{formalized:proof-of-the-midpoint-test-and-the-first-line-t5}
\addcontentsline{toc}{subsection}{33. Proof of the midpoint test and the first line (T5)}

\textbf{T5b. The two ties.} Write \(x,t,y\) for marks and \(m=(x+y)/2\). The two decisions require \(\|t-x\|=\|t-y\|=\|x-y\|/2\). Expanding squares gives

\[
 2\|t-m\|^2=\|t-x\|^2+\|t-y\|^2-\tfrac12\|x-y\|^2=0.
\]

Conversely \(t=m\) gives both ties. This calculation includes coincident marks when the questions themselves are permissible. For three distinct individuals both questions are permissible, selecting \(X,T,Y\) in subject-first order in the second.

For these three individuals the ties give \(XT+TY=XY\) and \(XT=TY\). By §32 this says exactly that \(T\) is between the endpoints and ties them.

\textbf{Why both ties matter.} Take \(x=(0,0)\) and \(y=(2,0)\). The first tie alone allows \(t=(1,1)\), as on the right of Figure F1. The second alone allows \(t=(0,1)\). Together they force \(t=(1,0)\), as on the left. The calculation above rules out a displacement in any extra dimension as well.

\textbf{Uniqueness.} In a line through two distinct marks every point has one scalar parameter. Two such lines sharing the two marks have the same span and order up to reversal. There is at most one individual at the mean.

\subsubsection*{33.1 Magnitudes and the Common Notions (paper §48)}\label{formalized:magnitudes-and-the-common-notions-paper-48}
\addcontentsline{toc}{subsubsection}{33.1 Magnitudes and the Common Notions (paper §48)}

Fix distinct labels \(a,b\) and use \(ab\) as the unit. In the span of the normalized marks \(v_i=(p_i-p_a)/\|p_b-p_a\|\), a set \(I\) of existing labels specifies the \textbf{convex hull} of the \(v_i\) for \(i\in I\), the smallest convex set containing those marks. This describes, for example, the square bounded by four given corners. The hull belongs to the mathematical drawing. Its interior supplies no new Entities.

Write \(m_d\) for Euclidean \(d\)-dimensional measure, normalized to agree with ordinary volume in dimension \(d\) (\workcite{ref-mathlib-volume}{Wang}). Thus \(m_1\) measures length, \(m_2\) area and \(m_3\) volume, even in a drawing of higher dimension. The \textbf{magnitude} of a measurable figure in dimension \(d\) is its measure \(m_d\). We compare finite magnitudes of the same dimension. To join two measurable figures, take their union when their intersection has measure zero in that dimension. To remove a measurable part, take the set difference.

\textbf{Corollary to T1 and T3 (paper §48).} Fix a complete system, a unit \(ab\), a set of existing labels and a dimension \(d\). There is a unique value \(M\) such that in every drawing representing the system in that unit, the convex hull of the selected marks has \(d\)-dimensional measure \(M\). In particular the volume of a simplex is fixed in every dimension.

The five Common Notions of \workcite{ref-euclid}{Euclid} hold for these magnitudes. Fix \(m=m_d\) and let \(E,F,G,H\) be measurable figures of finite measure.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(m(E)=m(G)\) and \(m(F)=m(G)\), then \(m(E)=m(F)\).
\item
  If \(m(E)=m(G)\) and \(m(F)=m(H)\), then joining \(E,F\) and joining \(G,H\) give equal magnitudes.
\item
  Under the same equalities, if \(F\subseteq E\) and \(H\subseteq G\), then \(m(E\setminus F)=m(G\setminus H)\).
\item
  If an isometry carries \(E\) onto \(F\), then \(m(E)=m(F)\).
\item
  If \(F\subseteq E\) and \(m(E\setminus F)>0\), then \(m(F)<m(E)\). In a \(d\)-dimensional space this holds for every compact proper subset of a convex figure with nonempty interior.
\end{enumerate}

\textbf{Segment form (T3 and T5).} In statements 2, 3 and 5 assume \(A,B,C\) are distinct points with \(B\) between \(A\) and \(C\). In 2 and 3 also assume \(D,E,F\) are distinct points with \(E\) between \(D\) and \(F\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(AB = EF\) and \(CD = EF\), then \(AB = CD\).
\item
  If \(AB = DE\) and \(BC = EF\), then \(AC = DF\).
\item
  If \(AC = DF\) and \(AB = DE\), then \(BC = EF\).
\item
  Segments whose corresponding endpoint marks coincide, directly or after an isometry, have equal lengths. The marks may include those of Collections.
\item
  \(AB < AC\) and \(BC < AC\).
\end{enumerate}

\subsubsection*{33.2 Proof of the segment form of the Common Notions (T3 and T5)}\label{formalized:proof-of-the-segment-form-of-the-common-notions-t3-and-t5}
\addcontentsline{toc}{subsubsection}{33.2 Proof of the segment form of the Common Notions (T3 and T5)}

By §28, even comparisons of disjoint pairs agree with the ordering of distances in one representation. Transitivity of equality in that ordering gives 1. On the ruler in paper §48.1, the common length is \(BC\). Both \(AB\) and \(CD\) equal \(BC\), so \(AB=CD\).

By §32, \(AC = AB + BC\) and \(DF = DE + EF\). Given \(AB = DE\), substitution gives \(AC = DF\) from \(BC = EF\) (2), and cancellation of the common first length gives \(BC = EF\) from \(AC = DF\) (3). The sums occur only in the proof. The hypotheses and conclusions concern betweenness and equalities of existing lengths.

For 4, if an isometry \(g\) takes the endpoint marks \(x,y\) to \(u,v\), then \(d(x,y) = d(g(x),g(y)) = d(u,v)\). In paper §48.4 the mark of \(B\) coincides with the mark of the Collection \((A,C)\) by the midpoint test in §33. The identity isometry suffices.

For 5, betweenness gives \(AC=AB+BC\) by §32. Injectivity on individual Entities (§26) makes both \(AB\) and \(BC\) positive. Each is therefore strictly less than \(AC\).

\subsubsection*{33.3 Proof that the vertices determine the magnitude (T1 and T3)}\label{formalized:proof-that-the-vertices-determine-the-magnitude-t1-and-t3}
\addcontentsline{toc}{subsubsection}{33.3 Proof that the vertices determine the magnitude (T1 and T3)}

Take a drawing from §26, normalize it using \(ab\) and measure the selected hull. By §28 a linear isometry carries its marks to the corresponding marks in any other drawing in the same unit. Linearity preserves convex combinations, so the map carries one hull onto the other. Isometries preserve \(m_d\), even when we include a subspace in a larger space (\workcite{ref-mathlib-volume}{Wang}). Thus every drawing gives the same value, namely the measure of the first hull.

For \(d+1\) affinely independent marks, the hull is a closed \(d\)-simplex. \workcite{ref-mathlib-volume}{Wang's simplex theorem} identifies its \(m_d\) with the volume computed recursively from base and height. In dimension one this is the distance between the endpoints. The Observer supplies the labels and decisions fixing the figure. The proof measures it.

\subsubsection*{33.4 Proof of the Common Notions for magnitudes (T3)}\label{formalized:proof-of-the-common-notions-for-magnitudes-t3}
\addcontentsline{toc}{subsubsection}{33.4 Proof of the Common Notions for magnitudes (T3)}

Return to the first list in §33.1, with \(m=m_d\). Equality of real numbers gives 1. For 2, the overlap condition in §33.1 gives \(m(E\cup F)=m(E)+m(F)\), and likewise for \(G,H\). Substituting the two equalities gives equal totals. For 3, the disjoint union of \(F\) and \(E\setminus F\) is \(E\). Thus \(m(E\setminus F)=m(E)-m(F)\), and the same subtraction gives \(m(G\setminus H)\). Finiteness permits cancellation. The isometry invariance used in §33.3 gives 4, including the identity isometry. For 5, the same disjoint union gives a strict inequality when the remainder has positive measure.

A set of finite \(k\)-dimensional measure has measure zero in every higher dimension (\workcite{ref-mathlib-volume}{Wang}). A point has finite measure in dimension zero and a segment in dimension one. In paper §48.2 the segments \(AB\) and \(BC\) share only \(B\), which contributes no length. Removing \(AB\) from \(AC\) in paper §48.3 removes \(B\) too, but the remainder still has length \(BC\). Likewise a shared side contributes no area, and removing a single corner from a cube leaves its volume unchanged.

For the geometric assertion in 5, work in dimension \(d\). Every point of a convex figure \(E\) with nonempty interior lies in the closure of its interior. Indeed, join it to an interior point. A ball about the latter scales to a ball inside \(E\) at each intermediate point. If a compact proper subset \(F\) contained the entire interior, closedness would therefore give \(E\subseteq F\). So the interior of \(E\) outside \(F\) is a nonempty open set. It has positive \(d\)-dimensional measure, proving the strict inequality.

\section*{Part V. Finite construction on a line}\label{formalized:part-v.-finite-construction-on-a-line}
\addcontentsline{toc}{section}{Part V. Finite construction on a line}

The midpoint test tells us where a label must be if it passes. Can we obtain a label there while preserving every earlier answer?

\subsection*{Continuation and recovery (paper §§7.2, 8 and 36)}\label{formalized:continuation-and-recovery-paper-7.2-8-and-36}
\addcontentsline{toc}{subsection}{Continuation and recovery (paper §§7.2, 8 and 36)}

An \textbf{extension} adds labels and supplies all answers on the enlarged set while preserving every old answer. A \textbf{request} specifies answers we want on creation of the next label. We can fulfill it if some extension by that label gives those answers.

\textbf{T8. Continuation.} Every complete system admits an extension by one fresh label preserving all old answers, and hence an extension by any prescribed finite number of labels. A particular request can be incompatible with a stage. With finitely many additional creations, the answer to any given permissible question can be recovered using individual comparisons and questions of the form \(\sigma(A;B,J(A,C))\) on three distinct labels.

\subsection*{34. Proof of extension while preserving earlier answers (T8)}\label{formalized:proof-of-extension-while-preserving-earlier-answers-t8}
\addcontentsline{toc}{subsection}{34. Proof of extension while preserving earlier answers (T8)}

\textbf{T8. Continuation.} Take a drawing of the old stage (§26). If necessary, embed it in one more dimension by appending a zero coordinate. Give the new label any unoccupied mark and apply §27. The new label contributes nothing to any old description, so all old marks and answers stand. For a consistent record, apply this argument to each completion separately.

\textbf{Finding a possible next step.} With at least two labels, test pairs in any order. For each pair check the other existing labels for the two ties of §33. Stop at the first pair with no label at its midpoint. Create the new label with both ties for that pair.

Why must the search succeed? In a drawing, take a closest pair of individual marks. Its midpoint must be unoccupied, since either half would be shorter. The search must therefore succeed even though the Observer never has to identify a closest pair.

With zero or one label simply adjoin a fresh one. Induction gives any finite number of creations. If the desired midpoint is already occupied, reuse that label. A second label there would contradict Separation.

\textbf{Using only the Collection question of paper §7.2.} Fix a permissible question in a complete system. We can recover its answer using additional creations.

Work from the leaves of each of the three finite expressions. For each member of a pair, suppose we already have an individual at its mark. If these are the same individual, reuse it. Otherwise test the other existing individuals for the two ties of §33. Reuse the midpoint if found, or create it as above. The only Collection question in the test has the required form. Induction gives an individual at each of the three marks while preserving every old answer. If the individuals are distinct, compare them. If the two alternatives have the same mark, the answer is a tie. If just one alternative shares the subject's mark, the subject favors that alternative. Neither case requires a self-comparison.

This argument leaves open whether the simpler comparisons on the original labels alone force the answer. For a partial record, the procedure applies to each completion separately.

\subsection*{The first line and its subdivisions (paper §§12--13 and Appendix A)}\label{formalized:the-first-line-and-its-subdivisions-paper-1213-and-appendix-a}
\addcontentsline{toc}{subsection}{The first line and its subdivisions (paper §§12--13 and Appendix A)}

We use two operations on existing labels \(X,Y\). Each specifies a result \(Z\) by the two ties of §33.

\begin{itemize}
\tightlist
\item
  \textbf{Bisection} puts \(Z\) halfway between \(X\) and \(Y\) by requiring \(M(X,Z,Y)\).
\item
  \textbf{Reflection} of \(X\) in \(Y\) puts \(Y\) halfway between \(X\) and \(Z\) by requiring \(M(X,Y,Z)\).
\end{itemize}

For either operation, if the inputs coincide, simply return that label without asking a question. A \textbf{recipe} starts with existing labels and applies a finite sequence of these operations, using earlier results as needed.

\textbf{T5c. The first line and the ruler.} Starting with exactly three labels, one can obtain a straight triple using at most one new label. On a line the order is fixed up to reversal. From two distinct endpoints designated zero and one, bisection and reflection in an existing point reach exactly the signed dyadic rationals. Each requested position takes finitely many operations and preserves every old answer.

\textbf{T5d. Thirds and other rational positions.} The two ties in \(M(A,T,J(T,B))\) place \(T\) one third of the way from \(A\) to \(B\). With nested Collections a single tie on three labels suffices to specify any prescribed rational position other than the endpoints. In either construction, one can identify the unique existing label there or create one if the position is unoccupied.

\subsection*{35. Proof for arbitrary triples and the ruler (T5)}\label{formalized:proof-for-arbitrary-triples-and-the-ruler-t5}
\addcontentsline{toc}{subsection}{35. Proof for arbitrary triples and the ruler (T5)}

\textbf{T5c. The first line.} For each proposed midpoint of the three initial points, ask the two questions of §33. If both answers are ties, reuse that point. If no candidate passes both tests, the mean of any chosen pair is unoccupied. Create the fourth label with the two ties for that pair (§§33--34).

For a partial record, each branch preserves every completion compatible with the answers obtained in that branch. For example, \(A\sim_B C\) alone allows both an equilateral triangle and \(B\) halfway between \(A,C\). The second question distinguishes them. Of these two completions, only the triangle allows a fresh label at the mean of \(A,C\).

\textbf{The ruler.} Give \(A\) coordinate zero and \(B\) coordinate one. Reflecting \(A\) in \(B\) gives two. In general, \(M(B,C,P)\) forces \(p_P=2p_C-p_B\), so reflecting the point at one in the point at two gives three. Repeating the step reaches every positive integer. Reflecting through the origin gives the negative integers. Repeated bisection of unit intervals reaches every dyadic position between their endpoints.

Conversely, if two inputs have a common denominator \(2^j\), reflection preserves that denominator and bisection needs at most \(2^{j+1}\). Induction covers every finite recipe starting at zero and one. Thus these operations reach exactly the signed dyadic rational positions.

To reach just one integer position, read its magnitude in binary. Start at the unit for the leading one. Given position \(q\), reflect zero in \(q\) for \(2q\), or reflect \(-1\) in \(q\) for \(2q+1\). The negative unit itself takes one reflection. Each additional digit costs at most two operations. For \(m\ne0\), \(m/2^j\) takes at most \(2\lfloor\log_2|m|\rfloor+1+j\) operations, including a possible final change of sign. Zero is already available.

\textbf{Implementing a step.} If both inputs are the same label, reuse it. Otherwise, for inputs \(X,Y\), test the existing labels \(Z\) distinct from both. For bisection test \(M(X,Z,Y)\). For reflection of \(X\) in \(Y\) test \(M(X,Y,Z)\). Reuse a label that passes both questions of the relevant test. If none passes, create a fresh label with the two decisions for it. In either case the three labels are distinct, so both questions are permissible. By §§33--34 the step preserves every completion compatible with the answers so far. Induction realizes the recipe. The Observer needs no vector arithmetic.

\textbf{Independence of the scan order.} Section 33 fixes the result's mark. At most one label can occupy it. Every scan therefore returns the same label or calls for creation, regardless of the order of the tests.

\textbf{Question bound.} For a recipe of \(n\) operations on \(k\) initial labels, enumerate the current labels once per scan. After \(j\) operations there are at most \(k+j\) labels. A scan skips both endpoints. If they coincide, the result is already known. Thus there are at most \(\max(k-2,0)+j\) candidates. Each costs at most two questions, and creation requires two more decisions. Summing over \(0\le j<n\) gives a bound of \(2n\max(k-2,0)+n(n+1)\) on every branch. A recipe consisting of a single existing label costs zero.

\subsection*{36. Proof of exact thirds (paper Appendix A, T5)}\label{formalized:proof-of-exact-thirds-paper-appendix-a-t5}
\addcontentsline{toc}{subsection}{36. Proof of exact thirds (paper Appendix A, T5)}

\textbf{T5d. Thirds.} Reflecting and bisecting from zero and one always leaves a power of two in the denominator (§35). How can the same midpoint test give a third? Let the candidate \(T\) occur in one of the endpoints of the test.

\textbf{The test.} Put \(X=J(T,B)\) and require \(M(A,T,X)\). In subject-first order the first question admits representatives \(T,A,B\) and the second \(A,T,B\). The three lists in each question are distinct.

\textbf{Why it works.} Write \(a,b,t,x\) for the marks. The test puts \(T\) halfway from \(A\) to \(X\), and the Collection puts \(X\) halfway from \(T\) to \(B\). Thus the three steps from \(A\) through \(T\) and \(X\) to \(B\) are identical.

\[
 t-a=x-t=b-x.
\]

Their sum is \(b-a\), so \(3(t-a)=b-a\), or \(3t=2a+b\). Conversely this equation and \(2x=t+b\) give the three equal steps and hence both ties.

\textbf{Construction.} Test each existing label other than \(A,B\) for the two ties. At most one can pass, since distinct labels have distinct marks. Reuse it if found. Otherwise §34 permits us to create \(T\) with both ties while preserving all earlier answers. The other endpoint \(X\) is already specified by \(T\) and \(B\). With \(k\) labels, a full scan takes at most \(2(k-2)\) questions. Including creation gives at most \(2(k-1)\) decisions.

\textbf{A test with less nesting.} Require \(A\sim_T J(T,B)\) and \(J(T,A)\sim_T J(A,B)\). Each question admits representatives \(T,A,B\) in subject-first order. Write \(U=J(T,A)\) and \(L=J(A,B)\). The ties give \(TU=TL=TA/2\) and \(UL=TB/2=TA\), so \(T\) is halfway between \(U\) and \(L\). Substitution gives \(3t=2a+b\) again, and the converse follows by substitution. If \(H\) already occupies the midpoint of \(A,B\) before \(T\) is introduced (paper Figure 13), the second tie can instead be written \(H\sim_T J(T,A)\). Both questions then have the single form used in paper §7.2.

\subsection*{36.1 Proof of exact rational positions with one tie (T5)}\label{formalized:proof-of-exact-rational-positions-with-one-tie-t5}
\addcontentsline{toc}{subsection}{36.1 Proof of exact rational positions with one tie (T5)}

\textbf{T5d. One tie.} Let \(A,B\) be the origin and unit labels. For any other candidate \(T\), form \(X=J(A,J(T,B))\) and ask for the tie

\[
X \sim_T J(T,X).
\]

The mark of \(J(T,X)\) lies halfway from \(T\) to \(X\). Equal distances from \(T\) therefore force both distances to vanish. Writing lower-case letters for marks gives \(t=x=(2a+t+b)/4\), or \(3(t-a)=b-a\). Conversely this position gives the tie. One question suffices for a third. The two-question tests in §36 need less nesting.

\textbf{Every interior fraction.} Let \(0<m<d\) be integers. Take the least power of two \(N\) at least \(d\). Fill the leaves of a balanced description with \(d-m\) references to \(A\), \(m\) to \(B\) and \(N-d\) to \(T\). Call the result \(X\). When two children are identical, keep one as in §8. For example, two fifths uses eight leaves, three each for \(A\) and \(T\) and two for \(B\).

The same question is permissible. The participants \(T,X,J(T,X)\) admit the respective representatives \(T,A,B\). Their shares of \(B\) are \(0,m/N,m/(2N)\), so they are distinct even when their marks coincide. Again the tie holds exactly when \(t=x\). Since

\[
Nx=(d-m)a+mb+(N-d)t,
\]

this is equivalent to \(d(t-a)=m(b-a)\). It forces the desired mark in every drawing, in any dimension.

\textbf{Beyond the endpoints.} For \(m>d>0\), test whether \(B\) is at the fraction \(d/m\) from \(A\) to \(T\), with \(B\) as subject. For \(m=-k<0\) and \(d>0\), test whether \(A\) is at the fraction \(k/(d+k)\) from \(T\) to \(B\), with \(A\) as subject. Substitution in each case yields the same equation \(d(t-a)=m(b-a)\). The positions zero and one need no question.

\textbf{Finding the label.} Test each existing label other than \(A,B\) once, stopping at the first tie. At most one can pass because different labels have different marks. If none passes, the required position is unoccupied. Section 34 permits the creation of a single new label with the tie while preserving every old answer. With \(n\) current labels this costs at most \(n-2\) questions for the search and one decision on creation. The size of the description depends on the fraction.

\section*{Part VI. Perpendiculars, grids and dimension}\label{formalized:part-vi.-perpendiculars-grids-and-dimension}
\addcontentsline{toc}{section}{Part VI. Perpendiculars, grids and dimension}

\subsection*{From a straight triple to a square (paper §§14--16 and 42--45)}\label{formalized:from-a-straight-triple-to-a-square-paper-1416-and-4245}
\addcontentsline{toc}{subsection}{From a straight triple to a square (paper §§14--16 and 42--45)}

\textbf{T6a. Perpendicularity and Pythagoras.} For four distinct labels with \(M(A,B,C)\), we have

\[
AD^2+CD^2=2AB^2+2BD^2.
\]

If \(A\sim_D C\), the four marks span a plane, \(BD\) is perpendicular to \(AC\), and \(AD^2=AB^2+BD^2\). The arms need not have equal lengths.

\textbf{T6b. The square.} For five distinct labels assume \(M(A,B,C)\), \(A\sim_D C\), \(BD=AB\) and \(M(D,B,E)\). Taking \(AB\) as the unit, the two lines carry equal perpendicular unit arms. For a further label \(R\) distinct from the five, the requirements \(CR=DR=BC\) and \(BR=CD\) together are equivalent to \(M(C,J(B,R),D)\), in any ambient dimension.

\textbf{T6c. Flatness and Roundness.} Pairing two participants with a common third halves their displacement in the drawing. The \textbf{bisector} of two distinct marks, the set of positions equally far from both, is an affine hyperplane. In particular the mean of two marks on it also lies on it.

\subsection*{37. Proof of the perpendicular point and shared center (T6)}\label{formalized:proof-of-the-perpendicular-point-and-shared-center-t6}
\addcontentsline{toc}{subsection}{37. Proof of the perpendicular point and shared center (T6)}

\textbf{T6a. Pythagoras (paper §45).} Put \(B=0\) in the drawing. By §33 the midpoint decisions give \(C=u\) and \(A=-u\). Write \(D=v\). The parallelogram identity of §25 gives

\[
 AD^2+CD^2=\|v+u\|^2+\|v-u\|^2=2\|u\|^2+2\|v\|^2=2AB^2+2BD^2.
\]

The tie \(A\sim_D C\) makes the two terms on the left equal. Dividing by two gives \(AD^2=AB^2+BD^2\). Section 25 also proves this perpendicular case directly.

\textbf{The frame.} Now choose \(AB=1\). For any \(x\),

\[
 \|x+u\|^2-\|x-u\|^2=4\langle x,u\rangle.
\]

Thus \(AD=CD\) forces \(v\) perpendicular to \(u\). On the original line only \(B\) could tie the ends. The distinct label \(D\) cannot occupy \(B\), so \(v\ne0\) and the four marks span a plane whatever the length of \(BD\). The further decision \(BD=AB\) gives \(\|v\|=1\). Such a choice exists by §34 in one further coordinate. Then \(AB=BC=BD=1<AD=CD=\sqrt2<AC=2\). Folding about \(BD\) so that \(A,B,C\) cease to be straight contradicts §33. Requiring \(M(D,B,E)\) gives \(E=-v\). The common center is the unique point of this plane with both components zero. Assigning zero the interpretation of no feeling is a choice of example in §§14.1--2 of the paper.

\subsection*{38. Proof of equivalence of the square constructions (T6)}\label{formalized:proof-of-equivalence-of-the-square-constructions-t6}
\addcontentsline{toc}{subsection}{38. Proof of equivalence of the square constructions (T6)}

\textbf{T6b. The square.} Write \(R=r\) in the same drawing. The first prescription gives \(\|r-u\|^2=\|r-v\|^2=1\) and \(\|r\|^2=\|u-v\|^2=2\). Thus \(\langle r,u\rangle=\langle r,v\rangle=1\). It follows that \(\|r-u-v\|^2=0\), even in a larger space. Conversely \(r=u+v\) satisfies all the equalities. Equal sides alone also allow \(r=(u+v)/2+w\) with \(w\) perpendicular to both and \(\|w\|^2=1/2\), giving \(\|r\|^2=1\). Thus the diagonal condition has content.

The alternative prescription \(M(C,(B,R),D)\) asks \((B,R)\) about \(C,D\) and then \(C\) about \((B,R),(C,D)\). In subject-first order the representatives \(B,C,D\) and \(C,B,D\), respectively, make the questions permissible. By §33 it gives exactly \(r/2=(u+v)/2\). Hence the two prescriptions are equivalent. The new distances to \(A,E\) both equal \(\sqrt5>2\). All old and new pair lengths are now fixed. The diagonal comparison \(BR=CD\) is available by §28.

\subsection*{39. Proof of Flatness (paper §42, T6)}\label{formalized:proof-of-flatness-paper-42-t6}
\addcontentsline{toc}{subsection}{39. Proof of Flatness (paper §42, T6)}

\textbf{T6c. Flatness.} For any three marks \(a,c,d\), subtracting the mean of \(a,c\) from that of \(d,c\) gives \((d-a)/2\). This fixes length and direction. Conversely doubling the two arms from a vertex doubles the opposite side. This is the midpoint form of the Euclidean similarity construction (\workcite{ref-euclid}{Euclid}).

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./formal_flatness.pdf}
\captionof*{figure}{Figure F7: The change between the two midpoints is \((d-a)/2\) for every
choice of the common mark \(c\).}
\end{minipage}\end{center}

\textbf{Illustration.} Take right triangles with legs \(a,b>0\) and hypotenuse \(c\), choosing \(a+b<\pi/2\). In the hyperboloid model use \((1,0,0)\) and the two ends \((\cosh a,\sinh a,0)\) and \((\cosh b,0,\sinh b)\). The Lorentz product, with the time coordinate positive, gives the hyperbolic cosine of the separation. On the unit sphere use \((1,0,0)\), \((\cos a,\sin a,0)\) and \((\cos b,0,\sin b)\). The ordinary inner product gives the cosine of the separation. Thus the right-angle cases of the cosine rules (\workcite{ref-calegari}{Calegari}) give \(\cosh c=\cosh a\cosh b\) or \(\cos c=\cos a\cos b\) at unit curvature magnitude. Subtracting the expression for twice the old opposite side from that for the new side gives \(2(\cosh^2 a-1)(\cosh^2 b-1)>0\) in the first case and \(2(1-\cos^2 a)(1-\cos^2 b)>0\) in the second. Cosine decreases on the range of spherical lengths here. Thus doubling the legs more than doubles the hyperbolic hypotenuse and less than doubles the spherical one. These examples illustrate Flatness. Its proof uses neither curvature model.

\subsection*{40. Proof of Roundness (paper §43, T6)}\label{formalized:proof-of-roundness-paper-43-t6}
\addcontentsline{toc}{subsection}{40. Proof of Roundness (paper §43, T6)}

\textbf{T6c. Roundness.} If \(P,Q\) both tie \(A,B\), Agreement gives the same tie at \((P,Q)\) when permissible. The affine identity of §27 gives the conclusion at any point occupying that mark. In particular both \(C,D\) tie \(B,R\) in the square. Their mean is equally far from \(B,R\). More generally the bisector of distinct marks is an affine hyperplane by §27. For context see \workcite{ref-bankston-mccluskey}{Bankston and McCluskey 2023}.

For contrast, measure a displacement \((u,v)\) by \((u^4+v^4)^{1/4}\). In this fourth-power metric take endpoints \(\pm(1,2)\). Subtracting fourth powers gives the bisector equation \(f(x,y)=x^3+x+2y^3+8y=0\). It contains the origin and \((2,-1)\), since \(2^3+2=10\). At their mean \((1,-1/2)\) the value is \(2-1/4-4\ne0\). Thus two ties can fail to persist under ordinary averaging in this metric.

\begin{center}\begin{minipage}{\linewidth}\centering
\includegraphics[width=0.86\textwidth,height=0.38\textheight,keepaspectratio]{./formal_bisector.pdf}
\captionof*{figure}{Figure F8: In the fourth-power metric the solid curve is the bisector of
\(\pm(1,2)\). The endpoints of the dashed chord give ties, but its
midpoint (open circle) does not.}
\end{minipage}\end{center}

\subsection*{Frames in any finite dimension (paper §§17--21)}\label{formalized:frames-in-any-finite-dimension-paper-1721}
\addcontentsline{toc}{subsection}{Frames in any finite dimension (paper §§17--21)}

\textbf{Definition of a frame.} Choose an origin \(B\), a unit label \(U\ne B\) and a finite family of pairs of labels \(D_i^-,D_i^+\). Each pair specifies one ruler, with \(D_i^+\) its positive end. Require the following decisions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For each \(i\), require \(M(D_i^-,B,D_i^+)\).
\item
  For each \(i\), either \(D_i^+=U\) or \(D_i^+\sim_B U\).
\item
  For each pair of rulers, the positive end of one ties the two ends of the other. Either choice of subject suffices.
\end{enumerate}

In a drawing, take \(B\) as the origin. The \textbf{span of the frame} is the span of the displacements \(p_{D_i^+}-p_B\). A \textbf{dyadic grid position} is a sum of these displacements with dyadic coefficients. The coefficients are the frame coordinates once we establish that the displacements are independent.

\textbf{T7a. Grids and orientation.} In every drawing of a frame, the rulers are mutually perpendicular and all arms have length \(BU\). Finite constructions reach every dyadic grid position in its span and approximate any prescribed position there to any positive tolerance. Comparing a point with the two ends of a ruler determines the sign of its coordinate along that ruler whenever the question is permissible.

\textbf{T7b. Dimension.} A fresh point tying every pair of opposite ends lies outside the span of the frame. Frames can be extended through every finite dimension. Three is the least dimension of a frame in which three distinct rulers can supply the three participants in a question. Pairing the origin with one unit endpoint of each ruler preserves the comparison of those endpoints.

\subsection*{41. Proof of the grid construction (T7)}\label{formalized:proof-of-the-grid-construction-t7}
\addcontentsline{toc}{subsection}{41. Proof of the grid construction (T7)}

\textbf{T7a. From the decisions to a frame.} Put \(B\) at the origin and use \(BU\) as the unit. By §33 the first requirement in the frame definition puts each pair of ends at opposite marks \(-e_i,e_i\). The second gives \(\|e_i\|=1\). By §37 a single tie in the third requirement gives \(\langle e_i,e_j\rangle=0\) whichever end was the subject. This yields the orthonormal family used below.

\textbf{Adding components.} Suppose two existing labels have marks \(x,y\). Bisect \(x,y\) and reflect the origin in their midpoint (§35). These two operations give \(x+y\). For the square we bisect \(CD\) and reflect \(B\) in the result. This is the construction used in Lean.

We can also double each component first and then bisect. In paper §17 the midpoint of \((4,0)\) and \((0,2)\) gives \((2,1)\), the same mark as reflecting \((0,1)\) in \((1,1)\). In paper §20 the midpoint of \((2,2,0)\) and \((0,0,2)\) gives \((1,1,1)\). In either construction we can omit zero steps and reuse occupied marks. Section 34 ensures that each step preserves all earlier answers.

Induction adds any finite list of chosen dyadic components along orthonormal axes. Rounding each of \(d\) real coefficients to a multiple of \(2^{-k}\) gives total error at most \(\sqrt d\,2^{-k-1}\) by the sum of squares. For any positive tolerance some finite \(k\) suffices. Choose the integers and denominator before selecting a completion of the frame decisions. The same finite recipe works in every completion, with the question bound of §35. Approximation to arbitrary precision does not imply that a finite record can specify every real coefficient exactly.

\subsection*{42. Proof of the orientation and extension tests (T7)}\label{formalized:proof-of-the-orientation-and-extension-tests-t7}
\addcontentsline{toc}{subsection}{42. Proof of the orientation and extension tests (T7)}

\textbf{T7a. Orientation.} Let \(x\) be the displacement of the point being tested from the origin. For a frame with origin \(B\) and ends \(\pm e_i\) in \(d\) orthogonal unit directions, §37 gives a sign test for \(\langle x,e_i\rangle\). The positive sign favors \(+e_i\), the negative sign favors \(-e_i\). The ends under comparison have their signs by designation. The test depends on the choice of positive end. For background on such sign regions see \workcite{ref-zaslavsky}{Zaslavsky}.

\textbf{T7b. Extending the frame.} In the span of the frame only the origin ties every pair of opposite ends. A fresh label giving all those ties therefore raises the dimension of the frame's span from \(d\) to \(d+1\). Other points may already lie outside the frame.

Request a fresh \(X\) tying each pair of opposite ends and require \(X\sim_B U\). To satisfy these ties, adjoin a coordinate as in §34 and put \(X\) one unit along it. The ties force perpendicularity to the frame even if they leave other relationships open.

Once \(X\) exists, reflect it through \(B\) by the procedure of §35. Reuse the opposite end if already present. In the particular drawing just constructed, both ends are new, so two successive creations are possible. This is the inductive step of the dimensional ladder (compare \workcite{ref-veblen-young}{Veblen and Young 1910}). For \(d=3\) there are six arms of length one, twelve cross-axis pairs of length \(\sqrt2\), and three diameters of length two. In the span, tying the last two ends places the mark in the plane of the first two axes.

Each of the \(3^d\) sign vectors occurs, for example using components \(-2,0,2\). Exactly \(k\) nonzero entries give \(\binom dk2^k\) possibilities. This gives the nine and twenty-seven cases in the paper. Orthogonality also gives \(\|x-y\|^2=\sum_i(x_i-y_i)^2\) in frame coordinates, so all relative sizes and angles there are determined by the grid and the unit.

\subsection*{43. Proof concerning three axes (paper §21, T7)}\label{formalized:proof-concerning-three-axes-paper-21-t7}
\addcontentsline{toc}{subsection}{43. Proof concerning three axes (paper §21, T7)}

Choose three rulers with positive ends \(C,D,F\). If we represent each ruler by the Collection of its two opposite ends, all three Collections have mark \(B\) and the answer is a tie regardless of the directions. Instead take \(X=(B,C)\), \(Y=(B,D)\) and \(Z=(B,F)\). Their lists are distinct and \(C,D,F\) are distinct representatives. By T2b the answer at \(Z\) about \(X,Y\) is exactly the answer at \(F\) about \(C,D\).

With \(B\) at zero and unit endpoints \(c,d,f\), the squared distances from \(F\) to \(C,D\) are \(2-2\langle f,c\rangle\) and \(2-2\langle f,d\rangle\). Both are two in the orthogonal frame. If instead \(\langle f,c\rangle>0\) and \(\langle f,d\rangle=0\), then \(Z\) favors \(X\). The tie alone does not imply orthogonality.

The orthonormal directions span one dimension per ruler. Three distinct rulers therefore require at least three dimensions. Conversely, in any frame of dimension at least three we can ask the question above. Section 42 constructs frames of every finite dimension. The suggestion about human experience in paper §21 is interpretive.

\section*{Part VII. Independence of the comparison laws}\label{formalized:part-vii.-independence-of-the-comparison-laws}
\addcontentsline{toc}{section}{Part VII. Independence of the comparison laws}

To test a law for \textbf{independence}, keep the other laws and ask whether a system can violate just the chosen law.

\textbf{T9. Independence.} With §8 fixed, each of the six laws in §9 is independent of the others. Dropping any one law admits a system of answers with no Euclidean drawing. Three labels are necessary and sufficient for each counterexample.

In the two-bit formulation of §4 we can also vary totality and the convention that both bits are false outside the permitted domain. Each is independent of the remaining requirements. Only the latter omission can leave all permissible answers unchanged while violating exact equality with the relation read from a drawing.

\subsection*{44. Proof of independence of the comparison rules (T9)}\label{formalized:proof-of-independence-of-the-comparison-rules-t9}
\addcontentsline{toc}{subsection}{44. Proof of independence of the comparison rules (T9)}

\textbf{What is being varied?} Fix the participants and permissible questions of §§3 and 8. Vary only the weak preference relation \(r\). Its two bits are \(r(P,X,Y)\) for \(X\succeq_P Y\) and \(r(P,Y,X)\) for the reverse. Totality requires at least one true bit on every permissible question. The domain convention sets both bits to false elsewhere. Together with the six laws of §9, these give eight requirements.

For each requirement we exhibit a relation that violates it and satisfies the other seven. No injective Euclidean drawing gives any of these eight relations, since every such drawing satisfies all eight requirements (§27). This establishes independence for the given rules of Collection formation and Participation.

When we omit totality or one of the six laws, the discrepancy must occur on a permissible question. Both relations vanish elsewhere. These seven examples require at least three labels. With fewer, no question admits three distinct representatives, so the domain convention forces the empty relation, which satisfies every law.

\subsubsection*{44.1 Common conventions for the counterexamples}\label{formalized:common-conventions-for-the-counterexamples}
\addcontentsline{toc}{subsubsection}{44.1 Common conventions for the counterexamples}

Use three labels \(A,B,O\). Write \(X=(X_1,X_2)\) for a participant with shares \(X_1\) of \(A\) and \(X_2\) of \(B\). The remaining share is one minus their sum. Thus the three labels are \((1,0),(0,1),(0,0)\), respectively, and \(J\) averages corresponding shares as in §3. Each rule covers \textbf{all} finite descriptions on these labels. Except in the example about forbidden questions, set both bits false outside the permitted domain.

Three observations will be useful.

\begin{itemize}
\tightlist
\item
  \textbf{Separation.} For two different labels \(I,L\) let \(K\) be the remaining label. Use alternatives \(X=(7I+K)/8\) and \(Y=(7L+K)/8\), obtained by three successive pairings with \(I\) and \(L\), respectively, starting at \(K\). At subject \(I\) take representatives \(I,K,L\) and at \(L\) take \(L,I,K\). To check Separation it suffices to substitute these alternatives and verify that \(r(I,X,Y)\) differs from \(r(L,X,Y)\) for each of the three pairs of labels.
\item
  \textbf{Stability.} For fixed \(P,X\), suppose the test for \(r(P,Y,X)\) before restricting the domain holds on a closed set of \(Y\). The sequence in Stability (§9) has the explicit form \(Y_k=Y+2^{-k}(P-Y)\) and converges to \(Y\). If the test fails at \(Y\), it therefore fails at \(Y_k\) for all sufficiently large \(k\). The original representatives still work because \(Y_k\) contains the support of \(Y\) for \(k>0\). Eventually \(Y_k\) differs from both \(P\) and \(X\). This proves the Stability clause of §9 under totality. To test what happens without totality we use the precise condition in Lean. If the reverse bit is false, it must still be false at some permissible positive step.
\item
  \textbf{Agreement.} If a score is affine in the subject and its sign decides preference, its value at the mean is the mean of its two values. Nonnegativity at both subjects gives nonnegativity there, strictly so if either was positive.
\end{itemize}

\subsubsection*{44.2 Transitivity}\label{formalized:transitivity}
\addcontentsline{toc}{subsubsection}{44.2 Transitivity}

Put \(d_P(X)=(X_1-P_1)^2+(X_2-P_2)^2\) and write \(\det(u,v)=u_1v_2-u_2v_1\). Favor \(X\) weakly over \(Y\) when

\[
d_P(Y)-d_P(X)+4\det(X-P,Y-P)\ \ge 0.
\]

Interchanging \(X,Y\) negates the score, giving totality. The quadratic terms in \(P\) cancel, so Agreement follows from §44.1. The score is continuous. The determinant vanishes when the subject and alternatives lie on one line, so both Balance and Affinity hold.

Take \(P=J(O,J(A,B))=(1/4,1/4)\). The scores for \((A,B),(B,O),(A,O)\) are \(2,1/2,-3/2\). The first two preferences contradict the third. All three questions are permissible because \(P\) has full support.

\subsubsection*{44.3 Agreement}\label{formalized:agreement}
\addcontentsline{toc}{subsubsection}{44.3 Agreement}

Rank alternatives by smaller cost \(|X_1-P_1|+|X_2-P_2|\). Ranking by a real cost gives totality and Transitivity. The cost is continuous and going halfway halves it, so Stability, Balance and Affinity hold.

Compare \(O\) with \(J(A,B)\). The subjects \(A\) and \(J(B,O)\) each give a tie, with respective costs \(1\) and \(1/2\) to either alternative. Their mean \((1/2,1/4)\) has costs \(3/4\) and \(1/4\). It breaks the tie.

\subsubsection*{44.4 Balance and Affinity}\label{formalized:balance-and-affinity}
\addcontentsline{toc}{subsubsection}{44.4 Balance and Affinity}

\textbf{Omit Balance.} Assign each participant \(X\) the number \(z(X)=2X_1+X_2\). Write \(p=z(P)\), \(x=z(X)\) and \(y=z(Y)\). At subject \(P\), rank alternatives by the cost \(3|x-p|+(x-p)\), smaller first. For \(x<y\), the first alternative is weakly favored exactly when \(3p\le x+2y\), with equality at a tie. This gives Agreement in either order. Equal numbers always tie and give identical answers in every role. For unequal numbers, moving halfway toward an alternative halves its positive cost. Affinity therefore holds. The cost is continuous.

The numbers for \(A\) and \(J(B,O)\) are \(2\) and \(1/2\). From their mean \(5/4\) the costs are \(3\) and \(3/2\). The midpoint fails to tie the members.

\textbf{Omit Affinity.} Rank larger values of \(d_P(X)\) first. This reverses ordinary comparisons, retaining totality, Transitivity, Agreement, Balance and Stability. The members \(A,J(B,O)\) are distinguishable. As subjects comparing \(B\) with \(J(A,O)\), the former favors \(B\) and the latter favors \(J(A,O)\). Yet \(A\) favors \(J(B,O)\) over their midpoint, violating Affinity.

\subsubsection*{44.5 Stability}\label{formalized:stability}
\addcontentsline{toc}{subsubsection}{44.5 Stability}

Rank each \(X\) by \(((X_1-P_1)^2,(X_2-P_2)^2)\), smaller first. Compare the first entries and consult the second only at a tie. This is a total transitive comparison. Coordinatewise halving gives Balance and Affinity.

For Agreement, subtract the two alternatives' squared differences in each coordinate. Both resulting differences are affine in the subject. If both subjects weakly favor \(X\), their first differences are nonpositive. A negative one settles the comparison at the mean. If both vanish, apply the same reasoning to the second differences.

At \(P=O\) take \(X=J(A,O)\) and \(Y=J(A,B)\). Both have first share \(1/2\), and the second comparison favors \(X\). But in the sequence of §9, \(Y_k\) has first share \((1-2^{-k})/2<1/2\) at every finite positive step. It always wins on the first comparison.

\subsubsection*{44.6 Totality}\label{formalized:totality}
\addcontentsline{toc}{subsubsection}{44.6 Totality}

Without totality, failure of the reverse bit need not make the forward bit true. We check Stability in the form given in §44.1 and check Affinity by requiring that a distinguishable member cannot weakly favor the other member over their Collection.

Require \textbf{both} squared coordinate differences of \(X\) to be at most the corresponding ones of \(Y\). This retains Transitivity. The two affine differences used in §44.5 give Agreement component by component, including its strict part. Balance and Affinity follow by halving. The reverse test is an intersection of closed conditions, giving Stability by §44.1. At \(O\), neither \(A\) nor \(B\) is weakly favored over the other. Both bits are false on a permissible question.

\textbf{Separation in these examples.} For each rule in §§44.2--44.6, the test in §44.1 gives different weak bits at the two subjects. Lean checks the three cases \((A,B)\), \((A,O)\) and \((B,O)\) for each rule.

\subsubsection*{44.7 Separation and the domain convention}\label{formalized:separation-and-the-domain-convention}
\addcontentsline{toc}{subsubsection}{44.7 Separation and the domain convention}

\textbf{Omit Separation.} Tie every permissible comparison. This satisfies totality, Transitivity, Agreement and Balance. There are no distinguishable pairs and no strict preferences, so Affinity and Stability hold vacuously. No two individuals are distinguishable.

\textbf{Omit the prohibition of bits outside the domain.} Start with any injective drawing of the three labels and additionally set \(r(P,P,P)\) true. This violates the domain condition. All permissible answers are unchanged. An added bit in a premise of Transitivity would repeat the subject in the conclusion. In Agreement it would repeat the alternatives. Both conclusions would be forbidden. The other tests use only permissible questions.

The original drawing still represents every permissible answer. Lean requires equality of the ternary relations everywhere, so it needs the domain convention too.

\section*{Lean proof index}\label{formalized:lean-proof-index}
\addcontentsline{toc}{section}{Lean proof index}

The main results belong to the \texttt{ReasonSpace.Paper} namespace. Lean proves some intermediate results in a different order.

\textbf{The theorem (§10).} In \texttt{euclideanRepresentation}, the inputs are a finite type of labels and an answer relation on finite descriptions. The theorem says that \texttt{Rules} holds for this relation exactly when one Euclidean drawing gives every answer. To read a description in the drawing, start with the marks of its labels and take the midpoint at each branch.

\textbf{Questions and laws (§§3--9).} \texttt{Permitted} checks Participation by looking at the labels that occur in the descriptions. The rule \texttt{regroup} lets us replace any description by another name for the same participant. The two orders of the alternatives give the two truth values of §4. The domain and totality rules specify when there is an answer. The remaining six rules are the laws of §9.

\textbf{Encoding (§§8, 13).} For the proof we translate descriptions into lists of shares. In this language \texttt{Ask} checks Participation and \texttt{Laws} states the rules on answers. Regrouping needs no separate clause here because equivalent descriptions have identical lists. Lean proves that translating in either direction and back preserves every answer.

\textbf{Local comparisons (§§14--19).} \leancite{\href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Representation/Comparison/LocalSign.lean\#L31}{\texttt{Laws.Sign}}} expresses \(F_P(z,u)\ge0\). When both arguments are nonzero it uses two independent reductions by powers of two and one permissible comparison. Either zero argument gives the weak sign directly. Reversing the second argument gives the opposite weak sign. The reductions suffice because the invariance proof in §16 allows any sufficiently small admissible scales. Lean proves invariance for these reductions first and treats integer multiples using addition of signs.

\textbf{Measurement (§§20--22).} Here we first obtain a common order and then measure it. Lean removes the null changes at each full list \(P\) and defines \texttt{Base.size} there using the supremum of ratios \(a/b\) of natural numbers with \(b>0\) and \(L_P(ae)\le L_P(bv)\). For a non-null unit \(e\), this gives the same supremum as in §22. Clearing denominators gives the dyadic tests, and every positive rational passing the test can be approximated from below by dyadics that pass it. With \(e=Q-P\) non-null, \texttt{Base.ratio} proves equality of the two measures by comparing dyadic multiples of \(v\) with \(e\). For non-null \(v\) this measures \(1/b_P(v)\) in the notation of §21. \texttt{Base.common\_sign} gives the common sign.

\textbf{Recovery (§§23--26).} The text recovers answers from \(N\) before forming the inner product space. Lean constructs coordinates first. \texttt{Base.Encodes} says that distances in these coordinates reproduce the ranking of changes. \texttt{Base.Encodes.recover} then proves that the distances give the original answers even for lists with zero entries. In both arguments Separation gives injectivity on the individual labels.

\textbf{Consequences.} For results about lengths and dimensions, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Model.lean\#L37}{the model} chooses a witness to T1 for the given complete system. The proof of \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Model.lean\#L128}{normalization} justifies moving the origin and choosing a unit. T3 compares this witness with every other drawing of the same answers.

\textbf{Finite instructions (§§34--36 and 41).} The search in \texttt{FiniteSearch.choose} takes an operation, its two labels and an enumeration of the current labels. It skips the endpoints. For each remaining candidate, \texttt{Tree.run} receives the two tie answers of the midpoint test. The third and fraction searches use their respective questions from §§36--36.1. All tests concern current labels. A failed scan leads to a request whose decisions hold at the new stage.

The ruler and grid programs use integer parameters to build finite recipes. For example, appending a binary digit specifies which reflection to perform. The proof evaluates a recipe in a drawing to establish where the resulting label lies. The scan has no access to this evaluation. The precision result proves that suitable finite instructions exist for each real target and positive tolerance. It gives the Observer no operation on arbitrary real inputs.

\textbf{Frames.} For T6, \texttt{Cross} records \(M(A,B,C)\) and the two ties \(BD=BA\) and \(DA=DC\). The square theorem compares the two prescriptions for \(R\) directly as decisions. For T7, \texttt{Frame} records the midpoint and equal-radius decisions and one bisector tie for each pair of rulers. Orthogonality follows from these decisions. In both cases the result applies to every completion containing the stated decisions.

\href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/README.md}{Build and verification instructions} include the correspondence between the mathematical proof and the Lean proof.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.7500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Formalization
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Lean declarations
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
§§1--9 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Language/Descriptions.lean\#L10}{Descriptions}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Language/Descriptions.lean\#L33}{Regrouping rules}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Language/Comparisons.lean\#L21}{Participation}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Language/Comparisons.lean\#L38}{distinguishability}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Language/Comparisons.lean\#L42}{rules on descriptions} \\
T1, §10 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Representation/Theorem.lean\#L55}{Euclidean Representation Theorem}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Representation/Theorem.lean\#L16}{drawing}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Representation/Theorem.lean\#L38}{forward theorem}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Representation/Theorem.lean\#L47}{converse theorem} \\
§§3, 8, 13 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Formation.lean\#L21}{Finite formation}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Regrouping.lean\#L39}{identity by contributions}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Regrouping.lean\#L58}{legal descriptions}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Encoding.lean\#L31}{permission on lists}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Questions.lean\#L93}{a full list permits a question} \\
§§8--9 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Questions.lean\#L143}{laws on lists}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Encoding.lean\#L88}{encoding}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Encoding.lean\#L150}{decoding}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Encoding.lean\#L189}{round trip on descriptions}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Encoding.lean\#L175}{round trip on lists} \\
T1, §§13--27 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Representation/Measurement/CommonOrder.lean\#L108}{Common sign at all full bases (§21)}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Representation/InnerProduct/Extension.lean\#L128}{unique extension (Lemma 24)}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Representation/ByShares.lean\#L31}{representation on lists}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Representation/Drawing.lean\#L114}{construction of the converse} \\
T2, §14 and Part III & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Certificates.lean\#L20}{Interchangeable ties}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Certificates.lean\#L28}{most similar}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Comparisons.lean\#L123}{preservation} \\
T3, §28 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Model.lean\#L68}{Lengths and triangle inequality}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Model.lean\#L78}{disjoint pairs}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Model.lean\#L85}{ratios and isometry}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Model.lean\#L178}{intrinsic dimension}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Certificates.lean\#L54}{Figure 4 cycle} \\
T3, §28.1 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Distinguishability.lean\#L28}{Answers as subjects}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Distinguishability.lean\#L51}{substitution as alternatives} \\
T3, §29 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Records.lean\#L33}{Finite records}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Certificates.lean\#L92}{matrix certificate}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Orders.lean\#L116}{forced answers} \\
T3, §29.1 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/RationalWitness.lean\#L57}{Rational checker}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/RationalWitness.lean\#L77}{Participation check}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/RationalWitness.lean\#L97}{exact squared distances}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/RationalWitness.lean\#L135}{witness criterion}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/RationalWitness.lean\#L145}{consistency on acceptance} \\
T4, §30 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Orders.lean\#L22}{Weak orders and rank}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Orders.lean\#L78}{equidistance} \\
T4, §31 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Illustrations.lean\#L36}{Diamond distances}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Diamond.lean\#L97}{same ordering}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Diamond.lean\#L31}{dimensions}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Diamond.lean\#L72}{different answers} \\
T5, §§32--33 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Model.lean\#L104}{Strict betweenness}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Model.lean\#L98}{midpoint questions}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Lines.lean\#L17}{midpoint definition}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Model.lean\#L112}{common line}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Lines.lean\#L42}{collinear labels}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Lines.lean\#L29}{unique midpoint}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Decisions/Model.lean\#L119}{indistinguishable marks}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Illustrations.lean\#L45}{either tie alone} \\
T3, T5, §33.2 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/CommonNotions.lean\#L13}{Equal lengths}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/CommonNotions.lean\#L19}{Joining and removing equal lengths}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/CommonNotions.lean\#L29}{Coincident ends}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/CommonNotions.lean\#L36}{Whole and part} \\
T1, T3, §33.3 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Magnitudes.lean\#L28}{Magnitude from vertices}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Magnitudes.lean\#L44}{Existence and uniqueness of magnitude}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Magnitudes.lean\#L65}{Simplex volume} \\
T3, §33.4 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Magnitudes.lean\#L79}{Common magnitude}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Magnitudes.lean\#L83}{Addition}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Magnitudes.lean\#L90}{Subtraction}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Magnitudes.lean\#L97}{Superposition}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Magnitudes.lean\#L102}{Positive remainder}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Magnitudes.lean\#L133}{Compact parts} \\
T3, §33.4 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Magnitudes.lean\#L110}{Omitting a point}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Magnitudes.lean\#L123}{Area of a segment} \\
T5, §35 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Steps.lean\#L98}{Bisection and extension}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L192}{ruler}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Steps.lean\#L197}{finite recipes}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/FiniteSearch.lean\#L95}{search bound}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/FiniteSearch.lean\#L107}{permissible questions}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/FiniteSearch.lean\#L215}{reuse or creation}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Steps.lean\#L125}{independence of the scan order} \\
T5, §§34--35 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Recipes.lean\#L92}{Question bound}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L15}{reachable targets}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Recipes.lean\#L170}{certified histories}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L131}{Collection program}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L27}{addition cost}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L41}{binary bound}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L61}{signed ruler bound}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L144}{ruler program} \\
T5, §36 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Steps.lean\#L165}{Exact thirds by all three tests}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Steps.lean\#L189}{reuse or creation of a third}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Thirds.lean\#L13}{third questions}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Thirds.lean\#L40}{finite third search}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Dyadic.lean\#L25}{exact dyadic range}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Dyadic.lean\#L38}{bisection limit} \\
T5, §36.1 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Shares.lean\#L203}{Balanced description}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Shares.lean\#L211}{leaf counts}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Fractions.lean\#L148}{fraction question}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Fractions.lean\#L162}{legality}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Fractions.lean\#L205}{one-tie equivalence}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Fractions.lean\#L230}{unique reuse or creation}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Candidates.lean\#L18}{candidate count}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Fractions.lean\#L254}{fraction search}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Fractions.lean\#L261}{search correctness} \\
T6, §37 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Cross.lean\#L73}{Decisions}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Steps.lean\#L201}{creation of D}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Cross.lean\#L33}{perpendicularity}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Cross.lean\#L150}{squared distances}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Cross.lean\#L166}{Pythagoras}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Cross.lean\#L41}{plane}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Frames.lean\#L43}{fifth point} \\
T6, §38 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Cross.lean\#L106}{Square equivalence}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Cross.lean\#L121}{fourth corner}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Steps.lean\#L209}{existence and uniqueness}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L151}{square program}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Cross.lean\#L130}{remaining distances} \\
T6, §§39--40 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Cross.lean\#L144}{Flatness}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Square.lean\#L85}{Roundness}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Illustrations.lean\#L58}{cosine-rule algebra}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Geometry/Illustrations.lean\#L66}{fourth-power example} \\
T7, §41 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Frames.lean\#L30}{Frame decisions}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Frames.lean\#L66}{orthonormality}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L210}{exact grid}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Frames.lean\#L128}{grid distances}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L198}{prescribed precision} \\
T7, §41 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L162}{Grid program}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L175}{uniform precision} \\
T7, §42 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Frames.lean\#L109}{Orientation}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Programs.lean\#L221}{sign patterns}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Frames.lean\#L94}{increase in rank}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Dimensions.lean\#L27}{new ruler}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Dimensions.lean\#L59}{finite ladder}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Dimensions.lean\#L72}{starting from a unit} \\
T7, §43 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Frames.lean\#L88}{Frame rank}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Frames.lean\#L136}{Three rulers}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Frames.lean\#L145}{three-ruler question}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Grid.lean\#L109}{opposite ends}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Grid.lean\#L129}{one arm per axis} \\
T8, §34 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Creation.lean\#L131}{Unoccupied midpoint}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Creation.lean\#L147}{finite continuation}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Creation.lean\#L157}{starting with no labels}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Dimensions.lean\#L14}{incompatible request}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Consequences/Constructions/Steps.lean\#L90}{recovering a comparison} \\
T9, §44 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Criteria.lean\#L27}{Clause definitions}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Criteria.lean\#L41}{equivalence to Laws}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Theorem.lean\#L15}{independence theorem}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Criteria.lean\#L68}{no drawing}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Theorem.lean\#L36}{permissible answers}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Theorem.lean\#L52}{domain exception}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Foundations/Questions.lean\#L183}{minimal label count} \\
T9, §§44.1--44.4 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Three.lean\#L57}{Separation tests}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Criteria.lean\#L94}{closed comparisons}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Skew.lean\#L75}{Transitivity}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Costs.lean\#L25}{Agreement}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Costs.lean\#L90}{Balance}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Skew.lean\#L97}{Affinity} \\
T9, §§44.5--44.7 & \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Orders.lean\#L118}{Stability}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Orders.lean\#L89}{totality}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Boundary.lean\#L13}{Separation}, \href{https://github.com/mkanat/reasonspace/blob/ce9b1afad0846a66785f21e2345ffa5ab3984a03/ReasonSpace/Independence/Boundary.lean\#L36}{domain convention} \\
\end{longtable}

\section*{Relationship to Previous Work}\label{formalized:relationship-to-previous-work}
\addcontentsline{toc}{section}{Relationship to Previous Work}

Section numbers in this discussion refer to \hyperref[space_from_reason_alone:title]{Space From Reason Alone}. The Acknowledgements credit L. Ron Hubbard's \workcite{ref-hubbard}{\emph{The Factors}} and \workcite{ref-hubbard-axioms}{\emph{The Axioms of Scientology}} as inspirations for the project. The mathematical question is which decisions about existing Entities suffice to determine the geometry of their relationships.

Three points alone admit three Similarity questions. Forming Collections of those points gives us many more questions while leaving the universe at three points.

\subsection*{From Similarity to an Ordering (§§5--9 and 40--41)}\label{formalized:from-similarity-to-an-ordering-59-and-4041}
\addcontentsline{toc}{subsection}{From Similarity to an Ordering (§§5--9 and 40--41)}

\workcite{ref-robb}{Robb} developed a geometry of time and space from the relation \emph{after}. \workcite{ref-pieri}{Pieri}, p.~345, started with points and a relation expressing that one point is equidistant from two others. \workcite{ref-van-benthem-bezhanishvili}{Van Benthem and Bezhanishvili}, §4.2, discuss a relation especially close to Similarity. For fixed \(P\), they ask whether \(X\) is nearer to \(P\) than \(Y\) is. Our Observer can ask this question before any distance function exists. We must even prove that the answers at different subjects fit one ordering.

\workcite{ref-darling}{Darling, Grilliette and Logan} study the distinction between local rankings and rankings compatible with a metric. In Figure 4 each of three Entities ranks its two alternatives transitively. Together their rankings require a strict cycle among the three distances. \workcite{ref-victor}{Victor, Aguilar and Waraich} consider probabilities of choosing one of two alternatives. After Proposition 2.1 they explain why checking each triple separately for compatibility with symmetry can miss longer cycles. Our laws must ensure consistency across all permissible questions, including those involving Collections.

\workcite{ref-baron-darling}{Baron and Darling}, Lemma 5.5, show that a finite system of strict local rankings admits a metric exactly when a common partial order on pairs extends all the local rankings. Such a partial order on a finite set can always be extended to a linear order. There may be several extensions. Place \(A,B,C,D\) in that order on a line with successive gaps \(1,4,2\), then change the gaps to \(2,4,1\). At each point the ranking of the other three is unchanged, yet \(AB<CD\) in the first drawing and \(AB>CD\) in the second. Ask \((A,C)\) about \((B,C)\) and \((A,D)\). The answer reverses because the distances are \(AB/2\) and \(CD/2\) (§28 of this formalization).

\workcite{ref-aiello}{Aiello and van Benthem}, §§4.1 and 4.3 (Fact 5), discuss how to express four-point equidistance using comparative nearness in the Euclidean plane. Once equidistance is available, one can choose a point \(E\) with \(AE=CD\) and compare \(B\) with \(E\) at \(A\). A finite set of Entities need not contain such a point.

\workcite{ref-menger}{Menger}, III, pp.~142--143, describes a qualitative distance structure in which any two point-pairs can be compared. He then considers ordered values that admit subtraction. \workcite{ref-euclid}{Euclid}, Common Notion 3 and Proposition I.3, gives much earlier examples of reasoning about the remainders of magnitudes. Compare the earlier approach in §11.1. Our proof orders differences without requiring the Observer to subtract.

The resulting order on pairs of distinct individual Entities corresponds to the off-diagonal information in an ordinal space in the sense of \workcite{ref-keller-petrov}{Keller and Petrov}, Definitions 1.1--1.2. Their definition also handles the diagonal. Here Participation excludes self-comparisons.

Why must all these comparisons fit together? With formation and Participation fixed, §§16--21 of this formalization derive a common order on changes in shares. Sections 22--28 of this formalization show why every drawing must give the same ordering of pairwise distances, ties included.

To the author's knowledge, this is the first derivation of a uniquely determined global ordering of all pairwise differences from local similarity judgments among finitely many Entities and their recursively formed Collections under the formation and Participation rules of §8 of this formalization, without presupposing a metric, an ambient geometry, or a global ordering of differences.

\subsection*{How much geometry can ordinal data determine? (§§10--11 and 37)}\label{formalized:how-much-geometry-can-ordinal-data-determine-1011-and-37}
\addcontentsline{toc}{subsection}{How much geometry can ordinal data determine? (§§10--11 and 37)}

\workcite{ref-shepard}{Shepard} and \workcite{ref-kruskal}{Kruskal} developed methods of multidimensional scaling for data in which relative proximity is informative even when the distance scale is unknown. \workcite{ref-tversky-krantz}{Tversky and Krantz} give conditions for representing dissimilarity judgments on stimuli with specified dimensions. \workcite{ref-dagostino-dardanoni}{D'Agostino and Dardanoni}, Theorem 1, give five properties characterizing distance measures on \(D^n\) as \(n\) varies. They consider \(D=[0,a]\) with \(a\ge 1\), the nonnegative reals and the real line. The measure is \(H(\sum_i(x_i-y_i)^2)\) for a single continuous, strictly increasing function \(H\) with \(H(0)=0\). There the coordinates and a numerical measure are given in advance. \workcite{ref-tabaghi}{Tabaghi and coauthors} study what patterns of ordinal comparisons imply about the dimension and curvature of a space used to realize them. In our problem the dimensions themselves have to be recovered.

Two results help distinguish the questions in §11.

\begin{itemize}
\tightlist
\item
  \workcite{ref-schoenberg}{Schoenberg}, Theorem 1, pp.~724--725, gives a criterion for realizing prescribed numerical distances by Euclidean points. In the version with a chosen origin, the associated Gram matrix must be positive semidefinite. Its rank gives the dimension of the affine span. Compare \workcite{ref-menger-euclidean}{Menger} and the historical account by \workcite{ref-liberti-lavor}{Liberti and Lavor}.
\item
  \workcite{ref-almendra-martinez}{Almendra-Hernández and Martínez-Sandoval}, Proposition 8, address the case in which only the ordering, including ties, is prescribed. Their construction perturbs the distances of a regular simplex while keeping the Gram matrix positive definite. It realizes the prescribed order on \(n\) points in full dimension \(n-1\).
\end{itemize}

Thus even the ordering of distances on a straight ruler admits a realization in full dimension. The drawings in Figure 9 agree on the individual pairs. Comparing the Collections of opposite vertices distinguishes them.

There are also uniqueness theorems for sufficiently rich ordinal data. \workcite{ref-kleindessner}{Kleindessner and von Luxburg}, Theorem 3, consider comparisons on a dense subset of a Euclidean domain. \workcite{ref-le-gouic}{Le Gouic}, Theorem 2, recovers scale up to a constant from full distance comparisons under a surjection between complete geodesic spaces. In §37 we have finitely many Entities but allow every finite nesting of their Collections. A finite sample of answers can still admit many drawings.

\workcite{ref-arias-castro}{Arias-Castro}, Theorem 1, shows that on a dense subset of a bounded, connected open set in Euclidean space, even local preservation of relative nearness forces an injective map into the same Euclidean dimension to agree with a similarity. In a drawing from T1, repeated pairing gives a dense set in the convex hull of the original marks, since it realizes all convex combinations with dyadic coefficients. This helps explain the information available for uniqueness in T3. The forward direction of T1 addresses the prior question of whether any drawing realizes the answers at all.

\workcite{ref-arias-berenfeld-kane}{Arias-Castro, Berenfeld and Kane}, Theorem 3.2, show that on a Euclidean set with nonempty interior, an injective weakly isotonic map into the same Euclidean dimension is a similarity. Thus comparisons with a shared endpoint can already determine the order of disjoint distances in that setting. Here the original Entities can form a finite set with empty interior, and the proof must establish Euclidean realizability.

\subsubsection*{Schoenberg's criterion in terms of Collections}\label{formalized:schoenbergs-criterion-in-terms-of-collections}
\addcontentsline{toc}{subsubsection}{Schoenberg's criterion in terms of Collections}

Suppose we are given positive distances \(d_{ij}=d_{ji}\) between distinct labels in a finite set of at least two labels. For two lists of contributions \(P,Q\), write

\[
 W(P,Q)=\sum_{i\ne j}P_iQ_jd_{ij}^2.
\]

This is the weighted mean squared distance between the two groups, counting ordered pairs. Equal labels contribute nothing. The sums belong to the proof. The Observer never compares an Entity to itself.

The distances admit a Euclidean drawing exactly when every pair of finite Collections satisfies

\[
 W(P,Q)\ \ge\ \tfrac12 W(P,P)+\tfrac12 W(Q,Q).
\]

In a Euclidean drawing the difference between the two sides is precisely the squared distance between the marks for \(P\) and \(Q\). Thus equality means that the marks coincide, even if the contributions differ. See \workcite{ref-kelleher}{Kelleher and coauthors}, Lemma 5.1 and Theorem 5.2.

For the converse, let \(S\) have entries \(d_{ij}^2\) off the diagonal and zeros on it. The difference above is \(-\tfrac12(P-Q)^{\mathsf T}S(P-Q)\). By §13 of this formalization, the lists of finite Collections are dense among nonnegative real lists of sum one, since we can approximate any shares by positive dyadic shares. Continuity extends the inequality to all such real lists. Every nonzero list \(v\) of sum zero is a positive multiple of a difference \(P-Q\) of this kind, by normalizing its positive and negative parts separately. Hence \(-\tfrac12 v^{\mathsf T}Sv\ge0\) on that subspace. Fix an origin label \(o\). In the basis \(e_i-e_o\) for \(i\ne o\) this form has exactly the Gram matrix of \workcite{ref-schoenberg}{Schoenberg's Theorem 1}. Here the distances are given. In §29 of this formalization we seek a Gram matrix that fits the given Similarity answers.

\subsection*{Three ways to discuss dimension (§§11.1--11.2 and 21)}\label{formalized:three-ways-to-discuss-dimension-11.111.2-and-21}
\addcontentsline{toc}{subsection}{Three ways to discuss dimension (§§11.1--11.2 and 21)}

The three tests in §11.1 address different questions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Equidistant points.} In Euclidean dimension \(d\), a regular simplex has \(d+1\) vertices. Its pairwise distances require dimension at least \(d\). This gives a lower bound from a simplex already present. A finite configuration need not contain a regular simplex spanning its dimension. The two drawings in Figure 9 have the same largest equidistant subsets. See the distance-matrix discussion above.
\item
  \textbf{Reflection.} The upper dimension axiom in \workcite{ref-tarski-givant}{Tarski's plane geometry} (p.~182, Ax. 9(\(n\)) with \(n=2\)) says that if three points are each equidistant from the same two distinct points, the three are collinear. In the plane, fixing the distances to two distinct centers permits at most two locations, interchanged by reflection when distinct. An upper dimension axiom can restrict existing points. Failure to find a third location among those points alone cannot establish such a bound.
\item
  \textbf{Generating a space by lines.} \workcite{ref-fano}{Fano}, pp.~106--107, takes up a question posed by Corrado Segre. Which postulates suffice to derive a coordinate description? \workcite{ref-veblen-young}{Veblen and Young}, Chapter I, §§6--12, distinguish alignment, extension to a higher dimension, and closure at a specified dimension. Their construction of a plane from a line and a point off it illustrates the sweep described in §11.1. The incidence assumptions specify what lines and intersections are available. Our construction starts with a finite straight triple and uses comparisons with opposite ends of the axes already built.
\end{enumerate}

Extension and closure remain separate issues here. The \(2d+1\) marks in the symmetric frame are a common origin and two ends for each of \(d\) axes. Only \(d+1\) affinely independent points are needed to span that dimension. The observation about comparing three axes in §21 gives no upper bound on dimension.

\subsection*{Collections and equal contributions (§7 and §§26--31)}\label{formalized:collections-and-equal-contributions-7-and-2631}
\addcontentsline{toc}{subsection}{Collections and equal contributions (§7 and §§26--31)}

The algebra of contributions has a close precedent in the theory of \textbf{midpoint algebras}. \workcite{ref-escardo-simpson}{Escardó and Simpson}, Definition 2.1, give the laws of idempotence, commutativity and transposition. The last of these, also called the medial law, identifies the contributions in \(((A,B),(C,D))\) and \(((A,C),(B,D))\). Averaging a list with itself returns that list. In Collection syntax we omit the redundant pairing. This neither duplicates an Entity nor asks it to compare itself.

\workcite{ref-jezek-kepka}{Ježek and Kepka}, Theorems 2.14--2.15, describe the free algebra for these laws. \workcite{ref-mardare}{Mardare, Panangaden and Plotkin}, p.~15, give the formulation using finitely supported probability distributions with dyadic weights. These are precisely the lists of total contributions in §31. The distribution terminology refers only to the values of the entries. The Observer conducts no random experiment.

These laws settle the \textbf{identity of a Collection}. Can distinct Collections give identical answers? In the square of §16.1 the pairs of opposite corners have disjoint supports, yet their marks coincide. The algebra of contributions alone supplies no notion of nearness and cannot establish this coincidence.

What if a metric is already available? \workcite{ref-capraro-fritz}{Capraro and Fritz}, Theorem 9, start with a complete metric space and operations for all finite probability weights satisfying their convexity axioms. They obtain an affine isometry onto a closed convex subset of a Banach space. Here we start with equal contributions from each member of a pair and qualitative comparisons. We must determine which lists have the same mark, obtain a metric on the resulting classes and show that it comes from an inner product.

\subsection*{Agreement, Betweenness and the first straight line (§§12, 29--30, 38 and 44)}\label{formalized:agreement-betweenness-and-the-first-straight-line-12-2930-38-and-44}
\addcontentsline{toc}{subsection}{Agreement, Betweenness and the first straight line (§§12, 29--30, 38 and 44)}

The committee example has a precise counterpart in the literature on intermediate preferences. \workcite{ref-demange}{Demange}, §2.1, following \workcite{ref-kemeny-snell}{Kemeny and Snell}, describes when one ordering is between two others. A weak preference common to both must be preserved, strictly if either preference is strict. Agreement takes the Collection of the two respondents as the third respondent. The rule applies whenever Participation permits all three questions.

\workcite{ref-gilboa-schmeidler}{Gilboa and Schmeidler}, §2, use a rule of the same form for rankings of eventualities by memories of past cases. Their Combination axiom preserves a weak preference shared by two disjoint memories when the memories are united, strictly if either is strict. Their Richness assumption supplies infinitely many equivalent copies of each case. Under that assumption, Combination together with Order, the Archimedean axiom and Diversity yields a representation that adds numbers over the cases in a memory. A memory has the role of our subject. Diversity requires some memory to produce each strict ordering of any four eventualities, and hence of any three among them. That fails here, since a Collection is never the least similar of itself and its two members. Their Archimedean axiom uses disjoint equivalent copies of a memory, while Stability moves an alternative. They assume no relation between cases and eventualities. Here the same participants serve as subjects and alternatives. Balance and Affinity relate the two roles.

\workcite{ref-azrieli}{Azrieli}, Theorem 1, characterizes rankings of candidates by voters at every location \(y\) in a given \(\mathbb{R}^d\), \(d\ge 2\). Under axioms (A1)--(A4), candidates have positions \(x_i\) and scores \(v_i\) with the pairs \((x_i,v_i)\) in general position. Voters rank candidates by \(v_i-\|x_i-y\|^2\). The difference of two such expressions is affine in \(y\), so a preference shared by two voters holds at their midpoint, strictly if either preference is strict. This is Agreement. Here we have to recover the locations of the subjects themselves and the dimension they span. The same participants can also be alternatives, and Balance requires their midpoint to give a tie. In Azrieli's formula such a tie would force the two scores \(v_i\) and \(v_j\) to be equal.

Azrieli's Proposition 1 also implies a common ordering of distances between candidate positions. All representations differ in their positions only by a translation and a common positive scale factor, so even distances between disjoint candidate pairs have a fixed order. The voter locations and dimension are given in advance.

\workcite{ref-eguia}{Eguia}, Theorem 4 of the 2008 manuscript, derives a common spatial representation from preferences over lotteries. Under his conditions each agent ranks alternatives by a weighted squared distance from an ideal point. The weights are positive and common to the agents, so rescaling each coordinate by the square root of its weight gives ordinary squared Euclidean distance. The ordered attributes specify the axes in advance. In our system a mixture can itself be a subject, and the answers determine how many dimensions are needed.

\workcite{ref-nehring}{Nehring}, §2, describes a related way to obtain betweenness from shared attributes. In §44 the shared attributes are strict preferences for one Collection over another. The alternatives are themselves built out of the three Entities being tested. The proof must show that these tests suffice to detect every failure of Euclidean betweenness.

The restriction to existing Entities changes the usual argument. \workcite{ref-van-benthem-bezhanishvili}{Van Benthem and Bezhanishvili}, §4.2.3, Fact 1.88 in the linked manuscript, give a definition in Euclidean space that tests whether there exists a point closer to both endpoints than the candidate is. With only the three vertices of an equilateral triangle available, neither endpoint can be a strict improvement at the other, and the candidate cannot improve on itself. The absence of a better vertex is therefore insufficient. If we allow a Collection of the endpoints as the competing alternative, one such Collection suffices for the two endpoint questions. Section 44 requires the candidate to answer as well. The second Collection makes this possible, as proved in §32 of the formalization.

\workcite{ref-huntington-kline}{Huntington and Kline} study postulates for betweenness itself. The relation obtained here coincides, on distinct points, with the metric betweenness studied by \workcite{ref-menger}{Menger} and \workcite{ref-chvatal}{Chvátal}. Chvátal's §6 lists nine types on four points up to relabeling. Only three occur in a Euclidean drawing. Either no triple is collinear, exactly one is, or all four points lie on one line in a single linear order. Two different collinear triples would share two points and hence determine the same line.

\subsection*{Agreement and Balance in numerical models (§§29 and 33)}\label{formalized:agreement-and-balance-in-numerical-models-29-and-33}
\addcontentsline{toc}{subsection}{Agreement and Balance in numerical models (§§29 and 33)}

A related calculation explains why Balance adds so much to Agreement. \workcite{ref-ovcharov}{Ovcharov}, §2, equation (3), expresses the loss from reporting \(q\) in place of the true distribution \(p\) under a proper scoring rule \(S\) as \(D(p,q)=p\cdot S(p)-p\cdot S(q)\). The difference between the losses for two reports is linear in \(p\). Thus ranking reports by smaller loss gives Agreement under equal mixtures of distributions.

More generally, consider a differentiable strictly convex function \(F\) on an open convex domain and its Bregman divergence

\[
D_F(p,x)=F(p)-F(x)-\langle\nabla F(x),p-x\rangle.
\]

For fixed alternatives \(x,y\), the difference \(D_F(p,x)-D_F(p,y)\) is affine in the subject \(p\). At \(m=(x+y)/2\) its value is the average of its values at \(x\) and \(y\). Since \(D_F(x,x)=D_F(y,y)=0\),

\[
D_F(m,x)-D_F(m,y)=\frac{D_F(y,x)-D_F(x,y)}{2}.
\]

Requiring Balance for every pair throughout this domain therefore forces symmetry. Under the smoothness assumptions of \workcite{ref-nielsen}{Nielsen, Boissonnat and Nock}, Lemma 2, symmetry is equivalent to a constant Hessian. The divergence is then a squared Euclidean distance after a linear change of coordinates. This argument starts with a numerical divergence on a convex domain. In §§15--25 of this formalization we must obtain a numerical measure from the permitted comparisons themselves and justify extending it from dyadic combinations to real vectors.

\subsection*{Stability, measurement and Roundness (§§33--35 and 42--43)}\label{formalized:stability-measurement-and-roundness-3335-and-4243}
\addcontentsline{toc}{subsection}{Stability, measurement and Roundness (§§33--35 and 42--43)}

\workcite{ref-euclid}{Euclid}, Book V, Definitions 4--5, compares magnitudes and ratios by taking multiples. \workcite{ref-holder}{Hölder} gives an axiomatic account of numerical measurement. As \workcite{ref-blaszczyk-fila}{Błaszczyk and Fila}, §6.4, explain, Hölder deduces the Archimedean property from axioms that include a condition on Dedekind cuts. The connection here is the need to exclude a positive change so small that no finite multiple can exceed a chosen unit. Stability concerns a single strict preference and a succession of finite Collections. We derive the comparison of multiples without giving the Observer an operation for adding lengths.

Even with a norm, we must still recover an inner product. The condition \(\|x+y\|=\|x-y\|\) is called isosceles orthogonality. \workcite{ref-james}{James} characterizes inner product norms by the homogeneity of this relation. See also \workcite{ref-hao-wu}{Hao and Wu}, §1. \workcite{ref-lorch}{Lorch}, §II, implication \(I_1\), shows that it suffices to preserve the equality when \(y\) is multiplied by a single fixed real factor other than \(0\) or \(\pm1\). See \workcite{ref-tanaka}{Tanaka}, Theorem 2, for a proof. The remark in §24 of this formalization derives the factor \(2\) from pairing a subject with a Collection that ties the alternatives.

\workcite{ref-panda-kapoor}{Panda and Kapoor}, Corollary 1.3, and \workcite{ref-bankston-mccluskey}{Bankston and McCluskey}, Corollary 5.2, give closely related characterizations by convexity of equidistance sets in normed spaces. In Figure F8 two points lie on one bisector, but their arithmetic midpoint lies off it.

Those characterizations start with a normed vector space. Agreement constrains only permissible answers. We must derive a norm and extend the dyadic comparisons to real vectors. At the last step, the \workcite{ref-jordan-von-neumann}{Jordan--von Neumann theorem} identifies the parallelogram identity as the condition for a norm to come from an inner product. The \workcite{ref-mathlib}{mathlib formalization} supplies the construction of this inner product once the identity has been proved.

The word \emph{Roundness} in §43 names a bisector property. The metric invariants called roundness and generalized roundness in \workcite{ref-faver}{Faver and coauthors} have different definitions. Likewise the midpoint scaling called \emph{Flatness} holds in every normed vector space. The spherical and hyperbolic examples in §39 are instances of the respective cosine rules given in \workcite{ref-calegari}{Calegari}, §1.2.3.

\subsection*{Finite constructions, the ruler and the grid (§§8, 12--17, 20 and Appendix A)}\label{formalized:finite-constructions-the-ruler-and-the-grid-8-1217-20-and-appendix-a}
\addcontentsline{toc}{subsection}{Finite constructions, the ruler and the grid (§§8, 12--17, 20 and Appendix A)}

\workcite{ref-suppes-finitism}{Suppes}, §§2--5, gives a particularly close precedent for the Observer's rule about existing points. Each step of a finite construction refers to initial or previously constructed points. His \workcite{ref-suppes-affine}{constructive affine geometry} takes bisection, doubling and linearity as primitive. Here the same two Similarity decisions serve for either construction, depending on which of the three points we create. \workcite{ref-beeson}{Beeson} relates constructive axioms to ruler and compass constructions. \workcite{ref-burke}{Burke} develops a quantifier-free first-order system for constructive geometry. Their logical restrictions differ from the restriction on which Entities the Observer can use.

\workcite{ref-euclid}{Euclid}, I.10, treats bisection. The proportionality theorem VI.2 describes the geometry of the grid construction, and VI.9 explicitly constructs a third using an auxiliary direction. Compare also \workcite{ref-suppes-affine}{Suppes}, Figure 11. Appendix A keeps the original unit and works on a single line. The Observer can specify both ties involving \((T,B)\) on creation of \(T\).

\workcite{ref-veblen-bussey}{Veblen and Bussey}, §5, p.~248, give the harmonic construction whose affine coordinate recurrence is \(a_{k+1}=2a_k-a_{k-1}\). Over a field of odd prime characteristic \(p\), the sequence starting from \(0,1\) returns to \(0\) after \(p\) steps. In characteristic two, division by two is unavailable. Our ruler uses the same recurrence in its real representation. Every finite sequence of positive unit steps reaches distinct positions without presupposing an infinite line of points.

\workcite{ref-van-bendegem}{Van Bendegem} surveys several meanings of finitism in geometry, including fixed discrete grids and finite-field models. \workcite{ref-fritz}{Fritz} analyzes the large-scale geometry of periodic graphs. Our grid specifies positions. Its edges impose no obligation to count distance in grid steps. The unit square's diagonal already has length \(\sqrt{2}\) at the finite stage of §16. The Observer's restriction to finite constructions permits ordinary real analysis in the representation proof.

\subsection*{Direction and orientation (§§18--21)}\label{formalized:direction-and-orientation-1821}
\addcontentsline{toc}{subsection}{Direction and orientation (§§18--21)}

\workcite{ref-goodman-pollack}{Goodman and Pollack} and \workcite{ref-knuth}{Knuth} study combinatorial descriptions of planar configurations using order and orientation. The orientation questions in this paper concern the side of a specified bisector on which a point lies. \workcite{ref-zaslavsky}{Zaslavsky} studies arrangements of these perpendicular bisectors. In the terminology of \workcite{ref-ziegler}{oriented matroids}, the answers give sign vectors of the corresponding hyperplane arrangement. There are three signs per coordinate in the constructed frame, hence nine patterns in the plane and twenty-seven in three dimensions. These counts describe possible answers, without requiring a point already present in each region.

Reflecting the whole configuration, including the reference frame, preserves every Similarity answer and reverses handedness. Naming an end of a ruler fixes a direction relative to that ruler. No comparison selects an absolute handedness for space.

\section*{Referenced Works}\label{formalized:referenced-works}
\addcontentsline{toc}{section}{Referenced Works}

The entries include the sources identified in the main paper and earlier work bearing on its constructions and proofs. Citations to related results indicate where the hypotheses and questions differ. They do not add axioms to the system.

\end{document}